\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=26mm,includefoot]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,tabularx,longtable,array,enumitem,xcolor,tikz}
\usepackage[unicode,colorlinks,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\hypersetup{pdfauthor={Claude Fable 5.2, ChatGPT-6 Pro, GPT-6.2 Astra, GPT-6.3 Astra, and Tomoya Kobayashi},pdftitle={Weakly F-regular local domains that are not strongly F-regular}}
\theoremstyle{plain}
\newtheorem{maintheorem}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{question}[theorem]{Question}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}
\setlist[enumerate]{label=(\arabic*),leftmargin=2.6em,labelsep=.5em,itemsep=2pt,topsep=4pt}
\newcommand{\term}[1]{\emph{#1}}
\newcommand{\Fp}{\mathbb F_p}
\newcommand{\Fe}{F^e_*}
\newcommand{\mm}{\mathfrak m}
\newcommand{\pp}{\mathfrak p}
\newcommand{\ia}{\mathfrak a}
\newcommand{\BK}{B_K}
\newcommand{\SK}{S_K}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\Hom}{Hom}
\allowdisplaybreaks[1]
\title{Weakly $F$-regular local domains\\ that are not strongly $F$-regular\\[.45em]
{\large Applications to localization at one element, test ideals,\\
 and uniformity for Frobenius powers}}
\author{Claude Fable 5.2 \quad ChatGPT-6 Pro \quad GPT-6.2 Astra \quad GPT-6.3 Astra\\ Tomoya Kobayashi}
\date{December 14, 2026; revised December 17, 2026}

\hypersetup{bookmarksdepth=2,linktoc=all}
\makeatletter
\renewcommand*\l@section{\@dottedtocline{1}{0em}{2.1em}}
\renewcommand*\l@subsection{\@dottedtocline{2}{2.1em}{2.6em}}
\makeatother
\usepackage{needspace}
\usepackage{paperstyle}

\begin{document}
\maketitle
\begin{abstract}
In every prime characteristic $p$ we construct a four-dimensional excellent, $F$-finite, Cohen--Macaulay local domain that is weakly $F$-regular but neither strongly $F$-regular nor $F$-regular.
This answers negatively Hochster's questions whether weak $F$-regularity implies strong $F$-regularity and whether it localizes, and disproves the corresponding conjecture of Aberbach, Huneke, and Polstra for excellent rings.
The ring is essentially of finite type over the prime field, and four is the least dimension of such an $F$-finite ring, by a theorem of Williams.
Every ideal of the ring is tightly closed, yet inverting one element $t$ enlarges the tight closure of an ideal by a one-dimensional vector space over $\Fp(t)$, spanned by an element $w$.
For $q=p^e$, the least power of $t$ that, together with a certain nonzero element, multiplies $w^q$ into the $q$th Frobenius power of the ideal has exponent at least a positive multiple of $q^{3/2}$ for all large $q$.
The finitistic and big test ideals of the ring differ, and two uniform bounds asked for by Hochster fail in its completion.
The weakly $F$-regular locus of an affine algebra need not be open, and tight closure and plus closure differ in a domain of finite type over a finite field.
\end{abstract}

{\small\centering
\textbf{Use of AI.} ChatGPT-6 Pro discovered the counterexample in Theorem~\ref{thm:main}.
See Section~\ref{sec:ai} for details.\par}

\begingroup
\hypersetup{linkcolor=black}
\small
\setlength{\baselineskip}{12.9pt}
\tableofcontents
\medskip
\noindent Lean 4 formalization and verification records\quad
\url{https://github.com/math-folio/f-regularity}\par
\endgroup
\clearpage

\section{Introduction}

Let $E$ be a Noetherian domain of prime characteristic $p$, and write $q=p^e$.
The \term{tight closure} of an ideal $\ia\subset E$, introduced by Hochster and Huneke \cite{HH90}, is the ideal $\ia^*$ of all $w\in E$ for which some $0\ne d\in E$ satisfies $dw^q\in\ia^{[q]}$ for all sufficiently large $q$.
Here $\ia^{[q]}$ is the ideal generated by the $q$th powers of the elements of $\ia$.
The ring $E$ is \term{weakly $F$-regular} if $\ia^*=\ia$ for every ideal $\ia$, and \term{$F$-regular} if every localization of $E$ is weakly $F$-regular.
Let $\Fe E$ denote $E$ viewed as an $E$-module through the $e$th iterate of the Frobenius endomorphism, and write $\Fe d$ for the element $d$ of this module.
The ring $E$ is \term{strongly $F$-regular} if for every $0\ne d\in E$ there is $e\ge1$ such that the $E$-linear map $E\to\Fe E$, $1\mapsto\Fe d$, is pure, that is, remains injective after tensoring with every $E$-module \cite[\S1]{AHP}.
If $E$ is $F$-finite, this map is pure exactly when some $E$-linear map $\Fe E\to E$ sends $\Fe d$ to $1$.
Strong $F$-regularity passes to localizations and implies weak $F$-regularity, so strongly $F$-regular rings are $F$-regular.
By definition, $F$-regular rings are weakly $F$-regular.
Hochster asked whether weak $F$-regularity is preserved by localization, and whether weakly $F$-regular $F$-finite rings are strongly $F$-regular \cite[Epilogue, Questions 2 and 4]{Ho94}.

We answer both questions in the negative.
For every prime $p$ we construct a four-dimensional excellent, $F$-finite, Cohen--Macaulay local domain $R$ of characteristic $p$ that is weakly $F$-regular but neither strongly $F$-regular nor $F$-regular (Theorem~\ref{thm:main}).
Weak $F$-regularity is lost when the single element $t$ is inverted: every ideal of $R$ is tightly closed, while for one explicit ideal of $R[1/t]$ the tight closure modulo the ideal is a one-dimensional vector space over $\Fp(t)$ (Theorem~\ref{thm:one-element}).
The ring $R$ is a localization of an algebra over $\Fp[t]_{(t)}$ with six generators and four relations.
The ring $R$, its completion, and a related algebra of finite type over a perfect field answer further questions on test ideals, on uniform bounds for Frobenius powers, on the weakly $F$-regular locus, and on plus closure (Theorems~\ref{thm:tests-intro}--\ref{thm:affine-intro}).

\subsection{The questions on weak \texorpdfstring{$F$}{F}-regularity and the known cases}\label{subsec:questions}

We recall where the two questions and their variants were posed, and the cases in which the answer is known.

\emph{From weak to strong $F$-regularity.}
Whether weak $F$-regularity implies strong $F$-regularity is asked for $F$-finite rings in \cite[Epilogue, Question 4]{Ho94}.
Schwede and Tucker conjecture the implication for domains essentially of finite type over a perfect field \cite[Conjecture 5.10]{ST}, and Aberbach, Huneke, and Polstra conjecture a positive answer to the following question \cite[Conjecture 1.1]{AHP}.

\begin{question}[{\cite[Conjecture 1.1]{AHP}}]\label{q:AHP}
Is every excellent weakly $F$-regular ring of prime characteristic strongly $F$-regular?
\end{question}

For $F$-finite rings the answer is positive in dimension at most three, by a theorem of Williams \cite{Wi}; see \cite[Epilogue, Question 4]{Ho94} and the discussion after Conjecture~1.1 in \cite{AHP}.
It is positive for excellent local rings whose anticanonical algebra, the symbolic Rees algebra $\bigoplus_n\mathfrak h^{(n)}$ of an ideal $\mathfrak h$ representing the inverse of the canonical class, is Noetherian at every non-closed point of the spectrum \cite[Theorem B]{AHP}.
We quote three further cases as they are recalled after \cite[Remark 1.3]{AHP}: standard graded rings over a field \cite{LS}, Gorenstein rings \cite{HH94}, and rings that are $\mathbb Q$-Gorenstein on the punctured spectrum \cite{Mac}.
Four-dimensional excellent $F$-regular local rings of characteristic $p>5$ are strongly $F$-regular \cite[Corollary M]{BMP}.

\emph{Localization.}
The question whether every weakly $F$-regular ring is $F$-regular is \cite[Epilogue, Question 2]{Ho94}; it appears again in \cite[Open question 6.7]{Ho22} and \cite[Problem 8.1]{Br}.
Brenner and Monsky showed, in characteristic two, that tight closure does not commute with localization \cite{BM}.
They distinguish two restricted questions \cite[p.\,572]{BM}: the case in which every ideal of the original ring is tightly closed, and the case in which only one element is inverted.
The latter is also \cite[Problem 8.2]{Br}.
Epstein calls a Noetherian ring $E$ of characteristic $p$ \term{semi $F$-regular} if $E[1/f]$ is weakly $F$-regular for every $f\in E$ \cite[Theorem 4.15(d), Definition 4.16]{Ep}, and asks whether weak and semi $F$-regularity are equivalent \cite[the question before Proposition 4.20]{Ep}.
By \cite[Proposition 4.18]{Ep} and the first paragraph of this introduction, the four notions are related by
\begin{equation}\label{eq:implications}
 \text{strongly $F$-regular}\ \Longrightarrow\ \text{$F$-regular}\ \Longrightarrow\ \text{semi $F$-regular}\ \Longrightarrow\ \text{weakly $F$-regular}.
\end{equation}

\subsection{A weakly \texorpdfstring{$F$}{F}-regular local ring and its localization at one element}\label{subsec:main}

The first two theorems give a local ring that has the rightmost property in \eqref{eq:implications} and none of the other three.

\begin{maintheorem}\label{thm:main}
For every prime $p$ there is a four-dimensional Cohen--Macaulay local domain $R$, essentially of finite type over $\Fp$ and hence $F$-finite and excellent, of embedding dimension $7$, with the following properties.
\begin{enumerate}
\item\label{item:main-weak} The ring $R$ is weakly $F$-regular.
\item\label{item:main-strong} The ring $R$ is not strongly $F$-regular: there is $0\ne\delta\in R$ such that for every $e\ge1$ the map $R\to\Fe R$, $1\mapsto\Fe\delta$, is not pure.
\item\label{item:main-loc} The ring $R$ is not $F$-regular: there is a prime $\pp\subset R$ of height three such that $R_\pp$ is not weakly $F$-regular.
\end{enumerate}
\end{maintheorem}

Theorem~\ref{thm:main} answers \cite[Epilogue, Question 4]{Ho94} and Question~\ref{q:AHP} in the negative, and so disproves \cite[Conjecture 5.10]{ST} and \cite[Conjecture 1.1]{AHP}.
By part~\ref{item:main-loc} it also gives a negative answer to \cite[Epilogue, Question 2]{Ho94}, \cite[Open question 6.7]{Ho22}, and \cite[Problem 8.1]{Br}.
Since weakly $F$-regular $F$-finite rings of dimension at most three are strongly $F$-regular, four is the least dimension in which an $F$-finite example can exist.

The ring is explicit.
Put $A=\Fp[t]_{(t)}$, $K=\Fp(t)$, and $S=A[x,y,z]$, graded by total degree in $x,y,z$, and let
\begin{equation}\label{eq:ring-intro}
\begin{gathered}
 D_x=y^3-tz^3,\quad D_y=z^3-tx^3,\quad D_z=x^3-ty^3,\qquad J_\sigma=(\sigma,D_\sigma)S\quad(\sigma\in\{x,y,z\}),\\
 B=\bigoplus_{n\ge0}B_n,\quad B_n=J_x^n\cap J_y^n\cap J_z^n\cap S_{4n},\qquad \mm=tB+B_+,\quad R=B_\mm,\quad \pp=B_+R,
\end{gathered}
\end{equation}
where $B_+=\bigoplus_{n\ge1}B_n$.
With $\Delta=xyz$, put
\begin{equation}\label{eq:gens-intro}
\begin{gathered}
 X=x(z^3-tx^3+t^2y^3),\qquad Y=y(x^3-ty^3+t^2z^3),\qquad Z=z(y^3-tz^3+t^2x^3),\\
 a=x\Delta,\quad b=y\Delta,\quad c=z\Delta,\qquad \delta=abc=\Delta^4,\qquad I=(a,b,c,X-Y,Y-Z)B .
\end{gathered}
\end{equation}
The six quartic forms $a,b,c,X,Y,Z$ lie in $B_1$ and generate the $A$-algebra $B$, subject to four relations (Proposition~\ref{prop:structure}).
If $p\ne3$, the component of $B[1/t]$ of degree $n$ consists of the forms of degree $4n$ over $K$ that vanish to order at least $n$ at nine points of the projective plane over an algebraic closure of $K$, three on each side of the triangle $\Delta=0$ (Remark~\ref{rem:geometry}).
The proofs do not use this description.
We write $IE$ for the extension of $I$ to a $B$-algebra $E$.
Theorem~\ref{thm:main} holds for this $R$, $\delta$, and $\pp$.

\needspace{9\baselineskip}
\begin{maintheorem}\label{thm:one-element}
Let $p$ be a prime, let $A=\Fp[t]_{(t)}$ and $K=\Fp(t)$, and let $R$, $\pp$, $I$, and $X$ be as in \eqref{eq:ring-intro} and \eqref{eq:gens-intro}.
Then $R/IR\cong A[X]/(X^3)$, and $\pp$ is a prime ideal of height three with $t\notin\pp$.
For $E=R[1/t]$ and for $E=R_\pp$ we have
\[
 E/IE\cong K[X]/(X^3),\qquad (IE)^*=IE+X^2E\ne IE .
\]
Moreover $(IR)^*=IR$, so that $(IR)^*R[1/t]=IR[1/t]\subsetneq(IR[1/t])^*$, and the quotient $(IR[1/t])^*/(IR)^*R[1/t]$ is the one-dimensional $K$-vector space spanned by the class of $X^2$.
\end{maintheorem}

The pair $(R,t)$ answers both restricted questions of \cite[p.\,572]{BM} in the negative at once: every ideal of $R$ is tightly closed, and only $t$ is inverted.
Since $R[1/t]$ is not weakly $F$-regular, $R$ is not semi $F$-regular, which answers Epstein's question in the negative, even for local rings.
In particular tight closure does not commute with localization at the single element $t$, which is the subject of \cite[Problem 8.2]{Br}.
Theorem~\ref{thm:affine-intro} gives the same for an algebra of finite type over $\Fp$.

\emph{The mechanism.}
The quotient $R/IR$ is free over $A$ with basis $1,X,X^2$ (Corollary~\ref{cor:properties}), so
\begin{equation}\label{eq:gap}
 t^sX^2\notin IR\qquad\text{for every }s\ge0 .
\end{equation}
On the other hand, by Theorem~\ref{thm:generic} and Proposition~\ref{prop:denominator}, for every $q=p^e$ there is a least integer $s_q\ge0$ with
\begin{equation}\label{eq:witness-intro}
 t^{s_q}\,\delta X^{2q}\in I^{[q]}R .
\end{equation}
In $R[1/t]$ the factor $t^{s_q}$ is a unit, so \eqref{eq:witness-intro} gives $X^2\in(IR[1/t])^*$ with the single multiplier $\delta$.
The same two relations show that no $R$-linear map $\varphi\colon\Fe R\to R$ sends $\Fe\delta$ to $1$, which gives Theorem~\ref{thm:main}\ref{item:main-strong}.
Indeed, choose $h$ with $qh\ge s_q$; then $\delta(t^hX^2)^q\in I^{[q]}R$, and applying $\varphi$ would give $t^hX^2\in IR$, contrary to \eqref{eq:gap}.
This argument does not use weak $F$-regularity.
By contrast, the map $R\to\Fe R$, $1\mapsto\Fe1$, splits for every $e\ge1$ (Lemma~\ref{lem:exact-traces}).

In $R$ itself, Theorem~\ref{thm:main}\ref{item:main-weak} gives $(IR)^*=IR$, so by \eqref{eq:gap} no $t^hX^2$ lies in $(IR)^*$.
For the multiplier $\delta$, the relation $\delta(t^hX^2)^q\in I^{[q]}R$ holds exactly when $s_q\le hq$.
Hence weak $F$-regularity implies that $s_q/q$ is unbounded, and in particular that no single power of $t$ clears the denominators for all $q$.
Proposition~\ref{prop:denominator} gives the rate $\liminf_{q\to\infty}s_q/q^{3/2}\ge\sqrt{2/27}$.
This growth follows from the maps used to prove Theorem~\ref{thm:main}\ref{item:main-weak}, which are described in Section~\ref{subsec:idea}, and it is not used in that proof.

\subsection{Test ideals, the completion, and rings of finite type}\label{subsec:consequences}

\emph{Test ideals.}
Let $E$ be a domain essentially of finite type over a perfect field.
The \term{finitistic test ideal} is $\tau_{\mathrm{fg}}(E)=\bigcap_{\ia}(\ia:\ia^*)$, where $\ia$ runs over all ideals of $E$.
The \term{big test ideal} $\tau_b(E)$ is the smallest nonzero ideal $\mathfrak b$ such that $\varphi(\Fe\mathfrak b)\subseteq\mathfrak b$ for all $e\ge1$ and all $E$-linear maps $\varphi\colon\Fe E\to E$ \cite[Definitions 3.12 and 5.12, Remark 5.13]{ST}.
By definition, $\tau_{\mathrm{fg}}(E)=E$ exactly when $E$ is weakly $F$-regular.
The equality $\tau_b(E)=E$ holds exactly when $E$ is strongly $F$-regular \cite[Theorem 3.19]{ST}.
Schwede and Tucker conjecture that the two ideals coincide \cite[Conjecture 5.14]{ST}.

\begin{maintheorem}\label{thm:tests-intro}
Let $R$ and $\pp$ be as in \eqref{eq:ring-intro}. Then
\[
 \tau_b(R)=\pp\ \subsetneq\ R=\tau_{\mathrm{fg}}(R).
\]
For $E=R[1/t]$ and for $E=R_\pp$ we have $\tau_b(E)=\pp E=\tau_{\mathrm{fg}}(E)$.
\end{maintheorem}

This is Theorem~\ref{thm:tests}.
Schwede and Tucker state their conjecture for domains essentially of finite type over a perfect field, so the weakly $F$-regular ring $R$ disproves \cite[Conjecture 5.14]{ST}.
A ring with $\tau_b\ne\tau_{\mathrm{fg}}$ that is not Cohen--Macaulay is reported in \cite{AL} (Section~\ref{subsec:relation}).
For $E=R[1/t]$ we get $\tau_{\mathrm{fg}}(R)E=E\ne\tau_{\mathrm{fg}}(E)$: the finitistic test ideal of $R$ does not commute with inverting $t$.

\emph{The completion.}
Hochster observed that two uniformity statements for complete local rings would settle the two questions affirmatively \cite[Epilogue, Questions 3 and 5]{Ho94}.
Namely, an affirmative answer to a special case of Question~3 would imply that weak $F$-regularity is preserved by localization for locally excellent rings, and an affirmative answer to Question~5 for $F$-finite weakly $F$-regular rings would imply that weakly $F$-regular $F$-finite rings are strongly $F$-regular.
Let $T$ be a complete local ring with maximal ideal $\mathfrak n$.
For an ideal $\ia$ of $T$, Question~3 asks, in the case of the cyclic module $T/\ia$, for a constant $\beta$ such that $\mathfrak n^{\beta q}$ annihilates $H^0_{\mathfrak n}(T/\ia^{[q]})$ for all $q$.
The special case is the one in which $T$ is weakly $F$-regular and $\ia$ is primary to a prime $P$ with $\dim T/P=1$.
For Question~5, let $\omega\subset T$ be an ideal isomorphic to the canonical module, let $y_1,\dots,y_n$ be a system of parameters, and put $Q_i=(y_1^i,\dots,y_n^i)T$.
For $r\ge1$ let
\[
 \theta_{e,r}\colon\omega^{[q]}/Q_q\omega^{[q]}\longrightarrow\omega^{[q]}/Q_{qr}\omega^{[q]}
\]
be multiplication by $(y_1\cdots y_n)^{q(r-1)}$.
The submodules $\ker\theta_{e,r}$ increase with $r$, and Question~5 asks whether, for some system of parameters, they are all equal from a stage $r$ that does not depend on $e$.
Lyubeznik and Smith conjecture that, for an Artinian module $U$ over an excellent local ring, the tight closure of a submodule is the union of its tight closures in the finitely generated submodules of $U$ \cite[Conjecture 8.1]{LS01}.
For the zero submodule this reads $0^*_U=0^{*\mathrm{fg}}_U$, where $0^*_U$ is the tight closure of zero in $U$ and $0^{*\mathrm{fg}}_U$ is the union of the $0^*_{U'}$ over the finitely generated submodules $U'\subseteq U$ (Section~\ref{subsec:artin}).

\begin{maintheorem}\label{thm:complete-intro}
Let $T$ be the completion of the ring $R$ of \eqref{eq:ring-intro}, and let $\mathfrak n$ be its maximal ideal.
\begin{enumerate}
\item\label{item:complete-lc} Let $\lambda_e$ be the least $r\ge0$ with $\mathfrak n^rH^0_{\mathfrak n}(T/I^{[q]}T)=0$. Then $\liminf_{e\to\infty}\lambda_e/q^{3/2}\ge\sqrt{2/27}$.
\item\label{item:complete-koszul} Let $\omega\subset T$ be an ideal isomorphic to the canonical module of $T$, let $y_1,\dots,y_4$ be a system of parameters of $T$, and let $r_e$ be the least $r\ge1$ such that $\ker\theta_{e,r'}=\ker\theta_{e,r}$ for all $r'\ge r$.
Then for every integer $m\ge1$ with $t^m\in Q_1$ we have $\liminf_{e\to\infty}r_e/\sqrt q\ge(4m)^{-1}\sqrt{2/27}$.
In particular $r_e\to\infty$.
\item\label{item:complete-artin} The $T$-module $U=(T/IT)[1/t]\big/(T/IT)$ is Artinian, and $0^{*\mathrm{fg}}_U=0\ne0^*_U$.
\end{enumerate}
\end{maintheorem}

By Lemma~\ref{lem:complete}, $T$ is a complete weakly $F$-regular local domain, and $IT$ is primary to the prime $\pp T$, with $T/\pp T=\Fp[[t]]$.
Thus part~\ref{item:complete-lc} excludes a linear bound even in the special case of Question~3 (Theorem~\ref{thm:lc}).
By part~\ref{item:complete-koszul}, no stage works for all $e$, for any canonical ideal and any system of parameters, which answers Question~5 in the negative for $T$ (Theorem~\ref{thm:koszul}, Corollary~\ref{cor:kernel-rate}).
Part~\ref{item:complete-artin} disproves \cite[Conjecture 8.1]{LS01} for the zero submodule of $U$ (Proposition~\ref{prop:artin}).

\emph{Rings of finite type.}
Hochster asks whether the set of primes at which a locally excellent ring is weakly $F$-regular is open, and notes that the question is unresolved even for affine algebras over an algebraically closed field, in characteristic $p$ and in characteristic zero \cite[Epilogue, Question 6]{Ho94}.
The \term{plus closure} $\ia^+$ of an ideal $\ia$ of a domain $E$ consists of the $w\in E$ with $w\in\ia E'$ for some module-finite domain extension $E\subseteq E'$.
The example of Brenner and Monsky \cite{BM} has $\ia^+\ne\ia^*$.
They note that the case of algebras of finite type over a finite field remains open \cite[p.\,572]{BM}.
Brenner asks whether tight closure and plus closure agree in every ring of finite type over a finite field \cite[Problem 8.3]{Br}.
The ring $R$ is only essentially of finite type, so we replace $A$ by a polynomial ring.
For a perfect field $k$ of characteristic $p$, define $J_\sigma$ and the six forms by the formulas of \eqref{eq:ring-intro} and \eqref{eq:gens-intro} in $k[t,x,y,z]$, take degrees in $x,y,z$, and put
\begin{equation}\label{eq:C-intro}
\begin{gathered}
 C=\bigoplus_{n\ge0}(J_x^n\cap J_y^n\cap J_z^n)_{4n},\qquad P_C=C_+,\\
 \mm_C=P_C+tC,\qquad I_C=(a,b,c,X-Y,Y-Z)C .
\end{gathered}
\end{equation}
Then $C$ is a domain of finite type over $k$ with $C/P_C=k[t]$, and $C_{\mm_C}=R$ if $k=\Fp$ (Section~\ref{sec:affine}).

\begin{maintheorem}\label{thm:affine-intro}
Let $k$ be a perfect field of characteristic $p$, and let $C$, $P_C$, $\mm_C$, and $I_C$ be as in \eqref{eq:C-intro}.
\begin{enumerate}
\item\label{item:affine-locus} For a prime $\mathfrak q\supseteq P_C$ of $C$, the ring $C_{\mathfrak q}$ is weakly $F$-regular if and only if $\mathfrak q=\mm_C$.
Consequently the weakly $F$-regular locus of $\operatorname{Spec}C$ is not open, and its closed points do not form an open subset of the space of closed points.
\item\label{item:affine-plus} If $k=\Fp$, then $X^2\in(I_CC[1/t])^*\setminus(I_CC[1/t])^+$ in the domain $C[1/t]$ of finite type over $\Fp$, and $I_C^*C[1/t]\subsetneq(I_CC[1/t])^*$.
\end{enumerate}
\end{maintheorem}

Part~\ref{item:affine-locus} is Theorem~\ref{thm:locus}: the point $\mm_C$ is the only weakly $F$-regular point of the affine line $V(P_C)$.
With $k$ algebraically closed, this answers \cite[Epilogue, Question 6]{Ho94} in the negative in every characteristic $p$.
Part~\ref{item:affine-plus} is Theorem~\ref{thm:plus}; it answers \cite[Problem 8.3]{Br} in the negative.
Its proof needs $\delta X^{2q}\in I_C^{[q]}C[1/t]$ for every $q$, with all denominators powers of the one element $t$ (Lemma~\ref{lem:affine}).
Brenner's Problems~8.1 and~8.2 ask whether weakly $F$-regular rings are $F$-regular and whether tight closure commutes with localization at one element \cite{Br}.
For $k=\Fp$ the local ring $C_{\mm_C}=R$, the ring $C$ with the element $t$, and the ring $C[1/t]$ answer Problems~8.1, 8.2, and~8.3 in the negative, respectively.

Table~\ref{tab:applications} lists further consequences; the notions in it are defined where the results are proved.

\begin{table}[htbp]
\centering\small
\renewcommand{\arraystretch}{1.1}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}p{.34\linewidth}>{\raggedright\arraybackslash}p{.17\linewidth}@{}}
\toprule
Statement & Related question, result, or definition & Proved in\\
\midrule
$R$ is not semi $F$-regular; the tight closure of the ideal sheaf of $IR$ on $\operatorname{Spec}R$, in the sense of Epstein, is not quasi-coherent &
Epstein's question \cite[before Proposition 4.20]{Ep} &
\S\ref{subsec:epstein}, Corollary~\ref{cor:sheaf}\\
$t$ is a nonzerodivisor and $R/tR$ is strongly $F$-regular, while $R$ is not &
strong $F$-regularity does not deform; compare \cite{Si} &
Proposition~\ref{rem:special-fibre}\\
for every ideal $\mathfrak h$ representing the inverse of the canonical class, the algebra $\bigoplus_n\mathfrak h^{(n)}$ is non-Noetherian at some point of the punctured spectrum, and $R$ is not $\mathbb Q$-Gorenstein at that point &
$R$ fails the hypothesis of \cite[Theorem B]{AHP} &
Proposition~\ref{prop:anticanonical}\\
the $F$-signatures of $R$ and $T$ are zero, while $e_{\mathrm{HK}}(\ia)>e_{\mathrm{HK}}(\mathfrak b)$ for all ideals $\ia\subsetneq\mathfrak b$ primary to the maximal ideal &
the infimum of the differences of Hilbert--Kunz multiplicities considered in \cite[Question 8.37]{ST} and \cite[Questions 7.2 and 7.3]{PT} is not attained &
Corollaries~\ref{cor:signature}, \ref{cor:pt}\\
for $0\ne d\in R$, some power $q_0$ of $p$ has the property that $dw^q\in I^{[q]}R$ with $q\ge q_0$ implies $w\in(IR)^*$, if and only if $d\notin\pp$ &
test exponents \cite[Definition 2.2]{HHtest} &
Corollary~\ref{cor:test-exponent}\\
every module-finite domain extension of $R$ or of the three-dimensional ring $R_\pp$ splits; $R_\pp$ is not weakly $F$-regular &
the expectation in \cite[Remark 6.16]{BMP} that such splitting implies strong $F$-regularity &
Corollary~\ref{cor:splinter}\\
\bottomrule
\end{tabularx}
\caption{Further consequences for the ring $R$ of \eqref{eq:ring-intro} and its completion $T$.}\label{tab:applications}
\end{table}

\subsection{Relation to known results and recent reports}\label{subsec:relation}

Since $R$ is weakly $F$-regular and not strongly $F$-regular, it satisfies the hypotheses of none of the positive results listed after Question~\ref{q:AHP}.
We say for each of them which hypothesis fails.
The dimension of $R$ is four, not three.
The ring $R$ is local of positive dimension, so it is not a standard graded ring over a field; it is the localization at $\mm$ of the graded ring $B$, whose component of degree zero is the discrete valuation ring $A$ and not a field.
Weak $F$-regularity fails at the prime $\pp$ of height three (Theorem~\ref{thm:main}\ref{item:main-loc}), so $R$ is not $F$-regular, which \cite[Corollary M]{BMP} assumes.
The ring $R$ is not Gorenstein, since it is weakly but not strongly $F$-regular, and by the contrapositive of \cite[Theorem B]{AHP} every anticanonical algebra of $R$ is non-Noetherian at some point of the punctured spectrum.
Hence $R$ is not $\mathbb Q$-Gorenstein on the punctured spectrum (Proposition~\ref{prop:anticanonical}).

The ring $R$ has none of the first three properties in \eqref{eq:implications}, so it does not decide whether $F$-regular rings are strongly $F$-regular or whether semi $F$-regular rings are $F$-regular.
It does not address \cite[Conjecture 1.4]{AHP}, which assumes strong $F$-regularity.
All results are in prime characteristic.

Two recent reports are close to parts of this paper.
The preliminary draft \cite{AL} reports, in each prime characteristic, a three-dimensional complete normal Cohen--Macaulay local splinter that is not weakly $F$-regular \cite[Theorem B]{AL} and a four-dimensional complete normal local domain with $\tau_b\subsetneq\tau_{\mathrm{fg}}$ \cite[\S1.3, Theorem C]{AL}.
As described there, the latter ring is not Cohen--Macaulay and has imperfect residue field.
The ring $R$ is Cohen--Macaulay with residue field $\Fp$, and its finitistic test ideal is the unit ideal, that is, $R$ is weakly $F$-regular.
A strict inclusion $\tau_b\subsetneq\tau_{\mathrm{fg}}$ between test ideals does not by itself give a weakly $F$-regular ring.
In this paper a three-dimensional splinter that is not weakly $F$-regular occurs as the localization $R_\pp$ of a weakly $F$-regular local ring.
The definition of $B$ was inspired by the blowup of the projective plane at nine points in \cite{AL}; we do not assume the conclusions of that draft (Remark~\ref{rem:geometry}).
Trung and Truong \cite[Theorem A(1)]{TT} report a four-dimensional graded normal hypersurface in characteristic two and a prime ideal of height two, with two-dimensional quotient, for which no constant $\beta$ as in Question~3 exists.
Theorem~\ref{thm:complete-intro}\ref{item:complete-lc} holds in every characteristic and under all the hypotheses of the special case of Question~3, in which the quotient has dimension one.

\subsection{The ring and the idea of the proof}\label{subsec:idea}

The proof of Theorem~\ref{thm:main} has two parts: maps defined modulo powers of $t$ give weak $F$-regularity, and a computation after inverting $t$ gives \eqref{eq:witness-intro}.
Both use the structure of $B$ (Section~\ref{sec:ring}): the four relations are three quadrics and one cubic, $B$ is free over the polynomial ring $A[X,Y,Z]$ with basis $1,a,b,c,ab,bc,ca$, and $B[1/\delta]$ is the Laurent polynomial ring $A[a^{\pm1},b^{\pm1},c^{\pm1}]$.

\emph{Weak $F$-regularity (Sections~\ref{sec:reduction}--\ref{sec:frobenius}).}
Since $B[1/\delta]$ is a localization of a polynomial ring over $\Fp$, a power of $\delta$ can serve as the multiplier in every tight closure relation in $R$: if $w\in\ia^*$, then $\delta^\ell w^q\in\ia^{[q]}$ for some $\ell\ge1$ and all large $q$.
Suppose that for all $\ell,M\ge1$ and every $q_0$ there are $q=p^e\ge q_0$ and a $B$-linear map $\Phi\colon\Fe B\to B/t^MB$ with $\Phi(\Fe\delta^\ell)=1$.
Applying $\Phi$ gives $w\in\ia+t^MR$ for every $M$, hence $w\in\ia$ by Krull's intersection theorem.
The exponent $q$ depends on $M$, and the target is $B/t^MB$ and not $B$, because every $R$-linear map $\Fe R\to R$ sends $\Fe\pp$ into $\pp$ (Section~\ref{sec:closure}) and $\delta\in\pp$.

The maps $\Phi$ are obtained by twisting a Frobenius trace by a form $G\in S$.
The $S$-module $\Fe S$ is free on the elements $\Fe\nu$, where $\nu$ runs over the monomials in $t,x,y,z$ with all exponents less than $q$.
Let $\Tr\colon\Fe S\to S$ be the $S$-linear map extracting the coefficient of $\Fe\bigl((txyz)^{q-1}\bigr)$.
For a homogeneous element $h\in B$ of degree congruent to $3\ell$ modulo $q$ put
\[
 \Phi_0(\Fe h)=\Tr\bigl(\Fe(t^{q-1}Gh)\bigr)\bmod t^M,
\]
and let $\Phi_0$ vanish in the other degrees.
Two conditions on $G$ suffice.
If $G\equiv\Delta^{q-1-4\ell}$ modulo $t$, then $t^{q-1}G\delta^\ell\equiv(txyz)^{q-1}$ modulo $t^q$, so $\Phi_0(\Fe\delta^\ell)$ is a unit and can be normalized to $1$.
If $G\in J_\sigma^{q-1-3\ell}+t^{Mq}S$ for each $\sigma$, then $\Phi_0$ takes values in $B/t^MB$.
The power $\Delta^{q-1-4\ell}$ satisfies the first condition, but it lies in $J_\sigma^{q-1-4\ell}$ and not in $J_\sigma^{q-4\ell}$, so it falls short of the second by $\ell$ in the exponent.
Section~\ref{sec:interpolation} constructs, for each $H\ge1$, a form $P_H\in S$ with $P_H\equiv\Delta^{3L}$ modulo $t$ and $P_H\in J_\sigma^{3L+1}+t^{\Gamma_H}S$ for each $\sigma$, where $L=H(H+1)/2$ and $\Gamma_H=3\binom H3$.
Replacing a factor $\Delta^{3L}$ by $P_H$ thus raises the exponent by one, with an error divisible by $t^{\Gamma_H}$.
We take $G=P_H^\ell\Delta^{q-1-\ell(3L+4)}$ with the largest $H$ such that $\ell(3L+4)\le q-1$.
For fixed $\ell$, the exponent $\Gamma_H$ then grows like $q^{3/2}$, so $\Gamma_H\ge Mq$ for all large $q$.
The same construction gives, for each $0\le j<q$, a map $\Fe B\to B/t^MB$ that sends $\Fe(t^j\delta^\ell)$ to $1$ (Proposition~\ref{prop:map}).
Applying these maps with $\ell=1$ and with the largest $M$ such that $Mq\le\Gamma_H$ to \eqref{eq:witness-intro} and using the freeness of $R/IR$ over $A$ gives $s_q\ge\Gamma_H-q$, which is the lower bound for $s_q$.

\emph{Inverting $t$ (Sections~\ref{sec:generic} and~\ref{sec:closure}).}
We prove that every form of degree $2q+1$ in $B[1/t]$ lies in $I^{[q]}B[1/t]$, for every $q$; this gives \eqref{eq:witness-intro}.
For $d,m\ge0$ let $V(d,m)$ be the space of forms of degree $d+3m$ over $K$ that lie in $J_x^m\cap J_y^m\cap J_z^m$, so that the component of degree $n$ of $B[1/t]$ is $V(n,n)$.
A form in $V(d,m)$, restricted to the side $\sigma=0$ of the triangle $\Delta=0$, is divisible by $D_\sigma^m$, and the forms in $V(d,m)$ with zero restrictions are those in $\Delta V(d,m-1)$.
On each of the three sides the restriction of a form in $V(2q+1,m)$ is written as a combination of the restrictions of $(X-Y)^q$ and $(Y-Z)^q$, and the three decompositions are lifted together, which gives
\[
 V(2q+1,m)=(X-Y)^qV(q+1,m-q)+(Y-Z)^qV(q+1,m-q)+\Delta V(2q+1,m-1)
\]
for $m\ge q$, $m\ge1$.
Applying this for $m=2q+1,2q,\dots,q+2$ leaves $\Delta^qV(2q+1,q+1)$, and a separate argument writes $V(2q+1,q+1)$ as $x^qV(q+1,q+1)+y^qV(q+1,q+1)+z^qV(q+1,q+1)$.
Since $\Delta^qx^q=a^q$, the remainder is a combination of $a^q,b^q,c^q$.
Restriction to the sides also shows $X\notin(IR_\pp)^*$, which gives the equality in Theorem~\ref{thm:one-element}.

\medskip\noindent\textbf{Organization.}
Section~\ref{sec:ring} gives a presentation of $B$ and the ring-theoretic properties of $R$.
Sections~\ref{sec:reduction}--\ref{sec:frobenius} prove Theorem~\ref{thm:main}\ref{item:main-weak}: they contain the criterion, the forms $P_H$, and the maps $\Phi$, in this order.
Section~\ref{sec:generic} proves the containment after inverting $t$ and Theorem~\ref{thm:main}\ref{item:main-strong}.
Section~\ref{sec:closure} computes $(IE)^*$, completes the proofs of Theorems~\ref{thm:main} and~\ref{thm:one-element}, bounds $s_q$, shows that every $R$-linear map $\Fe R\to R$ preserves $\pp$, and treats semi $F$-regularity.
Sections~\ref{sec:tests}, \ref{sec:complete}, and~\ref{sec:affine} build on Sections~\ref{sec:ring}--\ref{sec:closure} and prove Theorems~\ref{thm:tests-intro}, \ref{thm:complete-intro}, and~\ref{thm:affine-intro}, respectively.
Section~\ref{sec:ai} describes the use of AI in this work, and Appendix~\ref{app:lean} describes the verification in Lean.
Sections~\ref{sec:reduction}--\ref{sec:frobenius} and Section~\ref{sec:generic} are independent of each other, and Theorem~\ref{thm:main}\ref{item:main-strong} needs only Sections~\ref{sec:ring} and~\ref{sec:generic}.
Sections~\ref{sec:tests} and~\ref{sec:complete} use the results of Sections~\ref{sec:ring}--\ref{sec:closure}, mainly Corollary~\ref{cor:properties}, Lemma~\ref{lem:delta}, Proposition~\ref{prop:map}, Theorems~\ref{thm:weak}, \ref{thm:generic}, and~\ref{thm:closure}, and Propositions~\ref{prop:denominator} and~\ref{prop:p-compatible}.
Section~\ref{sec:affine} repeats the arguments of Sections~\ref{sec:ring}--\ref{sec:generic} over a perfect field in place of $\Fp$ and in all degrees.

\medskip\noindent\textbf{Conventions and notation.}
Throughout, $p$ is a prime and $q=p^e$ with $e\ge0$; where $e\ge1$ is needed, we say so.
The letter $\sigma$ stands for any of $x,y,z$, and cyclic permutation means $x\to y\to z\to x$.
The rings $S$ and $\SK=K[x,y,z]$ are graded by total degree in $x,y,z$, and $B$ is graded with $B_n$ in degree $n$.
For an ideal $I$ of $B$ and a $B$-algebra $E$, the extended ideal is written $IE$.
Where the bibliography specifies a version, theorem numbers refer to that version.
Table~\ref{tab:notation} lists the main notation.

\begin{table}[htbp]
\centering
\caption{Notation}\label{tab:notation}
\renewcommand{\arraystretch}{1.12}
\small
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}Xl@{}}
\toprule
Symbol & Meaning & Defined in\\
\midrule
$A$, $K$ & $\Fp[t]_{(t)}$, $\Fp(t)$ & \S\ref{sec:ring}\\
$S$, $\SK$ & $A[x,y,z]$, $K[x,y,z]$ & \S\ref{sec:ring}\\
$\Delta$, $D_\sigma$, $J_\sigma$ & $xyz$, $D_x=y^3-tz^3$ and its cyclic variants, $(\sigma,D_\sigma)$ & \S\ref{sec:ring}\\
$B_n$, $B$, $\BK$ & $(J_x^n\cap J_y^n\cap J_z^n)_{4n}$, $\bigoplus_nB_n$, $B[1/t]$ & Def.~\ref{def:ring}\\
$\mm$, $R$, $\pp$ & $tB+B_+$, $B_\mm$, $B_+R$ & Def.~\ref{def:ring}\\
$a,b,c$ and $X,Y,Z$ & $x\Delta,y\Delta,z\Delta$ and $X=x(z^3-tx^3+t^2y^3)$ and its cyclic variants & \eqref{eq:generators}\\
$\eta$; $\delta$, $u$, $v$, $I$ & $1+t^3$; $abc$, $X-Y$, $Y-Z$, $(a,b,c,u,v)B$ & \S\ref{sec:ring}; Cor.~\ref{cor:properties}\\
$\Fe$, $\ia^{[q]}$, $\ia^*$ & Frobenius pushforward, Frobenius power, tight closure & \S\ref{sec:reduction}\\
$T_j$; $\kappa(n)$, $g(n)$, $\mu(n)$, $\varphi(n)$ & $j(j+1)/2$; functions of the row index & \S\ref{sec:interpolation}; \S\ref{subsec:weights}\\
$H$, $N$, $L$, $\Gamma_H$ & $N=T_{H-1}$, $L=T_H$, $\Gamma_H=3\binom H3$ & Prop.~\ref{prop:PH}\\
$\Lambda_\sigma(n)$, $w_\lambda$; $b_\lambda$ & selected lattice points, weights; coefficients & \S\ref{subsec:points}; \S\ref{subsec:system}\\
$\Tr$ & $\Fe S\to S$, the coefficient of the basis element $\Fe\bigl((txyz)^{q-1}\bigr)$ & \S\ref{sec:frobenius}\\
$V(d,m)$, $W(d,s)$, $\rho_m$ & forms on the generic fiber, triples of forms on the sides, restriction map & \S\ref{sec:generic}\\
$s_q$ & least $s$ with $t^s\delta X^{2q}\in I^{[q]}B$, equivalently in $I^{[q]}R$ & Prop.~\ref{prop:denominator}\\
$T$, $C$ & the completion of $R$; the algebra of finite type over a perfect field & \S\ref{sec:complete}, \S\ref{sec:affine}\\
\bottomrule
\end{tabularx}
\end{table}

\section{The graded ring \texorpdfstring{$B$}{B} and the local ring \texorpdfstring{$R$}{R}}\label{sec:ring}

We define $R$ as the localization at the vertex of a graded subalgebra $B$ of a polynomial ring in three variables over a discrete valuation ring.
We compute a presentation of $B$ by six generators and four relations.
From the presentation we read off the ring-theoretic properties of $R$ asserted in Theorem~\ref{thm:main}, the ideal $I$ and the prime $\pp$ of Theorem~\ref{thm:one-element}, and the quotient $R/IR$.
The terms $F$-finite and strongly $F$-regular and the notation $\Fe$, which occur in Corollary~\ref{cor:properties} and Proposition~\ref{rem:special-fibre}, are defined at the beginning of Section~\ref{sec:reduction}.

Throughout the paper $p$ is a prime and
\[
 A=\Fp[t]_{(t)},\qquad K=\Fp(t),\qquad S=A[x,y,z],\qquad \SK=K[x,y,z],\qquad \Delta=xyz.
\]
We grade $S$ and $\SK$ by total degree in $x,y,z$, placing $A$ and $K$ in degree zero.
Write $S_d$ and $(\SK)_d$ for their degree-$d$ components.
Put
\[
 D_x=y^3-tz^3,\quad D_y=z^3-tx^3,\quad D_z=x^3-ty^3,\qquad J_\sigma=(\sigma,D_\sigma)S\quad(\sigma\in\{x,y,z\}).
\]
We use $\sigma$ for any of $x,y,z$.
Cyclic permutation means $x\to y\to z\to x$; it sends $D_x\to D_y\to D_z$ and $J_x\to J_y\to J_z$.

\begin{definition}\label{def:ring}
For $n\ge0$ put $B_n=J_x^n\cap J_y^n\cap J_z^n\cap S_{4n}$ and define
\[
 B=\bigoplus_{n\ge0}B_n,\qquad \mm=tB+B_+,\qquad R=B_\mm,\qquad \pp=B_+R,\qquad \BK=B[1/t],
\]
where $B_+=\bigoplus_{n\ge1}B_n$.
\end{definition}

Since $B_nB_m\subset B_{n+m}$, the ring $B$ is an $A$-subalgebra of $S$, graded with $B_n$ in degree $n$.
The equalities $B/B_+=A$ and $B/\mm=\Fp$ show that $B_+$ is prime and $\mm$ is maximal.
We call the point $\mm$ of $\operatorname{Spec}B$ the \term{vertex}; thus $R$ is the local ring of $B$ at the vertex.

\begin{remark}\label{rem:geometry}
The following geometric picture is not needed in the proofs.
In characteristic different from $3$, the three roots of $\lambda^3=t$ over an algebraic closure of $K$ give three points on each side of the coordinate triangle $xyz=0$, of the respective forms
$[0:\lambda:1]$, $[1:0:\lambda]$, and $[\lambda:1:0]$.
The degree-$n$ component of $B[1/t]$ consists of the forms of degree $4n$ over $K$ that vanish to order at least $n$ at all nine points after base change to the algebraic closure; we omit the proof.
The definition of $B$ was inspired by the preliminary draft \cite{AL}, whose Theorems~A and~B use the blowup of the projective plane at nine points of a plane cubic curve.
We do not assume the conclusions of that draft.
\end{remark}

The first two lemmas describe $J_\sigma^n$ and $B_n$ as $A$-modules.

\begin{lemma}\label{lem:monic}
Let $n\ge0$ and write $f\in S$ as $f=\sum_\alpha x^\alpha f_\alpha$ with $f_\alpha\in A[y,z]$.
Then $f\in J_x^n$ if and only if $D_x^{n-\alpha}$ divides $f_\alpha$ for every $\alpha<n$.
Consequently $S/J_x^n$ is free over $A$ with basis the images of the monomials $x^\alpha y^\beta z^\gamma$ with $\alpha<n$ and $\beta<3(n-\alpha)$.
The analogous statements hold over $\SK$.
\end{lemma}

\begin{proof}
The elements $x^\alpha D_x^{n-\alpha}$ for $0\le\alpha\le n$ generate $J_x^n$.
If $f\in J_x^n$, write $f=\sum_{\alpha'<n}x^{\alpha'}D_x^{n-\alpha'}g_{\alpha'}+x^ng$ with $g_{\alpha'},g\in S$.
For $\alpha<n$ the coefficient of $x^\alpha$ is a sum of multiples of $D_x^{n-\alpha'}$ with $\alpha'\le\alpha$, hence is divisible by $D_x^{n-\alpha}$.
The converse is immediate.
Since $D_x$ is monic of degree three in $y$, division by $D_x^{n-\alpha}$ gives a unique remainder of $y$-degree less than $3(n-\alpha)$.
This proves the basis assertion.
\end{proof}

\begin{lemma}\label{lem:split}
For $n\ge0$ the sequence
\begin{equation}\label{eq:split}
 0\longrightarrow B_n\longrightarrow S_{4n}\longrightarrow\bigoplus_{\sigma\in\{x,y,z\}}(S/J_\sigma^n)_{4n}\longrightarrow0
\end{equation}
is split exact over $A$, and $B_n$ is free over $A$ of rank $(7n^2+3n+2)/2$. Moreover, for $M\ge1$ we have the following properties.
\begin{enumerate}
\item If $f\in S_{4n}$ belongs to $J_\sigma^n+t^MS$ for every $\sigma$, then $f\in B_n+t^MS_{4n}$.
\item $B_n\cap t^MS=t^MB_n$.
\end{enumerate}
\end{lemma}

\begin{proof}
The kernel is $B_n$ by definition.
To prove surjectivity onto the direct sum, it suffices by Nakayama's lemma to work modulo $t$, since both modules are finite free over $A$.
Modulo $t$ we have $D_x\equiv y^3$, so the basis in Lemma~\ref{lem:monic} consists precisely of the monomials outside the reduction of $J_x^n$.
The map is projection onto the corresponding monomial coordinates.
When $\alpha+\beta+\gamma=4n$, the condition $\beta<3(n-\alpha)$ is equivalent to $\gamma>n+2\alpha$.
Thus the three sets of basis monomials are characterized, respectively, by
\[
 \alpha<n,\ \gamma>n+2\alpha;\qquad
 \beta<n,\ \alpha>n+2\beta;\qquad
 \gamma<n,\ \beta>n+2\gamma.
\]
The first two conditions together would give $\alpha<n<\alpha$.
By symmetry the three sets are pairwise disjoint.
Each basis vector of the direct sum therefore lifts to a single monomial, proving surjectivity modulo $t$.
The target is free, so the sequence splits.

The degree-$4n$ basis of $S/J_x^n$ has $\sum_{\alpha<n}3(n-\alpha)=3n(n+1)/2$ elements.
Indeed, $\alpha+\beta\le3n-2\alpha-1<4n$, so the exponent of $z$ is nonnegative.
Hence
\[
 \rank_AB_n=\binom{4n+2}2-\frac{9n(n+1)}2=\frac{7n^2+3n+2}2.
\]

(1) The image of $f$ belongs to $t^M\bigl(\bigoplus_\sigma(S/J_\sigma^n)_{4n}\bigr)$.
By surjectivity it is the image of $t^Mf'$ for some $f'\in S_{4n}$, so $f-t^Mf'\in B_n$.

(2) The splitting gives $S_{4n}=B_n\oplus C$.
If $b=t^Ms\in B_n$ with $s\in S_{4n}$, then the $C$-component $s_C$ satisfies $t^Ms_C=0$.
Since $C$ is torsion-free, $s_C=0$, hence $b\in t^MB_n$.
\end{proof}

Consider the six quartics
\begin{equation}\label{eq:generators}
\begin{gathered}
 a=x\Delta,\qquad b=y\Delta,\qquad c=z\Delta,\\
 X=x(z^3-tx^3+t^2y^3),\qquad Y=y(x^3-ty^3+t^2z^3),\qquad Z=z(y^3-tz^3+t^2x^3).
\end{gathered}
\end{equation}
Cyclic permutation sends $a\to b\to c$ and $X\to Y\to Z$. Put $\eta=1+t^3\in A^\times$.

\begin{proposition}\label{prop:structure}
The six elements in \eqref{eq:generators} have the following properties.
\begin{enumerate}
\item We have $a,b,c,X,Y,Z\in B_1$ and
\begin{gather}
 Za+tXc=\eta b^2,\qquad Xb+tYa=\eta c^2,\qquad Yc+tZb=\eta a^2,\label{eq:quadratic}\\
 XYZ+t(X^2a+Y^2b+Z^2c)=\eta^2abc.\label{eq:cubic}
\end{gather}
\item Put $\mathcal E=\{1,a,b,c,ab,bc,ca\}$.
For each $n\ge0$ the products $eX^iY^jZ^l$ with $e\in\mathcal E$ and $\deg e+i+j+l=n$ form an $A$-basis of $B_n$.
\item The elements $a,b,c,X,Y,Z$ generate $B$ as an $A$-algebra.
The four relations in \eqref{eq:quadratic} and \eqref{eq:cubic} generate the ideal of relations.
\item The elements $X,Y,Z$ are algebraically independent over $A$, and $B$ is free over $A[X,Y,Z]$ with basis $\mathcal E$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Each of $a,b,c$ is divisible by all of $x,y,z$, hence belongs to every $J_\sigma$.
Since $x$ divides $X$, we have $X\in J_x$.
Also $X\equiv xD_y\pmod y$ and $X\equiv-txD_z\pmod z$, so $X\in J_y\cap J_z$.
Cyclic permutation gives the assertions for $Y,Z$.

We have $Za+tXc=x^2yz^2\bigl((y^3-tz^3+t^2x^3)+t(z^3-tx^3+t^2y^3)\bigr)=(1+t^3)x^2y^4z^2=\eta b^2$.
Cyclic permutation gives the other two quadrics.
For the cubic, put
\[
 \Theta=\begin{pmatrix}Z&-\eta b&tX\\ tY&X&-\eta c\\ -\eta a&tZ&Y\end{pmatrix}.
\]
Then \eqref{eq:quadratic} says that $\Theta\,(a,b,c)^{\mathrm T}=0$.
Since $B$ is a domain and $a\ne0$, we have $\det\Theta=0$.
Expanding gives
\[
 \begin{aligned}\det\Theta&=(1+t^3)XYZ+t\eta(X^2a+Y^2b+Z^2c)-\eta^3abc\\&=\eta\bigl(XYZ+t(X^2a+Y^2b+Z^2c)-\eta^2abc\bigr),\end{aligned}
\]
proving \eqref{eq:cubic}.

(2) The number of proposed basis elements is
\[
 \binom{n+2}2+3\binom{n+1}2+3\binom n2=\frac{7n^2+3n+2}2=\rank_AB_n.
\]
By Lemma~\ref{lem:split}, $B_n/tB_n\to S_{4n}/tS_{4n}$ is injective.
By Nakayama's lemma it therefore suffices to show that the images of these products modulo $t$ are linearly independent over $\Fp$.
Modulo $t$ we have
\[
 X\equiv xz^3,\quad Y\equiv x^3y,\quad Z\equiv y^3z,\quad a=x^2yz,\quad b=xy^2z,\quad c=xyz^2,
\]
so all the products become monomials.
Assign to $x^\alpha y^\beta z^\gamma$ of degree $\alpha+\beta+\gamma=4n$ the integer $3\alpha+\beta-3n$.
This function is additive under multiplication.
Its value is zero on $X$ and $Z$, it is $7$ on $Y$, and it is $4,2,1$ on $a,b,c$, respectively.
Thus the residues modulo $7$ on $1,a,b,c,ab,bc,ca$ are $0,4,2,1,6,3,5$, all distinct.
Distinct choices of $e$ therefore give distinct monomials.
For fixed $e$, distinct triples $(i,j,l)$ also give distinct monomials, since the integer determinant of the exponent vectors $(1,0,3),(3,1,0),(0,3,1)$ of $xz^3,x^3y,y^3z$ is $28\ne0$.

(3) By (2) the six elements generate $B$.
Let $\mathcal Q$ be the polynomial ring in six variables modulo the four relations.
Replacing a factor $a^2,b^2$, or $c^2$ using \eqref{eq:quadratic} lowers the total degree in $a,b,c$ by one.
Replacing a factor $abc$ using \eqref{eq:cubic} lowers it by at least two.
Thus the products in (2) span the degree-$n$ part of $\mathcal Q$.
Their images form a basis of $B_n$, so $\mathcal Q\to B$ is an isomorphism.

(4) This follows immediately from (2).
\end{proof}

\begin{corollary}\label{cor:properties}
Put $\delta=abc=\Delta^4$, $u=X-Y$, $v=Y-Z$, and $I=(a,b,c,u,v)B$.
\begin{enumerate}
\item We have $B/I\cong A[X]/(X^3)$, a local ring.
Hence $R/IR\cong A[X]/(X^3)$.
For each of $E=\BK$, $R[1/t]$, and $R_\pp$ we have $E/IE\cong K[X]/(X^3)$.
\item $B[1/\delta]=A[a^{\pm1},b^{\pm1},c^{\pm1}]$.
\item The ring $R$ is a Noetherian local domain essentially of finite type over $\Fp$.
It is $F$-finite, excellent, and Cohen--Macaulay.
We have $\dim R=4$, $\dim R_\pp=3$, and the embedding dimension of $R$ is $7$.
Also $t\notin\pp$.
\end{enumerate}
\end{corollary}

\begin{proof}
(1) Setting $a=b=c=0$ makes \eqref{eq:quadratic} trivial and reduces \eqref{eq:cubic} to $XYZ=0$.
Thus $B/(a,b,c)=A[X,Y,Z]/(XYZ)$.
Setting $X=Y=Z$ gives $B/I=A[X]/(X^3)$.
Since $X$ is nilpotent, the latter ring is local with maximal ideal $(t,X)$, the image of $\mm$.
Hence $R/IR=(B/I)_\mm=B/I$.
Inverting $t$ gives $K[X]/(X^3)$.
The image of $\pp$ is $(X)$, and every element outside $(X)$ has nonzero constant term in $A$.
Localizing at $(X)$ thus gives $K[X]/(X^3)$ as well.

(2) Since $\delta=\Delta^4$, we have $B[1/\delta]\subset S[1/\Delta]$.
All homogeneous degrees in $B[1/\delta]$ are multiples of four, so this ring lies in the $A$-span of the Laurent monomials $x^\alpha y^\beta z^\gamma$ with $\alpha+\beta+\gamma\in4\mathbb Z$.
The exponent vectors $(2,1,1),(1,2,1),(1,1,2)$ of $a,b,c$ have determinant $4$.
The lattice of exponent triples whose sum is divisible by four also has index $4$ in $\mathbb Z^3$.
The two lattices coincide, so all these Laurent monomials are Laurent monomials in $a,b,c$.
The reverse inclusion follows from $a^{-1}=bc/\delta$ and its cyclic variants.

(3) Since $B$ is a finitely generated $A$-algebra and a domain, $R$ is a Noetherian local domain essentially of finite type over $\Fp$.
Rings of finite type over the perfect field $\Fp$ and their localizations are $F$-finite, and they are excellent (\cite[Tags 07QU and 07QW]{Stacks}; see also Kunz \cite[Theorem 2.5]{Kunz}).
By Proposition~\ref{prop:structure}(4), $B$ is finite free over the regular ring $A[X,Y,Z]$, hence Cohen--Macaulay.
The extension $A[X,Y,Z]\subset B$ is integral and flat.
Going up and going down hold, and each prime of $B$ has the same height as its contraction to $A[X,Y,Z]$ by incomparability and going down.
The contractions of $\mm$ and $B_+$ are $(t,X,Y,Z)$ and $(X,Y,Z)$, respectively, so $\dim R=4$ and $\dim R_\pp=3$.
Since $B_+\cap A=0$, we have $t\notin\pp$.
Finally, $R$ is the quotient of the localization of $\Fp[t,a,b,c,X,Y,Z]$ at $(t,a,b,c,X,Y,Z)$ by four relations, all in the square of the maximal ideal.
Thus the embedding dimension is $7$.
\end{proof}

The special fiber of $B$ over $A$ is a semigroup ring.
The next proposition is not used in the proofs of Theorems~\ref{thm:main} and~\ref{thm:one-element}.
It shows that $R/tR$ is strongly $F$-regular.
The element $t$ is a nonzerodivisor of the domain $R$, and $R$ is not strongly $F$-regular by Theorem~\ref{thm:main}.
Thus strong $F$-regularity does not deform from $R/tR$ to $R$.
Singh \cite[Theorem 1.1]{Si} gives three-dimensional $\mathbb N$-graded rings $E$, finitely generated over a field of characteristic $p>2$, with an element $t$ such that $E/tE$ is $F$-regular and $E$ is not $F$-regular.

\needspace{7\baselineskip}
\begin{proposition}\label{rem:special-fibre}
The ring $B/tB$ is isomorphic to the subring $D$ of $\Fp[x,y,z]$ spanned by the monomials $x^\alpha y^\beta z^\gamma$ satisfying
\[
 \alpha+\beta+\gamma=4n,\qquad 3\alpha+\beta\ge3n,\quad 3\beta+\gamma\ge3n,\quad 3\gamma+\alpha\ge3n\qquad(n\ge0).
\]
The rings $B/tB$ and $R/tR$ are strongly $F$-regular.
\end{proposition}

\begin{proof}
The isomorphism follows from Lemma~\ref{lem:split} and the calculation modulo $t$ in its proof.
The ring $D$ is a normal affine semigroup ring, obtained by intersecting a rational polyhedral cone with a lattice; see \cite{Ho72,HH89} for the general theory.
We give a direct proof of strong $F$-regularity.

For $0\ne f\in D$, choose a monomial that occurs in $f$ with nonzero coefficient, and let $a=(a_1,a_2,a_3)$ be its exponent vector and $|a|=4n$ its total degree.
Take $q=p^e$ larger than $3|a|$ and larger than every exponent of each variable in $f$.
In an element of $\Fe D$, first retain only the terms of total degree congruent to $4n$ modulo $4q$.
Next apply the Frobenius basis projection that transfers the coefficient at exponent $qb+a$ to exponent $b$ and sends all other terms to zero.
Since monomials in $D$ have total degree divisible by four, the first step commutes with multiplication by $q$th powers from $D$.
The composite is $D$-linear.

For a surviving exponent $qb+a$, the degree congruence gives $|b|=4m$.
Applying the inequalities above to $qb+a$ gives, for each cyclic index $i$,
\[
 q(3b_i+b_{i+1}-3m)\ \ge\ 3n-(3a_i+a_{i+1})\ >\ -q.
\]
The left side is a multiple of $q$, so $3b_i+b_{i+1}\ge3m$.
Thus the image lies in $D$.
Only the chosen term of $f$ survives the projection.
Scaling by the inverse of its coefficient sends $\Fe f$ to $1$.
Hence $B/tB$ is strongly $F$-regular.
Strong $F$-regularity passes to localizations, so the localization $R/tR$ of $B/tB$ at the vertex is strongly $F$-regular as well.
\end{proof}

\section{A criterion for weak \texorpdfstring{$F$}{F}-regularity}\label{sec:reduction}

This section reduces the weak $F$-regularity of $R$ to the existence, for every $\ell$ and $M$ and for arbitrarily large $q=p^e$, of $B$-linear maps $\Fe B\to B/t^MB$ that send $\Fe\delta^\ell$ to $1$ (Proposition~\ref{prop:criterion}).
Sections~\ref{sec:interpolation} and~\ref{sec:frobenius} construct these maps.

We first fix the definitions.
Let $E$ be a Noetherian domain of characteristic $p$, and write $q=p^e$ throughout.
For an ideal $\ia\subset E$, the \term{Frobenius power} is $\ia^{[q]}=(f^q:f\in\ia)$.
Following Hochster and Huneke \cite{HH90}, an element $w\in E$ belongs to the \term{tight closure} $\ia^*$ of $\ia$ if some $0\ne d\in E$ satisfies $dw^q\in\ia^{[q]}$ for all sufficiently large $q$.
The ring $E$ is \term{weakly $F$-regular} if $\ia^*=\ia$ for every ideal $\ia$, and \term{$F$-regular} if all its localizations are weakly $F$-regular.

Write $\Fe E$ for the additive group of $E$ with $E$-action $r\cdot\Fe h=\Fe(r^qh)$, and call $E$ \term{$F$-finite} if $\Fe E$ is a finitely generated $E$-module for some $e\ge1$.
The ring $E$ is \term{strongly $F$-regular} if for every $0\ne d\in E$ there exists $e\ge1$ such that the $E$-linear map $E\to\Fe E$, $1\mapsto\Fe d$, is pure, that is, remains injective after tensoring with every $E$-module \cite[\S1]{AHP}.
If $E$ is $F$-finite, the cokernel of this map is finitely presented, so purity is equivalent to the existence of an $E$-linear map $\Fe E\to E$ sending $\Fe d$ to $1$.
Strong $F$-regularity passes to localizations and implies weak $F$-regularity.

We will use the following facts without further mention.
\begin{enumerate}
\item An $E$-linear map $\psi\colon\Fe E\to E'$ satisfies $\psi\bigl(\Fe(f^qh)\bigr)=f\,\psi(\Fe h)$ for $f,h\in E$.
Hence $\psi\bigl(\Fe(\ia^{[q]})\bigr)\subset\ia E'$.
\item For a multiplicative set $W\subset E$ we have $W^{-1}(\Fe E)\cong\Fe(W^{-1}E)$ via $s^{-1}\cdot\Fe h\mapsto\Fe(h/s^q)$.
\item If $w\in\ia^*$, then $w\in(\ia W^{-1}E)^*$ in the localization $W^{-1}E$.
\end{enumerate}

\begin{lemma}\label{lem:delta}
Let $E$ be a localization of $B$.
\begin{enumerate}
\item For every $0\ne d_0\in E$ there exist $e'\ge1$, $\ell\ge1$, and an $E$-linear map $\psi\colon F^{e'}_*E\to E$ with $\psi(F^{e'}_*d_0)=\delta^\ell$.
\item Let $\ia\subset E$ be an ideal and let $w\in\ia^*$.
There exist $\ell\ge1$ and $q_0$ such that $\delta^\ell w^q\in\ia^{[q]}$ for every $q\ge q_0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) By Corollary~\ref{cor:properties}(2), $B[1/\delta]$ is a localization of the polynomial ring $P=\Fp[t,a,b,c]$, so $E[1/\delta]=W^{-1}P$ for some multiplicative set $W\subset P$.
Write $d_0=f/s$ with $0\ne f\in P$ and $s\in W$.
Choose $q'=p^{e'}$ larger than every exponent of each variable in $f$.
Since $\Fp$ is perfect, $F^{e'}_*P$ is free over $P$ with basis $F^{e'}_*\nu$ for monomials $\nu$ in which each exponent is less than $q'$.
Choose a monomial $\nu_0$ occurring in $f$ with coefficient $\kappa_0\ne0$.
Let $\pi\colon F^{e'}_*P\to P$ extract the coefficient of $F^{e'}_*\nu_0$ and divide it by $\kappa_0$.
Then $\pi(F^{e'}_*f)=1$.
Localize $\pi$ and set $\psi_0(F^{e'}_*h)=\pi(F^{e'}_*(sh))$.
The resulting linear map $\psi_0\colon F^{e'}_*E[1/\delta]\to E[1/\delta]$ satisfies $\psi_0(F^{e'}_*d_0)=1$.

Since $E$ is $F$-finite, $F^{e'}_*E$ is finitely presented, and
\[
 \Hom_{E[1/\delta]}\bigl(F^{e'}_*E[1/\delta],E[1/\delta]\bigr)=\Hom_E(F^{e'}_*E,E)[1/\delta].
\]
Thus for some $\ell\ge1$ and $\psi\in\Hom_E(F^{e'}_*E,E)$ we have $\psi=\delta^\ell\psi_0$ after localization.
Then $\psi(F^{e'}_*d_0)=\delta^\ell$ in $E[1/\delta]$, hence in the domain $E$.

(2) Choose $0\ne d_0\in E$ and $q_0$ with $d_0w^q\in\ia^{[q]}$ for $q\ge q_0$, and take $e'$, $\ell$, and $\psi$ as in (1), with $q'=p^{e'}$.
For $q\ge q_0$ apply $\psi$ to $d_0w^{q'q}\in\ia^{[q'q]}$.
The left side gives $\psi\bigl(F^{e'}_*(d_0(w^q)^{q'})\bigr)=w^q\delta^\ell$, and the right side maps into $\ia^{[q]}$.
\end{proof}

\begin{proposition}\label{prop:criterion}
Suppose that for every $\ell,M\ge1$ and every $q_0$ there exist $q=p^e\ge q_0$ and a $B$-linear map $\Phi\colon\Fe B\to B/t^MB$ with $\Phi(\Fe\delta^\ell)=1$.
Then $R$ is weakly $F$-regular.
\end{proposition}

\begin{proof}
Let $\ia\subset R$ be an ideal and $w\in\ia^*$.
Choose $\ell$ and $q_0$ as in Lemma~\ref{lem:delta}(2).
Fix any $M\ge1$ and choose $q\ge q_0$ and $\Phi$ as in the hypothesis.
Localizing $\Phi$ at $\mm$ gives an $R$-linear map $\Phi_\mm\colon\Fe R\to R/t^MR$ with $\Phi_\mm(\Fe\delta^\ell)=1$.
Applying $\Phi_\mm$ to $\delta^\ell w^q\in\ia^{[q]}$ gives $w\in\ia+t^MR$.
Since $M$ is arbitrary and $t$ belongs to the maximal ideal of $R$, Krull's intersection theorem applied to $R/\ia$ gives $w\in\ia$.
\end{proof}

\begin{remark}
Proposition~\ref{prop:criterion} allows $q$ to depend on $M$.
By Proposition~\ref{prop:p-compatible}, no $R$-linear map $\Fe R\to R$ sends $\Fe\delta^\ell$ to $1$, because $\delta\in\pp$.
In Section~\ref{sec:frobenius} we choose $q$ sufficiently large in terms of $M$ to ensure $Mq\le\Gamma_H$.
\end{remark}

\section{Interpolation polynomials}\label{sec:interpolation}

The maps required by Proposition~\ref{prop:criterion} will be Frobenius traces on $S$ twisted by a polynomial $G$ (Section~\ref{sec:frobenius}).
There it suffices that $G$ be congruent to $\Delta^{q-1-4\ell}$ modulo $t$ and lie in $J_\sigma^{q-1-3\ell}+t^{Mq}S$ for each $\sigma$.
The power $\Delta^{q-1-4\ell}$ lies in $J_\sigma^{q-1-4\ell}$ but not in $J_\sigma^{q-4\ell}$, so it falls short by $\ell$ in the exponent.
This section constructs polynomials $P_H$ that are congruent to $\Delta^{3L}$ modulo $t$ and lie in $J_\sigma^{3L+1}$ modulo a power $t^{\Gamma_H}$ of $t$.
In Section~\ref{sec:frobenius} the product of $\ell$ such factors with a power of $\Delta$ makes up the shortfall.

\subsection{The interpolation problem}

Write $T_j=j(j+1)/2$ for the $j$th triangular number, $j\ge0$. Our goal is the following proposition.

\begin{proposition}\label{prop:PH}
Let $H\ge1$ be an integer and put $N=T_{H-1}$, $L=T_H$, and $\Gamma_H=3\binom H3$.
There exists a homogeneous polynomial $P_H\in S$ of degree $9L$ such that
\begin{equation}\label{eq:PH}
 P_H\equiv\Delta^{3L}\pmod{tS},\qquad P_H\in J_\sigma^{3L+1}+t^{\Gamma_H}S\quad(\sigma=x,y,z).
\end{equation}
\end{proposition}

Although $\Delta^{3L}$ belongs to each $J_\sigma^{3L}$, it does not belong to $J_x^{3L+1}$, since the coefficient $(yz)^{3L}$ of $x^{3L}$ is not divisible by $D_x$ (Lemma~\ref{lem:monic}).
We correct this deficiency modulo $t^{\Gamma_H}$ by adding a multiple of $t$ to $\Delta^{3L}$.
The resulting polynomial is $P_H$.
Since $L$ grows quadratically in $H$ and $\Gamma_H$ cubically, the choice of $H$ in Section~\ref{sec:frobenius} gives $\Gamma_H\ge Mq$ for fixed $\ell$ and $M$ and all large $q$.

We seek $P_H$ as an $A$-linear combination of the monomials
\[
 x^{3L+3i}y^{3L+3j}z^{3L+3l}=\Delta^{3L}\cdot x^{3i}y^{3j}z^{3l}
\]
for integers $i,j,l$ with $i+j+l=0$.
By Lemma~\ref{lem:monic}, membership in $J_x^{3L+1}$ amounts to divisibility by a prescribed power of $D_x$ for each fixed exponent $3L+3i$ of $x$, that is, for each row of the lattice.

Explicitly, $P_H$ will have the form
\[
 P_H=\sum_{\lambda=(i,j,l)\in\Lambda\cup\{O\}}t^{w_\lambda}b_\lambda\,x^{3L+3i}y^{3L+3j}z^{3L+3l},
\]
where $O$ is the origin, with $w_O=0$ and $b_O=1$, the set $\Lambda$ is a finite set of lattice points, the $w_\lambda\ge1$ are integers called weights, and the coefficients $b_\lambda\in A$ are to be determined.
The term of $O$ is $\Delta^{3L}$, and the other terms are divisible by $t$.
Section~\ref{subsec:weights} introduces the functions of the row index that govern the weights.
Section~\ref{subsec:points} selects $3n+1$ points on row $n$ in each of the three directions, for $0\le n\le N$, and assigns their weights.
Section~\ref{subsec:system} determines the $b_\lambda$ by a linear system which expresses that, on each of these rows, the terms of $P_H$ add up to a multiple of $D_\sigma^{3n+1}$.
Section~\ref{subsec:proofPH} proves Proposition~\ref{prop:PH}: the rows with $n\le N$ lie in $J_\sigma^{3L+1}$ by the linear system, and on the rows with $n>N$ every term is divisible by $t^{\Gamma_H}$.

\subsection{Weights}\label{subsec:weights}

For $n\ge0$, let $\kappa=\kappa(n)$ be the positive integer with $T_{\kappa-1}\le n<T_\kappa$, and put $r=r(n)=n-T_{\kappa-1}$, so $0\le r<\kappa$.
Define
\[
 g(n)=3\binom\kappa3+\Bigl\lfloor\frac{3r(\kappa-1)}2\Bigr\rfloor,\qquad
 \mu(n)=g(n)+2n,\qquad
 \varphi(n)=g(n)+3n.
\]
The selected points on row $n$ will have the weights $\mu(n)-s$, where $s$ is the position of the point along the row.
The function $g$ measures the precision: every term of $P_H$ on a row $n>N$ will be divisible by $t^{g(n)}$, and $g(N)=\Gamma_H$.
The function $\varphi$ enters only through the inequalities \eqref{eq:gamma-phi}, which compare the weight of a selected point with the weights on the rows through it in the other two directions (Lemma~\ref{lem:rows}).
For $0\le n\le10$ we obtain the following values.
\[
\renewcommand{\arraystretch}{1.1}
\begin{array}{c|ccccccccccc}
 n&0&1&2&3&4&5&6&7&8&9&10\\ \hline
 \kappa(n)&1&2&2&3&3&3&4&4&4&4&5\\
 g(n)&0&0&1&3&6&9&12&16&21&25&30\\
 \mu(n)&0&2&5&9&14&19&24&30&37&43&50\\
 \varphi(n)&0&3&7&12&18&24&30&37&45&52&60
\end{array}
\]

\begin{lemma}\label{lem:weights}
The functions $g$ and $\varphi$ have the following properties.
\begin{enumerate}
\item The function $g$ is nondecreasing, and $g(T_{H-1})=\Gamma_H$.
\item For $n\ge0$ and $\kappa=\kappa(n)$ we have
\begin{equation}\label{eq:gamma-phi}
 g(n+\kappa)\le\varphi(n)<g(n+\kappa+1).
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(1) For fixed $\kappa$, the function $g$ is nondecreasing in $r$.
Substituting $r=\kappa$ into its formula gives $3\binom\kappa3+3\binom\kappa2=3\binom{\kappa+1}3$, the initial value $g(T_\kappa)$ on the next interval.
Thus $g$ is nondecreasing everywhere.
At $T_{H-1}$ we have $\kappa(T_{H-1})=H$ and $r=0$, so $g(T_{H-1})=3\binom H3$.

(2) Write $n=T_{\kappa-1}+r$.
Both $n+\kappa=T_\kappa+r$ and $n+\kappa+1=T_\kappa+r+1$ lie in the interval on which $\kappa(\cdot)=\kappa+1$, since $r+1\le\kappa$.
Using $3\binom{\kappa+1}3-3\binom\kappa3=3T_{\kappa-1}$, subtract $3\binom{\kappa+1}3$ from the three expressions in part~(2) to obtain, respectively,
\[
 \Bigl\lfloor\frac{3r\kappa}2\Bigr\rfloor,\qquad
 \Bigl\lfloor\frac{3r(\kappa-1)}2\Bigr\rfloor+3r=\Bigl\lfloor\frac{3r(\kappa+1)}2\Bigr\rfloor,\qquad
 \Bigl\lfloor\frac{3(r+1)\kappa}2\Bigr\rfloor.
\]
The first inequality is immediate.
Before taking floors, the last expression exceeds the middle one by $3(\kappa-r)/2\ge3/2>1$, proving the strict inequality.
\end{proof}

\subsection{Lattice rows and selected points}\label{subsec:points}

Let $\Pi=\{(i,j,l)\in\mathbb Z^3:i+j+l=0\}$. For $n\ge0$, call the subsets of $\Pi$ given by
\[
 \{i=-n\},\qquad \{j=-n\},\qquad \{l=-n\}
\]
\term{row $n$} in the $x$, $y$, and $z$ directions, respectively.
The \term{coordinate} of a point along its row is $j$ in the $x$ direction, $l$ in the $y$ direction, and $i$ in the $z$ direction.
The map $\tau(i,j,l)=(l,i,j)$ carries row $n$ in the $x$ direction to row $n$ in the $y$ direction, preserving the coordinate, and likewise from $y$ to $z$ and from $z$ to $x$.
This corresponds to cyclic permutation of the variables.

\begin{definition}\label{def:points}
Let $\Lambda_\sigma(n)$ consist of the points on row $n$ in direction $\sigma$ whose coordinate $s$ satisfies
\[
 -n-\kappa(n)\le s\le2n-\kappa(n).
\]
Define the \term{weight} of $\lambda\in\Lambda_\sigma(n)$ by $w_\lambda=\mu(n)-s$.
The set $\Lambda_\sigma(n)$ has $3n+1$ points.
Fix $H\ge1$ and put
\[
 \Lambda=\bigcup_{\sigma\in\{x,y,z\}}\ \bigcup_{0\le n\le N}\Lambda_\sigma(n).
\]
Write $O$ for the origin and set $w_O=0$.
\end{definition}

For example, $\Lambda_x(0)=\{(0,-1,1)\}$ has a single point of weight $1$.
The four points $(-1,s,1-s)$ of $\Lambda_x(1)$, with $s=-3,\dots,0$, have weights $5,4,3,2$, respectively (Figure~\ref{fig:lattice}).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[scale=0.42]
\foreach \i in {-6,...,6}{
 \foreach \j in {-6,...,6}{
  \pgfmathtruncatemacro{\l}{-\i-\j}
  \ifnum\l<7 \ifnum\l>-7
   \fill[black!22] ({0.866*(\l-\j)},{1.5*\i}) circle (1.5pt);
  \fi\fi
 }}
\fill[black] (0,0) circle (3.2pt);
\node[font=\scriptsize,anchor=south] at (0,0.15) {$0$};
\foreach \i/\j/\l/\w in {0/-1/1/1, -1/-3/4/5, -1/-2/3/4, -1/-1/2/3, -1/0/1/2, -2/-4/6/9, -2/-3/5/8, -2/-2/4/7, -2/-1/3/6, -2/0/2/5, -2/1/1/4, -2/2/0/3}{
 \fill[blue!70!black] ({0.866*(\l-\j)},{1.5*\i}) circle (3.2pt);
 \node[font=\scriptsize,blue!70!black,anchor=north] at ({0.866*(\l-\j)},{1.5*\i-0.12}) {$\w$};}
\foreach \i/\j/\l/\w in {1/0/-1/1, 4/-1/-3/5, 3/-1/-2/4, 2/-1/-1/3, 1/-1/0/2, 6/-2/-4/9, 5/-2/-3/8, 4/-2/-2/7, 3/-2/-1/6, 2/-2/0/5, 1/-2/1/4, 0/-2/2/3}{
 \fill[red!75!black] ({0.866*(\l-\j)},{1.5*\i}) circle (3.2pt);
 \node[font=\scriptsize,red!75!black,anchor=west] at ({0.866*(\l-\j)+0.12},{1.5*\i}) {$\w$};}
\foreach \i/\j/\l/\w in {-1/1/0/1, -3/4/-1/5, -2/3/-1/4, -1/2/-1/3, 0/1/-1/2, -4/6/-2/9, -3/5/-2/8, -2/4/-2/7, -1/3/-2/6, 0/2/-2/5, 1/1/-2/4, 2/0/-2/3}{
 \fill[green!45!black] ({0.866*(\l-\j)},{1.5*\i}) circle (3.2pt);
 \node[font=\scriptsize,green!45!black,anchor=east] at ({0.866*(\l-\j)-0.12},{1.5*\i}) {$\w$};}
\end{tikzpicture}
\caption{The sets $\Lambda_\sigma(n)$ for $n=0,1,2$. We plot $(i,j,l)$ at $\bigl(\tfrac{\sqrt3}2(l-j),\tfrac32i\bigr)$. Blue, red, and green indicate points selected in the $x$, $y$, and $z$ directions, respectively. The origin is black. The numbers are the weights. Row $n$ in the $x$ direction is the horizontal line $n$ steps below the origin.}\label{fig:lattice}
\end{figure}

\begin{lemma}\label{lem:rows}
Let $0\le n\le N$ and let $\lambda\in\Lambda_x(n)$ have coordinate $s$.
\begin{enumerate}
\item We have $w_\lambda\ge g(n)+\kappa(n)\ge1$, and all three components of $\lambda$ are at least $-L$.
\item The point $\lambda$ lies on row $m$ in the $y$ direction, $m\ge0$, exactly when $s=-m$.
In this case $m\le n+\kappa(n)$, the coordinate on that row is $n+m$, and
\[
 w_\lambda+(n+m)-\mu(m)=\varphi(n)-g(m)\ge0,
\]
with equality possible only if $m>n$.
\item The point $\lambda$ lies on row $m$ in the $z$ direction, $m\ge0$, exactly when $s=n+m$.
In this case its coordinate on that row is $-n$, and
\[
 w_\lambda+(-n)-\mu(m)=g(n)-\varphi(m)>0.
\]
\end{enumerate}
Applying $\tau$ gives the corresponding assertions for $\Lambda_y(n)$ and $\Lambda_z(n)$.
In particular, if $\lambda\in\Lambda_\sigma(n)$ lies on row $m$ in a different direction $\sigma'$ with coordinate $s'$, then
\begin{equation}\label{eq:row-comparison}
 w_\lambda+s'-\mu(m)\ge0,\qquad\text{with equality only if }m>n.
\end{equation}
\end{lemma}

\begin{proof}
We have $\lambda=(-n,s,n-s)$.

(1) Since $s\le2n-\kappa(n)$, we get $w_\lambda=\mu(n)-s\ge g(n)+\kappa(n)$.
Also $n\le N$ implies $\kappa(n)\le\kappa(N)=H$, whence $-n\ge-N>-L$, $s\ge-N-H=-L$, and $n-s\ge\kappa(n)-n\ge1-N>-L$.

(2) The first assertion follows from $j=s$.
Since $-m=s\ge-n-\kappa(n)$, we have $m\le n+\kappa(n)$.
The coordinate in the $y$ direction is $l=n-s=n+m$.
We compute $w_\lambda+n+m-\mu(m)=\mu(n)+n+2m-g(m)-2m=\varphi(n)-g(m)$.
By Lemma~\ref{lem:weights}, $g(m)\le g(n+\kappa(n))\le\varphi(n)$.
Suppose $m\le n$.
If $n=0$, the only coordinate in $\Lambda_x(0)$ is $-1$, forcing $m=1$, a contradiction.
Hence $n\ge1$ and $\varphi(n)-g(m)\ge\varphi(n)-g(n)=3n>0$.

(3) The first assertion follows from $l=n-s$, and the coordinate in the $z$ direction is $i=-n$.
Since $n+m=s\le2n-\kappa(n)$, we get $m\le n-\kappa(n)$.
Write $n=T_{\kappa-1}+r$ with $\kappa=\kappa(n)$ and $r<\kappa$.
Then $m\le T_{\kappa-1}+r-\kappa<T_{\kappa-1}$, so $\kappa(m)\le\kappa-1$ and $m+\kappa(m)+1\le n$.
By Lemma~\ref{lem:weights}, $\varphi(m)<g(m+\kappa(m)+1)\le g(n)$.
Finally $w_\lambda-n-\mu(m)=\mu(n)-2n-m-\mu(m)=g(n)-g(m)-3m=g(n)-\varphi(m)$.
\end{proof}

\begin{corollary}\label{cor:disjoint}
The sets $\Lambda_\sigma(n)$ for $\sigma\in\{x,y,z\}$ and $0\le n\le N$ are pairwise disjoint and omit the origin.
\end{corollary}

\begin{proof}
Distinct rows in one direction are disjoint.
Suppose $\lambda\in\Lambda_\sigma(n)\cap\Lambda_{\sigma'}(m)$ with $\sigma\ne\sigma'$, and write $s,s'$ for its coordinates in the two directions.
Its weight in $\Lambda_{\sigma'}(m)$ is $\mu(m)-s'$, so \eqref{eq:row-comparison} gives $\mu(n)-s\ge\mu(m)-s'$.
Interchanging the roles gives the reverse inequality.
Equality would force both $m>n$ and $n>m$ by \eqref{eq:row-comparison}, a contradiction.
The origin has coordinate zero on row zero in every direction, whereas the point of $\Lambda_\sigma(0)$ has coordinate $-1$.
\end{proof}

\subsection{The linear system}\label{subsec:system}

For $\lambda\in\Lambda\cup\{O\}$ on row $n$ in direction $\sigma$, $0\le n\le N$, write $s_\lambda$ for its coordinate on that row and set
\[
 \epsilon_{\sigma,n}(\lambda)=w_\lambda+s_\lambda-\mu(n).
\]
This exponent is zero for $\lambda\in\Lambda_\sigma(n)$ and for $\lambda=O$ (when $n=0$).
For all remaining points it is nonnegative by \eqref{eq:row-comparison}.
Also $L+s_\lambda\ge0$ by Lemma~\ref{lem:rows}(1).
With unknowns $b_\lambda\in A$ for $\lambda\in\Lambda$ and $b_O=1$, consider the system
\begin{equation}\label{eq:system}
 \sum_{\lambda}\binom{L+s_\lambda}h\,t^{\epsilon_{\sigma,n}(\lambda)}\,b_\lambda=0
 \qquad(\sigma\in\{x,y,z\},\ 0\le n\le N,\ 0\le h\le3n).
\end{equation}
The sum runs over $\lambda\in\Lambda\cup\{O\}$ on row $n$ in direction $\sigma$.
The origin contributes only to the three equations for $n=0$, with value $1$.
By Lemma~\ref{lem:divisibility} below, the equations for a fixed pair $(\sigma,n)$ imply that the terms of $P_H$ on row $n$ in direction $\sigma$ add up to a multiple of $D_\sigma^{3n+1}$.

\begin{proposition}\label{prop:system}
System~\eqref{eq:system} has a unique solution $(b_\lambda)_{\lambda\in\Lambda}$ over $A$.
\end{proposition}

\begin{proof}
For each pair $(\sigma,n)$ there are $3n+1$ unknowns $b_\lambda$ with $\lambda\in\Lambda_\sigma(n)$ and as many equations, indexed by $0\le h\le3n$.
By Corollary~\ref{cor:disjoint} the unknowns for different pairs are distinct, so the coefficient matrix is square.
Order the unknowns and equations by increasing $n$.
An unknown $b_\lambda$ with $\lambda\in\Lambda_{\sigma'}(m)$ can occur in the equations for $(\sigma,n)$ only if $\lambda$ lies on row $n$ in direction $\sigma$.
If $\sigma'=\sigma$, then $m=n$.
Otherwise \eqref{eq:row-comparison} shows that either the coefficient is divisible by $t$ or $n>m$.
Thus modulo $t$ the matrix is block lower triangular in $n$, with each diagonal block a direct sum over the directions.

Put $k_0=L-n-\kappa(n)\ge0$.
The diagonal block for $(\sigma,n)$ has entries $\binom{k_0+k}h$ for $0\le h,k\le3n$.
By Vandermonde's identity $\binom{k_0+k}h=\sum_\rho\binom{k_0}{h-\rho}\binom k\rho$, this matrix is the product of a lower triangular matrix with entries $\binom{k_0}{h-\rho}$ and an upper triangular matrix with entries $\binom k\rho$.
Both have diagonal entries $1$, so the determinant is $1$.
The full determinant is therefore congruent to $1$ modulo $t$ and is a unit of $A$.
\end{proof}

\begin{example}\label{ex:rows}
Let $H\ge2$.
We solve the part with $n\le1$ modulo $t$.
On row zero in the $x$ direction, only the origin and $\lambda_0=(0,-1,1)$ of weight $1$ occur with power $t^0$.
All other coefficients are divisible by $t$.
The equation for $h=0$ reduces to $1+b_{\lambda_0}\equiv0$, so $b_{\lambda_0}\equiv-1$.
Replacing $b_{\lambda_0}$ by $-1$ gives the two terms
\[
 x^{3L}\bigl(y^{3L}z^{3L}-t\,y^{3L-3}z^{3L+3}\bigr)=x^{3L}y^{3L-3}z^{3L}D_x,
\]
which together are divisible by $D_x$.

The point $\lambda_0$ has coordinate $1$ on row one in the $y$ direction, and $\epsilon_{y,1}(\lambda_0)=1+1-\mu(1)=0$.
The only points on this row with power $t^0$ are $\lambda_0$ and the points of $\Lambda_y(1)=\{(1-s,-1,s):-3\le s\le0\}$, with weights $2,3,4,5$ in the order $s=0,-1,-2,-3$.
We can read off the residues satisfying the four equations modulo $t$ from the following multiple of $D_y^4$.
\[
\begin{aligned} &-t\,x^{3L}y^{3L-3}z^{3L-9}D_y^4\\ &\quad=-t\,x^{3L}y^{3L-3}z^{3L-9}\bigl(z^{12}-4tz^9x^3+6t^2z^6x^6-4t^3z^3x^9+t^4x^{12}\bigr).\end{aligned}
\]
The coefficient of $x^{3L}y^{3L-3}z^{3L+3}$, the monomial of $\lambda_0$ in $P_H$, is $-t$; it agrees modulo $t^2$ with the coefficient $t^{w_{\lambda_0}}b_{\lambda_0}=t\,b_{\lambda_0}$ of this monomial in $P_H$, since $b_{\lambda_0}\equiv-1\pmod t$.
The other coefficients are $4t^2,-6t^3,4t^4,-t^5$.
Since the block has determinant $1$, the solution is unique, giving $b\equiv4,-6,4,-1\pmod t$ for $s=0,-1,-2,-3$, respectively.
In Figure~\ref{fig:lattice} the points with power $t^0$ on $j=-1$ are the blue point $\lambda_0$ and four red points.
\end{example}

\subsection{Proof of Proposition~\ref{prop:PH}}\label{subsec:proofPH}

\needspace{9\baselineskip}
\begin{lemma}\label{lem:divisibility}
Let $n\ge0$ and let $\gamma_s\in A$ be given for finitely many integers $s$ satisfying $L+s\ge0$ and $L+n-s\ge0$.
Suppose that for every $0\le h\le3n$,
\[
 \sum_s\binom{L+s}h\,t^{L+s-h}\,\gamma_s=0,
\]
where terms with $h>L+s$ are taken to be zero. Then $D_x^{3n+1}$ divides $Q=\sum_s\gamma_s\,y^{3(L+s)}z^{3(L+n-s)}$ in $A[y,z]$.
\end{lemma}

\begin{proof}
Put $f(\xi)=\sum_s\gamma_s\xi^{L+s}\in A[\xi]$, a polynomial in one variable $\xi$.
After substituting $\xi=t+\nu$, the coefficient of $\nu^h$ is the sum in the hypothesis.
Hence $f(\xi)=(\xi-t)^{3n+1}f_1(\xi)$ with $f_1\in A[\xi]$.
Homogenizing $f$ to degree $2L+n$ with a second variable $\zeta$ and setting $\xi=y^3$, $\zeta=z^3$ gives $Q$, which is therefore divisible by $(y^3-tz^3)^{3n+1}=D_x^{3n+1}$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:PH}]
With the solution $(b_\lambda)$ of Proposition~\ref{prop:system}, put
\[
 P_H=\sum_{\lambda=(i,j,l)\in\Lambda\cup\{O\}}t^{w_\lambda}b_\lambda\,x^{3L+3i}y^{3L+3j}z^{3L+3l}.
\]
All exponents are nonnegative by Lemma~\ref{lem:rows}(1), and $P_H$ is homogeneous of degree $9L$.
Since $w_\lambda\ge1$ on $\Lambda$, we have $P_H\equiv\Delta^{3L}\pmod t$.

To show $P_H\in J_x^{3L+1}+t^{\Gamma_H}S$, write $P_H=\sum_ix^{3L+3i}Q_i$ with $Q_i\in A[y,z]$.
Terms with $i\ge1$ are divisible by $x^{3L+3}$ and hence belong to $J_x^{3L+1}$.

Suppose $i=-n$ with $0\le n\le N$.
Then $Q_{-n}$ is the sum over row $n$ in the $x$ direction.
Setting $\gamma_s=t^{w_\lambda}b_\lambda$ for $s=s_\lambda$ gives $Q_{-n}=\sum_s\gamma_sy^{3(L+s)}z^{3(L+n-s)}$.
We have $t^{w_\lambda+L+s_\lambda-h}=t^{L+\mu(n)-h}\,t^{\epsilon_{x,n}(\lambda)}$ with $L+\mu(n)-h\ge L+g(n)-n>0$.
Thus the sum in Lemma~\ref{lem:divisibility} is $t^{L+\mu(n)-h}$ times the left side of \eqref{eq:system} and vanishes.
Consequently $D_x^{3n+1}$ divides $Q_{-n}$ and $x^{3L-3n}Q_{-n}\in(x^{3L-3n}D_x^{3n+1})\subset J_x^{3L+1}$.

Now suppose $i=-n$ with $N<n\le L$.
A contributing point $\lambda$ on row $n$ in the $x$ direction is neither the origin nor a point selected in the $x$ direction.
It belongs to $\Lambda_y(m)$ or $\Lambda_z(m)$ for some $m\le N$.
Apply Lemma~\ref{lem:rows} to $\lambda$ with the directions permuted cyclically and with the roles of $n$ and $m$ exchanged: its coordinate $s'$ on row $n$ in the $x$ direction is $n+m$ if $\lambda\in\Lambda_z(m)$ and $-m$ if $\lambda\in\Lambda_y(m)$, and both are at most $2n$.
By \eqref{eq:row-comparison} in the same form and Lemma~\ref{lem:weights},
\[
 w_\lambda\ge\mu(n)-s'\ge\mu(n)-2n=g(n)\ge g(N)=\Gamma_H.
\]
Thus $Q_{-n}\in t^{\Gamma_H}A[y,z]$. No row with $n>L$ contributes, since no component is less than $-L$.

This proves $P_H\in J_x^{3L+1}+t^{\Gamma_H}S$.
The set $\Lambda$, the weights, and \eqref{eq:system} are invariant under $\tau$ and cyclic permutation of the variables.
The same argument, with the equations of \eqref{eq:system} for $\sigma=y$ and $\sigma=z$ and with Lemmas~\ref{lem:rows} and~\ref{lem:divisibility} permuted cyclically, therefore applies to the rows in the $y$ and $z$ directions and gives the statements for $J_y$ and $J_z$.
\end{proof}

\section{Frobenius maps modulo powers of \texorpdfstring{$t$}{t} and weak \texorpdfstring{$F$}{F}-regularity}\label{sec:frobenius}

We twist the Frobenius trace of $S$ by a product of a power of $P_H$ and a power of $\Delta$ to obtain the maps $\Fe B\to B/t^MB$ required by Proposition~\ref{prop:criterion}, and deduce that $R$ is weakly $F$-regular (Theorem~\ref{thm:weak}).

Let $q=p^e$.
Since $\Fp$ is perfect, $\Fe\Fp[t,x,y,z]$ is free with basis $\Fe\nu$ for the monomials $\nu$ with every exponent less than $q$.
Localizing at $\Fp[t]\setminus(t)$ gives the same basis for the free $S$-module $\Fe S$.
Let $\Tr\colon\Fe S\to S$ be the $S$-linear map extracting the coefficient of $\Fe\bigl((txyz)^{q-1}\bigr)$.
For $h\in S$ homogeneous of degree $D$, the trace $\Tr(\Fe h)$ is homogeneous of degree $(D-3(q-1))/q$ and vanishes if this number is not a nonnegative integer.
Indeed, by uniqueness of the expansion $h=\sum_\nu s_\nu^q\nu$, each $s_\nu^q\nu$ is homogeneous of degree $D$.

\begin{lemma}\label{lem:frobenius-power}
If $J$ is an ideal of $S$ generated by two elements and $n\ge0$, then $J^{qn+q-1}\subset(J^n)^{[q]}$.
\end{lemma}

\begin{proof}
Write $J=(f,g)$.
The ideal $J^{qn+q-1}$ is generated by $f^\alpha g^\beta$ with $\alpha+\beta=qn+q-1$.
Write $\alpha=q\alpha'+\alpha''$ and $\beta=q\beta'+\beta''$ with $0\le\alpha'',\beta''<q$.
Since $\alpha''+\beta''\le2q-2$, we get $q(\alpha'+\beta')\ge qn-q+1$, hence $\alpha'+\beta'\ge n$.
Thus $f^\alpha g^\beta\in(f^{\alpha'}g^{\beta'})^qS\subset(J^n)^{[q]}$.
\end{proof}

\begin{proposition}\label{prop:map}
Let $\ell,H\ge1$ and $L=T_H$.
Suppose $q=p^e$ satisfies $\ell(3L+4)\le q-1$ and $M\ge1$ satisfies $Mq\le\Gamma_H$.
For each $0\le j<q$ there exists a $B$-linear map $\Phi$ with
\[
 \Phi\colon\Fe B\longrightarrow B/t^MB,\qquad \Phi\bigl(\Fe(t^j\delta^\ell)\bigr)=1.
\]
\end{proposition}

The case $j=0$ gives Theorem~\ref{thm:weak}.
The cases $j>0$ are used only in the proof of Proposition~\ref{prop:denominator}.

\begin{proof}
Using $P_H$ from Proposition~\ref{prop:PH}, set
\[
 G=P_H^\ell\,\Delta^{q-1-\ell(3L+4)}.
\]
Then $G$ is homogeneous of degree $9L\ell+3(q-1-3L\ell-4\ell)=3(q-1)-12\ell$ and $G\equiv\Delta^{q-1-4\ell}\pmod t$.
Since $\Delta\in J_\sigma$, $P_H^\ell\in J_\sigma^{\ell(3L+1)}+t^{\Gamma_H}S$, and $\Gamma_H\ge Mq$, we get
\begin{equation}\label{eq:G}
 G\in J_\sigma^{\ell(3L+1)+q-1-\ell(3L+4)}+t^{Mq}S=J_\sigma^{q-1-3\ell}+t^{Mq}S\qquad(\sigma=x,y,z).
\end{equation}

Since $3\ell<q$, the nonnegative $B$-degrees congruent to $3\ell$ modulo $q$ are exactly $D=qn+3\ell$ with $n\ge0$.
Define $\Phi_0\colon\Fe B\to S/t^MS$ on $h\in B_{qn+3\ell}$ by
\begin{equation}\label{eq:Phi}
 \Phi_0(\Fe h)=\Tr\bigl(\Fe(t^{q-1-j}Gh)\bigr)\bmod t^M,
\end{equation}
and set it equal to zero on homogeneous elements of all other degrees.

\emph{Linearity.} For $r\in B_m$ and $h\in B_D$, we have $r\cdot\Fe h=\Fe(r^qh)$ with $r^qh\in B_{qm+D}$.
The congruences $D\equiv3\ell$ and $qm+D\equiv3\ell\pmod q$ are equivalent.
By $S$-linearity of $\Tr$, $\Phi_0(\Fe(r^qh))=r\,\Phi_0(\Fe h)$.
Thus $\Phi_0$ is $B$-linear.

\emph{Image.} Let $h\in B_{qn+3\ell}$.
Since $t^{q-1-j}Gh$ has degree $4qn+3(q-1)$, the image $\Phi_0(\Fe h)$ is homogeneous of degree $4n$.
From $h\in J_\sigma^{qn+3\ell}$ and \eqref{eq:G} we get $t^{q-1-j}Gh\in J_\sigma^{qn+q-1}+t^{Mq}S$.
By Lemma~\ref{lem:frobenius-power}, the latter ideal is contained in $(J_\sigma^n)^{[q]}+t^{Mq}S$, which $\Tr$ sends into $J_\sigma^n+t^MS$.
Thus by Lemma~\ref{lem:split}(1) the image $\Phi_0(\Fe h)$ is represented by an element of $B_n+t^MS_{4n}$.
Lemma~\ref{lem:split}(2) gives $(B+t^MS)/t^MS\cong B/t^MB$, so $\Phi_0$ takes values in $B/t^MB$.

\emph{Normalization.} For $h=t^j\delta^\ell\in B_{3\ell}$ we have $t^{q-1-j}Gh=t^{q-1}G\Delta^{4\ell}$.
Since $G\Delta^{4\ell}\equiv\Delta^{q-1}\pmod t$, this product is congruent to $(txyz)^{q-1}$ modulo $t^q$.
As $\Fe(t^qs)=t\cdot\Fe s$, the element $\Phi_0(\Fe h)$ of $A/t^MA$ is congruent to $1$ modulo $t$, hence is a unit $\epsilon$.
Set $\Phi=\epsilon^{-1}\Phi_0$.
\end{proof}

\begin{theorem}\label{thm:weak}
The ring $R$ is weakly $F$-regular.
\end{theorem}

\begin{proof}
Fix $\ell,M\ge1$.
For sufficiently large $q=p^e$ take $H$ maximal with $\ell(3T_H+4)\le q-1$.
Maximality gives $(H+1)(H+2)>2(q-1-4\ell)/(3\ell)$, while $T_H\le q/(3\ell)$ gives $H<\sqrt{2q/(3\ell)}$.
Hence $H=\sqrt{2q/(3\ell)}+O_\ell(1)$ and
\[
 \Gamma_H=\frac{H(H-1)(H-2)}2=\sqrt{\frac2{27}}\,\ell^{-3/2}q^{3/2}+O_\ell(q).
\]
In particular $\Gamma_H/q\to\infty$, so $Mq\le\Gamma_H$ for all sufficiently large $q$.
Proposition~\ref{prop:map} with $j=0$ now gives the hypothesis of Proposition~\ref{prop:criterion}.
\end{proof}

\section{Containment on the generic fiber}\label{sec:generic}

We prove that, after $t$ is inverted, every element of $\BK$ of positive degree multiplies $X^{2q}$ into $I^{[q]}\BK$, for every $q$ (Theorem~\ref{thm:generic}).
Hence $X^2$ lies in the tight closure of $I$ in every localization of $\BK$, and $R$ is not strongly $F$-regular (Corollary~\ref{cor:not-strong}).
The proof restricts forms in powers of the $J_\sigma$ to the three sides of the coordinate triangle $xyz=0$ and lifts decompositions from the sides.

We work in $\SK=K[x,y,z]$ and write $J_\sigma$ for $J_\sigma\SK$. Lemma~\ref{lem:monic} holds over $\SK$.

\subsection{Forms on the sides of the triangle}

For $d,m\ge0$ put
\[
 V(d,m)=J_x^m\cap J_y^m\cap J_z^m\cap(\SK)_{d+3m}.
\]
Base change to $K$ in Lemma~\ref{lem:split} gives $(\BK)_n=V(n,n)$ for $n\ge0$.
Directly from the definition we have $\Delta V(d,m-1)\subset V(d,m)$ for $m\ge1$, $V(d,m)V(d',m')\subset V(d+d',m+m')$, and $\sigma^qV(d,m)\subset V(d+q,m)$.

For $d\ge0$ and $s\in\mathbb Z$, let $W(d,s)$ consist of triples of binary forms of degree $d$
\[
 (f_x(y,z),\ f_y(z,x),\ f_z(x,y))
\]
satisfying
\begin{equation}\label{eq:gluing}
\begin{gathered}f_y(1,0)=(-t)^sf_x(0,1),\qquad f_z(1,0)=(-t)^sf_y(0,1),\\ f_x(1,0)=(-t)^sf_z(0,1).\end{gathered}
\end{equation}
Here $f_x(0,1)$ denotes evaluation at $(y,z)=(0,1)$ and $f_y(1,0)$ evaluation at $(z,x)=(1,0)$.
View $f_\sigma$ as a form on the side $\sigma=0$ of the triangle.
Equations~\eqref{eq:gluing} compare the values on adjacent sides at their common vertex.
For $d\ge1$ the three conditions in \eqref{eq:gluing} involve disjoint sets of coefficients, so $\dim_KW(d,s)=3(d+1)-3=3d$.
Componentwise multiplication gives $W(d,s)\times W(d',s')\to W(d+d',s+s')$.

For $F\in V(d,m)$, Lemma~\ref{lem:monic} shows that $D_x^m$ divides $F(0,y,z)$. Set
\[
 \rho_m(F)=\Bigl(\frac{F(0,y,z)}{D_x^m},\ \frac{F(x,0,z)}{D_y^m},\ \frac{F(x,y,0)}{D_z^m}\Bigr).
\]
Since $D_x(0,1)=-t$ and $D_y(1,0)=1$, evaluating $F$ at $(0,0,1)$ in two ways gives $f_y(1,0)=F(0,0,1)=(-t)^mf_x(0,1)$.
Thus $\rho_m\colon V(d,m)\to W(d,m)$ is linear and satisfies $\rho_{m+m'}(FF')=\rho_m(F)\rho_{m'}(F')$.

\needspace{8\baselineskip}
\begin{lemma}\label{lem:restriction}
Let $d\ge1$ and $m\ge0$.
\begin{enumerate}
\item $\dim_KV(d,m)=\binom{d+2}2+3md$.
\item The map $\rho_m$ is surjective. Its kernel is $\Delta V(d,m-1)$ if $m\ge1$, and $\Delta(\SK)_{d-3}$ if $m=0$.
\item The map $(\SK)_{d+3m}\to\bigoplus_\sigma(\SK/J_\sigma^m)_{d+3m}$ is surjective.
\end{enumerate}
\end{lemma}

\begin{proof}
We first compute the kernel.
If $F\in\ker\rho_m$, then $x,y,z$ all divide $F$, so $F=\Delta F'$.
For $m\ge1$ write $F'=\sum_\alpha x^\alpha F'_\alpha$.
The coefficient of $x^\alpha$ in $F$ is $yzF'_{\alpha-1}$ for $\alpha\ge1$.
In $K[y,z]$ the polynomial $D_x$ is relatively prime to $y$ and $z$.
Thus for $1\le\alpha<m$, divisibility of $yzF'_{\alpha-1}$ by $D_x^{m-\alpha}$ implies $D_x^{(m-1)-(\alpha-1)}\mid F'_{\alpha-1}$.
By Lemma~\ref{lem:monic}, $F'\in J_x^{m-1}$, and by cyclic permutation $F'\in V(d,m-1)$.
The reverse inclusion is immediate, as is the case $m=0$.

The map in (3) has kernel $V(d,m)$.
Counting the basis elements of Lemma~\ref{lem:monic} gives target dimension $9m(m+1)/2$ (the exponent of $z$ is nonnegative since $d\ge0$).
Therefore
\[
 \dim V(d,m)\ge\binom{d+3m+2}2-\frac{9m(m+1)}2=\binom{d+2}2+3md.
\]
On the other hand, the kernel calculation and $\dim W(d,m)=3d$ give $\dim V(d,m)\le\dim V(d,m-1)+3d$ for $m\ge1$.
Starting with $V(d,0)=(\SK)_d$, induction gives $\dim V(d,m)\le\binom{d+2}2+3md$.
Equality follows, proving (1) and surjectivity in (3).
The image of $\rho_m$ has dimension $\dim V(d,m)-\dim V(d,m-1)=3d$ for $m\ge1$ and $\binom{d+2}2-\binom{d-1}2=3d$ for $m=0$.
Both equal $\dim W(d,m)$, proving surjectivity of $\rho_m$.
\end{proof}

\subsection{Decomposition using \texorpdfstring{$u^q$ and $v^q$}{powers of u and v}}

We compute $\bar u=\rho_1(u)$ and $\bar v=\rho_1(v)$ in $W(1,1)$.
On $x=0$ we have $X=0$, $Y=-tyD_x$, and $Z=zD_x$.
Cyclic permutation gives the remaining sides.
We obtain
\[
 \begin{array}{c|ccc}
 &x=0&y=0&z=0\\ \hline
 \bar u&ty&x&-tx-y\\
 \bar v&-ty-z&tz&y
 \end{array}
\]
On each side the components of $\bar u$ and $\bar v$ are linearly independent linear forms.

\begin{lemma}\label{lem:edge}
For every $m\in\mathbb Z$ the map
\[
 W(q+1,m-q)^2\longrightarrow W(2q+1,m),\qquad(\xi_1,\xi_2)\longmapsto\bar u^q\xi_1+\bar v^q\xi_2
\]
is surjective.
\end{lemma}

\begin{proof}
Since $\bar u^q,\bar v^q\in W(q,q)$, the map is well defined.
To find its kernel, suppose $\bar u^q\xi_1+\bar v^q\xi_2=0$.
On each side the restrictions of $\bar u$ and $\bar v$ are relatively prime, so there is a triple $k=(k_x,k_y,k_z)$ of linear forms with $\xi_1=\bar v^qk$ and $\xi_2=-\bar u^qk$.
At $(0,0,1)$ the compatibility condition for $\xi_1$ reads $\bar v_y(1,0)^qk_y(1,0)=(-t)^{m-q}\bar v_x(0,1)^qk_x(0,1)$.
If $\bar v_x(0,1)\ne0$, using $\bar v_y(1,0)=(-t)\bar v_x(0,1)$ gives $k_y(1,0)=(-t)^{m-2q}k_x(0,1)$.
If $\bar v_x(0,1)=0$, then $\bar u_x(0,1)\ne0$ and the condition for $\xi_2$ gives the same equality.
The argument at the other vertices is identical, so $k\in W(1,m-2q)$.
Conversely each such $k$ gives a kernel element.
Negative values of $m-2q$ are allowed since $t$ is a unit in $K$.
Thus the kernel has dimension three and the image has dimension $6(q+1)-3=3(2q+1)=\dim W(2q+1,m)$.
\end{proof}

\begin{lemma}\label{lem:descent}
For $m\ge q$ and $m\ge1$ we have
\[
 V(2q+1,m)=u^qV(q+1,m-q)+v^qV(q+1,m-q)+\Delta V(2q+1,m-1).
\]
\end{lemma}

\begin{proof}
The right side is contained in the left since $u,v\in V(1,1)$.
Given $F\in V(2q+1,m)$, Lemma~\ref{lem:edge} gives $\rho_m(F)=\bar u^q\xi_1+\bar v^q\xi_2$ with $\xi_i\in W(q+1,m-q)$.
By Lemma~\ref{lem:restriction}(2) we may lift $\xi_i=\rho_{m-q}(F_i)$ with $F_i\in V(q+1,m-q)$.
Multiplicativity gives $F-u^qF_1-v^qF_2\in\ker\rho_m=\Delta V(2q+1,m-1)$.
\end{proof}

\subsection{Decomposition using \texorpdfstring{$x^q,y^q,z^q$}{powers of x, y, z}}

\begin{lemma}\label{lem:last}
For $m=q+1$ we have
\[
 V(2q+1,m)=x^qV(q+1,m)+y^qV(q+1,m)+z^qV(q+1,m).
\]
\end{lemma}

\begin{proof}
The inclusion from right to left is clear.
Let $F\in V(2q+1,m)$.
Since $\deg F=5q+4>3(q-1)$, every monomial has exponent at least $q$ in some variable.
Write $F=x^qh_x+y^qh_y+z^qh_z$ with $h_\sigma\in(\SK)_{4q+4}$.
Put $\vec x=(x^q,y^q,z^q)^{\mathrm T}$ and $\vec h=(h_x,h_y,h_z)^{\mathrm T}$.

Work in $\SK/J_x^m$.
The monomials of Lemma~\ref{lem:monic} satisfy $\alpha+\beta\le3m-1$.
Thus for $k\ge3m-1$ the degree-$k$ basis is indexed by all pairs $(\alpha,\beta)$ with $\alpha<m$ and $\beta<3(m-\alpha)$.
Multiplication by $z^q$ carries this basis bijectively onto the degree-$(k+q)$ basis, inducing an isomorphism $(\SK/J_x^m)_k\to(\SK/J_x^m)_{k+q}$.
Since $4q+4=(3m+1)+q$, we may write $h_x=z^q\bar r$ and $h_y=z^q\bar s$ in the quotient with $\bar r,\bar s\in(\SK/J_x^m)_{3m+1}$.
As $F\in J_x^m$, we have $z^q(x^q\bar r+y^q\bar s+h_z)=0$.
Injectivity gives $h_z=-x^q\bar r-y^q\bar s$.
Thus
\[
 \vec h=\Omega_x\vec x\quad\text{in }\SK/J_x^m,\qquad
 \Omega_x=\begin{pmatrix}0&0&\bar r\\0&0&\bar s\\-\bar r&-\bar s&0\end{pmatrix}.
\]
Cyclic permutation gives alternating matrices $\Omega_y,\Omega_z$ with zero diagonal satisfying $\vec h=\Omega_\sigma\vec x$ in the other two quotients.

By Lemma~\ref{lem:restriction}(3) with $d=1$, for each $k<k'$ there is a form $\omega_{kk'}$ of degree $3m+1$ whose images in the three quotients are the $(k,k')$ entries of $\Omega_x,\Omega_y,\Omega_z$, respectively.
Form the alternating matrix $\Omega$ with these upper triangular entries and zero diagonal.
Then $\Omega\equiv\Omega_\sigma\pmod{J_\sigma^m}$.
Set $\vec h'=\vec h-\Omega\vec x$.
Writing $x_k$ for the entries of $\vec x$, we have $\vec x^{\mathrm T}\Omega\vec x=\sum_{k<k'}\omega_{kk'}(x_kx_{k'}-x_{k'}x_k)=0$ even in characteristic two.
Hence $\vec x^{\mathrm T}\vec h'=F$.
Each entry of $\vec h'$ belongs to every $J_\sigma^m$, hence to $V(q+1,m)$.
\end{proof}

\begin{theorem}\label{thm:generic}
For every $q=p^e$ we have
\[
 (\BK)_{2q+1}\subset I^{[q]}\BK,\qquad(\BK)_+X^{2q}\subset I^{[q]}\BK.
\]
In particular $\delta X^{2q}\in I^{[q]}\BK$, and $X^2\in(IE)^*$ for each of $E=\BK$, $R[1/t]$, and $R_\pp$.
\end{theorem}

\begin{proof}
Apply Lemma~\ref{lem:descent} successively for $m=2q+1,2q,\dots,q+2$.
At the step $m=2q+1-k$, the coefficients lie in $V(q+1,q+1-k)$ and the terms carry a factor $\Delta^k$.
Since $\Delta^kV(q+1,q+1-k)\subset V(q+1,q+1)=(\BK)_{q+1}$, we get
\[
 (\BK)_{2q+1}=V(2q+1,2q+1)\subset u^q(\BK)_{q+1}+v^q(\BK)_{q+1}+\Delta^qV(2q+1,q+1).
\]
By Lemma~\ref{lem:last} and $\Delta^qx^q=a^q$ and its cyclic variants, $\Delta^qV(2q+1,q+1)\subset a^q(\BK)_{q+1}+b^q(\BK)_{q+1}+c^q(\BK)_{q+1}$.
Hence $(\BK)_{2q+1}\subset I^{[q]}\BK$.
Since $\BK$ is generated in degree one over $K$, the second inclusion follows from $rX^{2q}\in(\BK)_{2q+1}$ for $r\in(\BK)_1$.
Now $\delta\in(\BK)_3$ is nonzero, and each $E$ is a localization of $\BK$, proving the last assertion.
\end{proof}

\begin{corollary}\label{cor:not-strong}
For every $e\ge1$ the map $R\to\Fe R$, $1\mapsto\Fe\delta$, fails to be pure. In particular, $R$ is not strongly $F$-regular.
\end{corollary}

\begin{proof}
Put $q=p^e$.
By Theorem~\ref{thm:generic}, $\delta X^{2q}\in I^{[q]}\BK$, so $t^s\delta X^{2q}\in I^{[q]}B$ for some $s\ge0$.
Choose $h$ with $qh\ge s$ and set $\zeta=t^hX^2$.
Then $\zeta^q\delta=t^{qh}\delta X^{2q}\in I^{[q]}R$.
Tensoring the map $R\to\Fe R$ with $R/IR$ gives
\[
 R/IR\longrightarrow\Fe R\otimes_RR/IR=\Fe(R/I^{[q]}R),\qquad\bar\zeta\longmapsto\Fe(\zeta^q\delta)=0.
\]
But $R/IR\cong A[X]/(X^3)$ is free over $A$ with basis $1,X,X^2$, so $\bar\zeta=t^hX^2\ne0$.
Thus the map is not injective after tensoring with $R/IR$, so it is not pure.
\end{proof}

\section{Tight closure after inverting \texorpdfstring{$t$}{t}}\label{sec:closure}

By Theorem~\ref{thm:generic}, $X^2$ lies in the tight closure of $I$ after $t$ is inverted.
In this section we show that the tight closure is no larger (Theorem~\ref{thm:closure}), which completes the proofs of Theorems~\ref{thm:main} and~\ref{thm:one-element}.
We then bound from below the power of $t$ needed to clear the denominator in each containment $\delta X^{2q}\in I^{[q]}\BK$ (Proposition~\ref{prop:denominator}), show that $\pp$ is stable under every $R$-linear map $\Fe R\to R$ (Proposition~\ref{prop:p-compatible}), and record the consequences for principal open sets of $\operatorname{Spec}R$ (Corollary~\ref{cor:sheaf}).

\subsection{The tight closure of \texorpdfstring{$IE$}{IE} and the proof of Theorems~\ref{thm:main} and~\ref{thm:one-element}}

\begin{theorem}\label{thm:closure}
For each of $E=\BK$, $R[1/t]$, and $R_\pp$ we have
\[
 (IE)^*=IE+X^2E\ne IE.
\]
\end{theorem}

\begin{proof}
By Corollary~\ref{cor:properties}(1), $E/IE\cong K[X]/(X^3)$, so the only ideals containing $IE$ are $IE$, $IE+X^2E$, $IE+XE$, and $E$.
Theorem~\ref{thm:generic} gives $X^2\in(IE)^*$, while $X^2\notin IE$.
It remains to exclude $X$ from $(IE)^*$.
Since both maps $\BK\to R[1/t]\to R_\pp$ are localizations and tight closure membership persists under localization, it suffices to prove $X\notin(IR_\pp)^*$.

Suppose $X\in(IR_\pp)^*$.
By Lemma~\ref{lem:delta}(2) there exists $\ell\ge1$ with $\delta^\ell X^q\in I^{[q]}R_\pp$ for all sufficiently large $q$.
Since $R_\pp$ is the localization of $\BK$ at $(\BK)_+$, for each such $q$ some $s\in\BK\setminus(\BK)_+$ satisfies $s\delta^\ell X^q\in I^{[q]}\BK$.
The constant component $s_0\in K$ is nonzero and $I^{[q]}\BK$ is homogeneous.
Taking the component of degree $3\ell+q$ gives $\delta^\ell X^q\in I^{[q]}\BK$.
Choose such a $q>12\ell$.
The coefficients of the $q$th powers of the generators may be taken in $(\BK)_{3\ell}\subset(\SK)_{12\ell}$.
Collecting the terms in $a^q,b^q,c^q$, write
\[
 \Delta^{4\ell}X^q=u^qC_1+v^qC_2+\Delta^qF\qquad(C_1,C_2\in(\SK)_{12\ell},\ F\in\SK).
\]

On the side $x=0$ both $X$ and $\Delta$ vanish, while $u=tyD_x$ and $v=-(ty+z)D_x$. Dividing by $D_x^q$ gives
\[
 (ty)^qC_1(0,y,z)+(-ty-z)^qC_2(0,y,z)=0.
\]
Since $ty$ and $ty+z$ are relatively prime and $\deg C_i<q$, we get $C_1(0,y,z)=C_2(0,y,z)=0$.
The same argument on the other sides shows that $\Delta$ divides both $C_1$ and $C_2$.
Dividing by $\Delta$ gives an equation of the same form, lowering both exponents of $\Delta$ by one and the degrees of the $C_i$ by three.
After $4\ell$ iterations we obtain
\[
 X^q=\alpha u^q+\beta v^q+\Delta^{q-4\ell}F'\qquad(\alpha,\beta\in K).
\]
Restricting to $x=0$ gives $\alpha(ty)^q+\beta(-ty-z)^q=0$, whence $\alpha=\beta=0$.
Thus $\Delta$ divides $X^q$, so in particular $y$ divides $X^q$.
But $X(x,0,z)=x(z^3-tx^3)\ne0$, contradicting $y\mid X$.
\end{proof}

\begin{proof}[Proof of Theorems~\ref{thm:main} and~\ref{thm:one-element}]
Take $R$ and $\pp$ as in Definition~\ref{def:ring} and $\delta,I,X$ as in Corollary~\ref{cor:properties}.
Corollary~\ref{cor:properties}(3) gives the ring-theoretic properties of $R$ and of $\pp$.
The ring $R$ is weakly $F$-regular by Theorem~\ref{thm:weak}, and the failure of purity for $\delta$ is Corollary~\ref{cor:not-strong}.
Corollary~\ref{cor:properties}(1) gives $R/IR\cong A[X]/(X^3)$ and $E/IE\cong K[X]/(X^3)$ for $E=R[1/t]$ and $E=R_\pp$, while Theorem~\ref{thm:closure} gives $(IE)^*=IE+X^2E\ne IE$.
In particular $R_\pp$ is not weakly $F$-regular, so $R$ is not $F$-regular.
Weak $F$-regularity gives $(IR)^*R[1/t]=IR[1/t]$, which differs from $(IR[1/t])^*=IR[1/t]+X^2R[1/t]$, and the quotient of the two is spanned over $K$ by the class of $X^2$.
\end{proof}

\subsection{Growth of the required power of \texorpdfstring{$t$}{t}}\label{sec:further}

\begin{proposition}\label{prop:denominator}
For $q=p^e$ let $s_q$ be the least $s\ge0$ such that $t^s\delta X^{2q}\in I^{[q]}B$. Such an $s$ exists by Theorem~\ref{thm:generic}.
Then $s_q$ is also the least $s\ge0$ such that $t^s\delta X^{2q}\in I^{[q]}R$, and
\[
 \liminf_{q\to\infty}\frac{s_q}{q^{3/2}}\ge\sqrt{\frac2{27}}.
\]
\end{proposition}

\begin{proof}
For the first assertion, suppose that $t^s\delta X^{2q}\in I^{[q]}R$.
Then $g\,t^s\delta X^{2q}\in I^{[q]}B$ for some $g\in B\setminus\mm$.
The element $t^s\delta X^{2q}$ and the ideal $I^{[q]}B$ are homogeneous, so the component of degree $2q+3$ gives $g_0\,t^s\delta X^{2q}\in I^{[q]}B$, where $g_0\in B_0=A$ is the component of $g$ of degree zero.
Since $g\notin\mm=tB+B_+$, the element $g_0$ is a unit of $A$, whence $t^s\delta X^{2q}\in I^{[q]}B$.
The converse is clear.

For the bound, write $s_q=qh+j$ with $0\le j<q$.
For $q$ sufficiently large take $H$ maximal as in the proof of Theorem~\ref{thm:weak} with $\ell=1$ and set $M=\lfloor\Gamma_H/q\rfloor\ge1$.
Choose $\Phi$ from Proposition~\ref{prop:map} with $\Phi(\Fe(t^j\delta))=1$.
Applying it to $t^{s_q}\delta X^{2q}=(t^hX^2)^q\,t^j\delta$ gives $t^hX^2\in I+t^MB$.
Since $X^2$ is a basis element of the free $A$-module $B/I=A[X]/(X^3)$, we have $h\ge M$.
Thus $s_q\ge qM\ge\Gamma_H-q$.
The result follows from $\Gamma_H=\sqrt{2/27}\,q^{3/2}+O(q)$.
\end{proof}

Proposition~\ref{prop:denominator} quantifies a consequence of weak $F$-regularity.
Since $R/IR$ is free over $A$ with basis $1,X,X^2$ and $(IR)^*=IR$, no $t^hX^2$ with $h\ge0$ lies in $(IR)^*$.
For the multiplier $\delta$, the relation $\delta(t^hX^2)^q\in I^{[q]}R$ holds exactly when $s_q\le hq$.
Hence weak $F$-regularity alone implies that $s_q/q$ is unbounded, and the proposition shows that $s_q$ is at least a positive multiple of $q^{3/2}$ for all large $q$.

\subsection{The prime \texorpdfstring{$\pp$}{p} and Frobenius maps}

\begin{proposition}\label{prop:p-compatible}
For every $e\ge1$ and every $R$-linear map $\theta\colon\Fe R\to R$, we have $\theta(\Fe\pp)\subseteq\pp$.
\end{proposition}

\begin{proof}
Let $q=p^e$ and $b_0\in\pp$.
By Theorem~\ref{thm:generic}, $(\BK)_+X^{2q}\subset I^{[q]}\BK$.
Hence $\pp R_\pp\cdot X^{2q}\subset I^{[q]}R_\pp$ and $b_0X^{2q}\in I^{[q]}R_\pp$.
Applying the localization of $\theta$ at $\pp$ gives $\theta(\Fe b_0)X^2\in IR_\pp$.
Since $X^2\notin IR_\pp$, the element $\theta(\Fe b_0)$ cannot be a unit in $R_\pp$, so $\theta(\Fe b_0)\in\pp R_\pp\cap R=\pp$.
\end{proof}

In particular, the maps of Section~\ref{sec:frobenius} cannot be lifted to $R$-valued maps while keeping the value at $\Fe\delta^\ell$ a unit.

\subsection{Principal open sets: semi \texorpdfstring{$F$}{F}-regularity and quasi-coherence}\label{subsec:epstein}

Epstein calls a Noetherian ring $E$ of characteristic $p$ \term{semi $F$-regular} if $E[1/f]$ is weakly $F$-regular for every $f\in E$ \cite[Theorem 4.15(d), Definition 4.16]{Ep}.
We have the implications
\[
 \text{strongly $F$-regular}\ \Longrightarrow\ \text{$F$-regular}\ \Longrightarrow\ \text{semi $F$-regular}\ \Longrightarrow\ \text{weakly $F$-regular}.
\]
The first holds because strong $F$-regularity passes to localizations and implies weak $F$-regularity (Section~\ref{sec:reduction}).
The other two follow from the definitions and are stated in \cite[Proposition 4.18]{Ep}.
Epstein asks whether semi $F$-regularity is equivalent to weak $F$-regularity \cite[the question before Proposition 4.20]{Ep}.
Only the rightmost property holds for the ring $R$ of Definition~\ref{def:ring}: it is weakly $F$-regular by Theorem~\ref{thm:weak}, and $R[1/t]$ is not weakly $F$-regular by Theorem~\ref{thm:closure}.
Thus $R$ answers Epstein's question in the negative, even for local rings.
The ring $R$ does not decide the converses of the first two implications.

For an ideal $\ia$ of a Noetherian $\Fp$-algebra $E$, Epstein defines the tight closure $(\widetilde{\ia})^*$ of the coherent ideal sheaf $\widetilde{\ia}$ on $\operatorname{Spec}E$.
It is a sheaf of ideals whose sections on each affine open subset form the tight closure, in the coordinate ring of that subset, of the ideal of sections of $\widetilde{\ia}$ \cite[Theorem 2.5, Remark 4.13]{Ep}.
We write $D(t)=\operatorname{Spec}R[1/t]$ for the principal open subset of $\operatorname{Spec}R$ defined by $t$.

\begin{corollary}\label{cor:sheaf}
The tight closure $\mathcal J=(\widetilde{IR})^*$ of the coherent ideal sheaf $\widetilde{IR}$ on $\operatorname{Spec}R$, in Epstein's sense, is not quasi-coherent.
In fact $\mathcal J(\operatorname{Spec}R)=IR$, whereas
\[
 \mathcal J(D(t)) \big/ \mathcal J(\operatorname{Spec}R)R[1/t]=K\cdot\overline{X^2}.
\]
\end{corollary}

\begin{proof}
Since $R$ is a Noetherian $\Fp$-algebra, \cite[Theorem 2.5, Remark 4.13, Theorem 4.14]{Ep} applies, and the sections of $\mathcal J$ on an affine open set are given by tight closure in its coordinate ring.
This gives $\mathcal J(\operatorname{Spec}R)=(IR)^*=IR$ by Theorem~\ref{thm:weak} and $\mathcal J(D(t))=(IR[1/t])^*=IR[1/t]+X^2R[1/t]$ by Theorem~\ref{thm:closure}.
Since $R[1/t]/IR[1/t]\cong K[X]/(X^3)$ by Corollary~\ref{cor:properties}(1), the quotient is the one-dimensional $K$-vector space spanned by the class of $X^2$.
If $\mathcal J$ were quasi-coherent, the map $\mathcal J(\operatorname{Spec}R)\otimes_RR[1/t]\to\mathcal J(D(t))$ would be an isomorphism.
\end{proof}

The only open neighborhood of the closed point of the local scheme $\operatorname{Spec}R$ is $\operatorname{Spec}R$ itself.
By Corollary~\ref{cor:properties}(1), the ring $R/IR\cong A[X]/(X^3)$ is free over $A$ with basis $1,X,X^2$, so $t^iX^2\notin IR$ for every $i\ge0$.
Thus the section $X^2$ of $\mathcal J$ on $D(t)$ does not extend to a section of $\mathcal J$ on $\operatorname{Spec}R$, even after multiplication by a power of $t$.

\section{Test ideals, the anticanonical algebra, the \texorpdfstring{$F$}{F}-signature, and splinters}\label{sec:tests}

This section proves Theorem~\ref{thm:tests-intro}, as Theorem~\ref{thm:tests}, and four of the statements of Table~\ref{tab:applications}.
Theorem~\ref{thm:tests} computes the finitistic test ideal and the big test ideal of $R$, $R[1/t]$, and $R_\pp$.
Proposition~\ref{prop:anticanonical} shows that every anticanonical algebra of $R$ is non-Noetherian at some point of the punctured spectrum.
Corollary~\ref{cor:signature} computes the largest rank of a free direct summand of $\Fe R$ and the $F$-signature of $R$.
Corollary~\ref{cor:test-exponent} determines the elements $d$ for which a test exponent exists, and Corollary~\ref{cor:splinter} shows that $R$ and $R_\pp$ are splinters.

From Sections~\ref{sec:ring}--\ref{sec:closure} we use Proposition~\ref{prop:structure}, Corollary~\ref{cor:properties}, Lemma~\ref{lem:delta}, Lemma~\ref{lem:frobenius-power}, Proposition~\ref{prop:map}, Theorems~\ref{thm:weak}, \ref{thm:generic}, and~\ref{thm:closure}, and Proposition~\ref{prop:p-compatible}.
Two lemmas are proved in Sections~\ref{subsec:regular-away} and~\ref{subsec:splittings}.
Lemma~\ref{lem:regular-away}, on the regular locus of $\BK$, is used only in the proof of Theorem~\ref{thm:tests}.
Lemma~\ref{lem:exact-traces} provides $R$-linear maps $\psi_j\colon\Fe R\to R$.
It is used in the proof of Theorem~\ref{thm:tests} and in Sections~\ref{subsec:signature} and~\ref{subsec:test-exponent}, where the maps $\psi_j$ give the largest rank of a free direct summand of $\Fe R$ and the elements $d$ for which a test exponent exists.
The proof of Corollary~\ref{cor:splinter} does not use the maps $\psi_j$.
It uses Lemma~\ref{lem:delta}(1), the maps $\Fe B\to B/t^MB$ of Proposition~\ref{prop:map}, which take values modulo powers of $t$ and exist for exponents $q$ that depend on $M$, and Krull's intersection theorem.
Section~\ref{subsec:anticanonical} uses Theorem~\ref{thm:main}, a theorem of Aberbach, Huneke, and Polstra, and the normality of weakly $F$-regular rings.

\subsection{The two test ideals}\label{subsec:test-ideals}

Let $E$ be a domain essentially of finite type over a perfect field.
Following Schwede and Tucker \cite[Definitions 3.12 and 5.12, Remark 5.13]{ST}, we define two ideals of $E$.
The \term{finitistic test ideal} is
\[
 \tau_{\mathrm{fg}}(E)=\bigcap_{\ia}(\ia:\ia^*),
\]
where $\ia$ runs over all ideals of $E$.
The \term{big test ideal} $\tau_b(E)$ is the smallest nonzero ideal $\mathfrak b$ of $E$ such that
\begin{equation}\label{eq:compatible}
  \varphi(\Fe\mathfrak b)\subseteq\mathfrak b\qquad
  \text{for all $e\ge1$ and all }\varphi\in\Hom_E(\Fe E,E).
\end{equation}
By definition, $\tau_{\mathrm{fg}}(E)=E$ exactly when $E$ is weakly $F$-regular.
By \cite[Theorem 3.19]{ST}, the equality $\tau_b(E)=E$ is equivalent to strong $F$-regularity.
For $E=R$, $R[1/t]$, and $R_\pp$, the proof of Theorem~\ref{thm:tests} shows directly that a smallest nonzero ideal satisfying \eqref{eq:compatible} exists.

The tight closure $\ia^*$ is defined in Section~\ref{sec:reduction} by the containment $dw^q\in\ia^{[q]}$ for all sufficiently large $q$.
In \cite[Definition 5.7]{ST} the containment $dw^{p^e}\in\ia^{[p^e]}$ is required for every $e\ge0$.
The two definitions give the same ideal $\ia^*$.
Indeed, suppose that $0\ne d\in E$ and $dw^{p^e}\in\ia^{[p^e]}$ for all $e\ge e_0$.
If $\ia\ne0$, choose $0\ne f\in\ia$; since $f^{p^{e_0}}\in\ia^{[p^e]}$ for $e\le e_0$, the nonzero element $df^{p^{e_0}}$ satisfies $df^{p^{e_0}}w^{p^e}\in\ia^{[p^e]}$ for every $e\ge0$.
If $\ia=0$, then $dw^{p^{e_0}}=0$, so $w=0$ because $E$ is a domain.

\begin{theorem}\label{thm:tests}
For the ring $R$ of Definition~\ref{def:ring} we have
\[
 \tau_b(R)=\pp\ \subsetneq\ R=\tau_{\mathrm{fg}}(R).
\]
Moreover, for $E=R[1/t]$ or $R_\pp$,
\[
 \tau_b(E)=\pp E=\tau_{\mathrm{fg}}(E)\ \subsetneq\ E=\tau_{\mathrm{fg}}(R)E .
\]
\end{theorem}

The proof is given in Section~\ref{subsec:splittings}, after Lemmas~\ref{lem:regular-away} and~\ref{lem:exact-traces}.
Schwede and Tucker conjecture that $\tau_{\mathrm{fg}}(E)=\tau_b(E)$ for every domain $E$ essentially of finite type over a perfect field \cite[Conjecture 5.14]{ST}.
The ring $R$ is such a domain, so the strict inclusion $\tau_b(R)\subsetneq\tau_{\mathrm{fg}}(R)$ disproves this conjecture.
For this strict inclusion it suffices to know that $\tau_b(R)\subseteq\pp$, which follows from Proposition~\ref{prop:p-compatible}, and that $\tau_{\mathrm{fg}}(R)=R$, which is the weak $F$-regularity of $R$ (Theorem~\ref{thm:weak}).
The inclusion $\pp\subseteq\tau_b(R)$ and the second display show in addition that $\tau_b(E)=\tau_b(R)E$ and $\tau_{\mathrm{fg}}(E)\ne\tau_{\mathrm{fg}}(R)E$ for $E=R[1/t]$ and $E=R_\pp$.

\subsection{The generic fiber away from the vertex}\label{subsec:regular-away}

The vertex of $\operatorname{Spec}\BK$ is the point $(\BK)_+=(a,b,c,X,Y,Z)\BK$.

\begin{lemma}\label{lem:regular-away}
The local ring of $\BK$ at every prime other than $(\BK)_+$ is regular.
\end{lemma}

\begin{proof}
Base change to $K$ of the presentation of $B$ in Proposition~\ref{prop:structure} presents $\BK$ as a quotient of the polynomial ring in six variables over $K$.
First suppose at least one of $a,b,c$ is outside the prime.
By \eqref{eq:quadratic} and $\eta\ne0$, at least two are outside.
After a cyclic permutation invert $ab$ and set
\[
 y'=b/a=y/x,\qquad z'=c/a=z/x,\qquad Y'=Y/a-t^2z'^2.
\]
By \eqref{eq:generators},
\[
 z'Y'=1-ty'^3,\qquad X/a=(z'^2-tY')/y',\qquad
 Z/a=(y'^3-tz'^3+t^2)/y' .
\]
Hence $\BK[1/(ab)]=K[a^{\pm1},y'^{\pm1},z',Y']$.
Since $t=(1-z'Y')/y'^3$, this is the localization of $\Fp[a^{\pm1},y'^{\pm1},z',Y']$ obtained by inverting the nonzero elements of $\Fp[t]$.
The elements $a,y',z',Y'$ are algebraically independent over $\Fp$.
Indeed, they generate the field $K(a,b,c)$, of transcendence degree four over $\Fp$ by the lattice calculation in Corollary~\ref{cor:properties}(2).
This open set is therefore regular.
This argument applies in every characteristic and does not use separability over the imperfect field $K$.

Now suppose the prime contains $a,b,c$.
Since it is not the vertex, we may assume after cyclic permutation that it does not contain $X$.
Let $\mathfrak q$ be its inverse image in the polynomial ring in six variables over $K$.
Consider the linear parts of the relations over the residue field at $\mathfrak q$.
The differentials of the first two equations in \eqref{eq:quadratic} are
\[
 Z\,da+tX\,dc,\qquad tY\,da+X\,db
\]
and are linearly independent.
If either $Y$ or $Z$ is nonzero in the residue field, the differential of \eqref{eq:cubic} has a nonzero coefficient of $dZ$ or $dY$.
If both vanish, that differential is $tX^2\,da$.
In either case the three differentials are independent, so the classes of the three equations are independent in the localization of $\mathfrak q/\mathfrak q^2$.
The kernel of the presentation is a prime of height $6-3=3$, since the fraction field of $\BK$ is $K(a,b,c)$.
In the regular local ring, the three equations extend to a regular system of parameters.
The quotient by them is therefore a regular local domain.
The prime they generate and the kernel of the presentation have the same height, so they coincide after localization.
\end{proof}

\subsection{Splittings of Frobenius and the proof of Theorem~\ref{thm:tests}}\label{subsec:splittings}

\begin{lemma}\label{lem:exact-traces}
For each $q=p^e$, $e\ge1$, there are $R$-linear maps $\psi_j\colon\Fe R\to R$ for $0\le j<q$ such that
\[
 \psi_j(\Fe t^i)=
 \begin{cases}1&i=j,\\0&i\ne j\end{cases}
 \qquad(0\le i<q).
\]
In particular, any ideal $\mathfrak b$ of $R$ satisfying \eqref{eq:compatible} satisfies $\mathfrak b=\mathfrak bR[1/t]\cap R$.
\end{lemma}

\begin{proof}
Over $B$ define, for $h\in B_{qn}$,
\[
 \psi_j(\Fe h)=\Tr\bigl(\Fe(t^{q-1-j}\Delta^{q-1}h)\bigr),
\]
and set the map equal to zero in other degrees.
The steps \emph{Linearity} and \emph{Image} of the proof of Proposition~\ref{prop:map}, with $\Delta^{q-1}$ in place of $G$ and the degree $qn$ in place of $qn+3\ell$, give $B$-linearity and show that the values lie in $S_{4n}$.
Since $\Delta^{q-1}h\in J_\sigma^{qn+q-1}$, the values lie in each $J_\sigma^n$ by Lemma~\ref{lem:frobenius-power}, hence in $B_n$.
Here we need no approximation modulo powers of $t$.
The values on $t^i$ follow from the definition of the trace.
Localizing at $\mm$ gives the desired maps.

Let $\mathfrak b$ be an ideal of $R$ satisfying \eqref{eq:compatible}, and let $w\in R$ and $i\ge0$ with $t^iw\in\mathfrak b$.
Take $q=p^e>i$ with $e\ge1$.
Then $t^iw^q\in\mathfrak b$, so $w=\psi_i(\Fe(t^iw^q))\in\mathfrak b$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:tests}]
Let $E$ be one of $R$, $R[1/t]$, and $R_\pp$, and let $W\subset E$ be a multiplicative set.
If an ideal $\mathfrak b$ of $E$ satisfies \eqref{eq:compatible}, then the ideal $W^{-1}\mathfrak b$ of $W^{-1}E$ satisfies \eqref{eq:compatible}.
Indeed, $\Hom$ commutes with localization because $\Fe E$ is finitely presented, and fact~(2) of Section~\ref{sec:reduction} identifies $W^{-1}(\Fe\mathfrak b)$ with $\Fe(W^{-1}\mathfrak b)$.
By Proposition~\ref{prop:p-compatible}, the ideal $\pp$ of $R$ satisfies \eqref{eq:compatible}; hence the ideal $\pp E$ of $E$ satisfies \eqref{eq:compatible} for $E=R[1/t]$ and for $E=R_\pp$.

Now let $E=R[1/t]$ or $E=R_\pp$, and let $\mathfrak b$ be a nonzero ideal of $E$ satisfying \eqref{eq:compatible}.
The ideal $\pp E$ is maximal, and the local rings of $E$ at all other primes are regular by Lemma~\ref{lem:regular-away}.
These local rings are regular domains essentially of finite type over the perfect field $\Fp$, hence strongly $F$-regular \cite[Theorems 3.19 and 3.21]{ST}.
In each of them some map as in \eqref{eq:compatible} sends a given nonzero element of the extension of $\mathfrak b$ to $1$, so this extension is the unit ideal.
Hence $\pp E\subseteq\sqrt{\mathfrak b}$.
Localizing $\psi_0$ of Lemma~\ref{lem:exact-traces} shows that $w^q\in\mathfrak b$ implies $w=\psi_0(\Fe w^q)\in\mathfrak b$.
Thus $\mathfrak b$ is radical, and $\pp E\subseteq\mathfrak b$.
Since $\pp E$ satisfies \eqref{eq:compatible}, it is the smallest nonzero ideal with this property, that is, $\tau_b(E)=\pp E$.

Next let $\mathfrak b$ be a nonzero ideal of $R$ satisfying \eqref{eq:compatible}.
The ideal $\mathfrak bR[1/t]$ satisfies \eqref{eq:compatible}, so $\pp R[1/t]\subseteq\mathfrak bR[1/t]$ by the preceding paragraph.
Lemma~\ref{lem:exact-traces} gives $\mathfrak b=\mathfrak bR[1/t]\cap R$, hence $\pp\subseteq\mathfrak b$.
Since $\pp$ satisfies \eqref{eq:compatible}, this proves $\tau_b(R)=\pp$.
The equality $\tau_{\mathrm{fg}}(R)=R$ holds because $R$ is weakly $F$-regular (Theorem~\ref{thm:weak}).

Finally let $E=R[1/t]$ or $E=R_\pp$, let $\ia$ be an ideal of $E$, and let $w\in\ia^*$.
Choose $0\ne d\in E$ and $e_0\ge1$ such that $dw^q\in\ia^{[q]}$ for $e\ge e_0$.
The ideal
\[
 \mathfrak b_d=\sum_{e\ge e_0}\ \sum_{\varphi\in\Hom_E(\Fe E,E)}
                \varphi(\Fe(dE))
\]
is nonzero.
Indeed, over the fraction field there is a linear functional nonzero on $\Fe d$, and finite presentation of $\Fe E$ allows us to clear denominators.
For $e'\ge1$ and $\varphi'\in\Hom_E(F^{e'}_*E,E)$, the composite $\varphi'\circ F^{e'}_*\varphi$ is an $E$-linear map $F^{e+e'}_*E\to E$, so $\mathfrak b_d$ satisfies \eqref{eq:compatible}.
Thus $\pp E\subseteq\mathfrak b_d\subseteq(\ia:w)$, where the second inclusion follows from $w\,\varphi(\Fe(df))=\varphi(\Fe(dfw^q))\in\ia$ for $f\in E$.
Hence $\pp E\subseteq\tau_{\mathrm{fg}}(E)$.
Conversely, take $\ia=IE$ and $w=X^2$.
By Theorem~\ref{thm:closure} and $E/IE=K[X]/(X^3)$, we have $X^2\in(IE)^*$ and $(IE:X^2)=\pp E$.
This proves $\tau_{\mathrm{fg}}(E)=\pp E$.
\end{proof}

\begin{remark}\label{rem:prior}
The preliminary draft \cite[\S1.3, Theorem C]{AL} reports, for each prime $p$, a four-dimensional complete excellent $F$-finite normal local domain with $\tau_b\subsetneq\tau_{\mathrm{fg}}$ that is not Cohen--Macaulay and has imperfect residue field.
The ring $R$ is Cohen--Macaulay with residue field $\Fp$, and $\tau_{\mathrm{fg}}(R)=R$.
A strict inclusion $\tau_b\subsetneq\tau_{\mathrm{fg}}$ does not by itself give a weakly $F$-regular ring.
\end{remark}

\subsection{The anticanonical algebra}\label{subsec:anticanonical}

Let $E$ be a normal local domain with a canonical module.
An \term{anticanonical ideal} of $E$ is an ideal $\mathfrak h$ representing the inverse of the canonical class.
We write $\mathfrak h^{(n)}$ for its $n$th symbolic power and call $\bigoplus_{n\ge0}\mathfrak h^{(n)}$ the \term{anticanonical algebra}.
This algebra is \term{Noetherian on the punctured spectrum} if the ring $\bigoplus_{n\ge0}\mathfrak h^{(n)}E_{\mathfrak q}$ is Noetherian for every prime $\mathfrak q$ of $E$ other than the maximal ideal.
The ring $E$ is \term{$\mathbb Q$-Gorenstein} if $\mathfrak h^{(n)}$ is principal for some $n\ge1$, and \term{$\mathbb Q$-Gorenstein on the punctured spectrum} if $E_{\mathfrak q}$ is $\mathbb Q$-Gorenstein for every prime $\mathfrak q$ other than the maximal ideal.
For an excellent weakly $F$-regular local ring whose anticanonical algebra is Noetherian on the punctured spectrum, Aberbach, Huneke, and Polstra prove strong $F$-regularity \cite[Theorem B]{AHP}.
The ring $R$ must therefore fail this hypothesis.

\begin{proposition}\label{prop:anticanonical}
The ring $R$ is normal and has a canonical module.
Let $\mathfrak h$ be an anticanonical ideal of $R$.
Then there is a prime $\mathfrak q\ne\mm R$ of $R$ such that the ring $\bigoplus_{n\ge0}\mathfrak h^{(n)}R_{\mathfrak q}$ is not Noetherian.
For every such prime $\mathfrak q$, the ring $R_{\mathfrak q}$ is not $\mathbb Q$-Gorenstein.
In particular, $R$ is not $\mathbb Q$-Gorenstein on the punctured spectrum, and $R$ is not $\mathbb Q$-Gorenstein.
\end{proposition}

\begin{proof}
A weakly $F$-regular ring is normal \cite[Theorem 6.3]{Ho22}.
As a quotient of a regular local ring, $R$ has a canonical module, so an anticanonical ideal $\mathfrak h$ exists.
Since $R$ is excellent and weakly $F$-regular but not strongly $F$-regular (Theorem~\ref{thm:main}), the contrapositive of \cite[Theorem B]{AHP} gives a prime $\mathfrak q\ne\mm R$ such that $\bigoplus_{n\ge0}\mathfrak h^{(n)}R_{\mathfrak q}$ is not Noetherian.

Let $\mathfrak q$ be such a prime.
The canonical module and the symbolic powers of $\mathfrak h$ commute with localization, so $\mathfrak hR_{\mathfrak q}$ is an anticanonical ideal of $R_{\mathfrak q}$ with $n$th symbolic power $\mathfrak h^{(n)}R_{\mathfrak q}$.
Suppose that $\mathfrak h^{(n)}R_{\mathfrak q}=fR_{\mathfrak q}$ for some $n\ge1$ and $f\in R_{\mathfrak q}$.
Let $i\ge0$ and $0\le j<n$.
The ideals $\mathfrak h^{(in+j)}R_{\mathfrak q}$ and $f^i\mathfrak h^{(j)}R_{\mathfrak q}$ of the normal domain $R_{\mathfrak q}$ are divisorial and have the same localization at every prime of height one, so they are equal.
Hence the $R_{\mathfrak q}$-algebra $\bigoplus_{m\ge0}\mathfrak h^{(m)}R_{\mathfrak q}$ is generated by its components of degree at most $n$, which are finitely generated modules, and is therefore Noetherian, a contradiction.
Thus $R_{\mathfrak q}$ is not $\mathbb Q$-Gorenstein.
If $\mathfrak h^{(n)}$ were principal for some $n\ge1$, then $\mathfrak h^{(n)}R_{\mathfrak q}$ would be principal; hence $R$ is not $\mathbb Q$-Gorenstein.
\end{proof}

Aberbach, Huneke, and Polstra conjecture that the symbolic Rees algebra of an ideal of pure height one in an excellent strongly $F$-regular ring is Noetherian \cite[Conjecture 1.4]{AHP}.
Since $R$ is not strongly $F$-regular, Proposition~\ref{prop:anticanonical} does not address this conjecture.

\subsection{Free summands and Hilbert--Kunz multiplicities}\label{subsec:signature}

Let $\operatorname{frk}(\Fe R)$ be the largest rank of a free $R$-module occurring as a direct summand of $\Fe R$.
Since the residue field is $\Fp$ and $\dim R=4$, the $F$-signature is $s(R)=\lim_e\operatorname{frk}(\Fe R)/q^4$ \cite[Theorem 3.2]{PT}.
For an $\mm R$-primary ideal $\ia$, write $e_{\mathrm{HK}}(\ia)=\lim_e\ell_R(R/\ia^{[q]})/q^4$ for its Hilbert--Kunz multiplicity \cite[Theorem 8.27]{ST}.
For a local domain essentially of finite type over a perfect field and distinct ideals $\ia\subseteq\mathfrak b$ primary to its maximal ideal, Schwede and Tucker record that the $F$-signature is at most
\[
 \frac{e_{\mathrm{HK}}(\ia)-e_{\mathrm{HK}}(\mathfrak b)}{\ell(\mathfrak b/\ia)},
\]
and they ask whether there always exist such ideals for which equality holds \cite[Question 8.37]{ST}.

\begin{corollary}\label{cor:signature}
For every $e\ge1$ we have $\operatorname{frk}(\Fe R)=q$.
For all $\mm R$-primary ideals $\ia\subsetneq\mathfrak b$ of $R$ we have $e_{\mathrm{HK}}(\ia)>e_{\mathrm{HK}}(\mathfrak b)$, and
\[
 \inf_{\ia\subsetneq\mathfrak b}\frac{e_{\mathrm{HK}}(\ia)-e_{\mathrm{HK}}(\mathfrak b)}{\ell_R(\mathfrak b/\ia)}=s(R)=0,
\]
where the infimum is over all pairs of $\mm R$-primary ideals $\ia\subsetneq\mathfrak b$.
\end{corollary}

\begin{proof}
The $q$ maps of Lemma~\ref{lem:exact-traces} together send the $\Fe t^i$ to the standard basis, giving a split surjection $\Fe R\to R^q$.
Conversely, reduce any surjection $\Fe R\to R^r$ modulo the maximal ideal of the target.
Proposition~\ref{prop:p-compatible} shows that $\Fe\pp$ maps to zero, as does $\Fe(t^qR)=t\Fe R$.
Thus we obtain a surjection
\[
 \Fe\bigl(R/(\pp+t^qR)\bigr)\cong\Fe(A/t^qA)\longrightarrow\Fp^r.
\]
The left side has $\Fp$-dimension $q$, so $r\le q$. Hence $\operatorname{frk}(\Fe R)=q$ and $s(R)=0$.

Let $\ia\subsetneq\mathfrak b$ be $\mm R$-primary ideals.
By Lemma~\ref{lem:complete}, the completion $T=\widehat R$ is an $F$-finite weakly $F$-regular complete local domain.
The proof of that lemma uses Corollary~\ref{cor:properties} and Theorems~\ref{thm:weak} and~\ref{thm:generic}, and no result of the present section.
Completion is faithfully flat and preserves lengths of finite-length modules.
Thus $\ia T\subsetneq\mathfrak bT$, and the lengths of the quotients by the respective Frobenius powers are unchanged.
If the two multiplicities were equal, the Hochster--Huneke length criterion for complete $F$-finite local domains (\cite[Corollary 5.6]{PT}, originally \cite[Theorem 8.17]{HH90}) would give $(\ia T)^*=(\mathfrak bT)^*$, hence $\ia T=\mathfrak bT$, a contradiction.
Since $\ia^{[q]}\subseteq\mathfrak b^{[q]}$ for each $q$, we have $e_{\mathrm{HK}}(\ia)\ge e_{\mathrm{HK}}(\mathfrak b)$, and therefore $e_{\mathrm{HK}}(\ia)>e_{\mathrm{HK}}(\mathfrak b)$.

Since $R$ is $F$-finite and local, the formula of Polstra and Tucker \cite[Theorem A, Corollary 6.5]{PT} applies: $s(R)$ is the infimum of the quotients $(e_{\mathrm{HK}}(\ia)-e_{\mathrm{HK}}(\mathfrak b))/\ell_R(\mathfrak b/\ia)$ over all ideals $\ia\subsetneq\mathfrak b\subseteq R$ with $\ell_R(R/\ia)<\infty$, and it is also the infimum of the differences $e_{\mathrm{HK}}(\ia)-e_{\mathrm{HK}}(\ia+fR)$ over all such ideals $\ia$ and all elements $f$ with $(\ia:f)=\mm R$.
In both infima the larger ideal may be $R$, and $e_{\mathrm{HK}}(R)=0$.
In the second infimum, $\ia+fR=R$ occurs only for $\ia=\mm R$, and the difference is then $e_{\mathrm{HK}}(\mm R)$, which is positive by $(\mm R)^{[q]}\subseteq(\mm R)^q$ and positivity of the leading coefficient of the Hilbert--Samuel polynomial.
Since the second infimum is $s(R)=0$, the infimum of the differences over the pairs with $\ia+fR\ne R$ is zero.
For such a pair the ideals $\ia\subsetneq\ia+fR$ are $\mm R$-primary and $\ell_R((\ia+fR)/\ia)=1$.
Thus the infimum over pairs of $\mm R$-primary ideals is zero.
\end{proof}

The ring $R$ is a local domain essentially of finite type over the perfect field $\Fp$.
By Corollary~\ref{cor:signature}, no pair of $\mm R$-primary ideals $\ia\subsetneq\mathfrak b$ gives equality in the inequality of Schwede and Tucker, because $s(R)=0$ and every quotient in the display is positive.
Thus $R$ answers \cite[Question 8.37]{ST} in the negative.

\subsection{Test exponents}\label{subsec:test-exponent}

Let $E$ be a Noetherian domain of characteristic $p$.
For an $E$-module $U$ write $\mathcal F^e(U)=E\otimes_{F^e,E}U$, where $E$ acts on the first factor from the right through the $q$th power map, so that $1\otimes f\xi=f^q\otimes\xi$ for $f\in E$ and $\xi\in U$.
For a submodule $U'\subseteq U$, an element $\xi\in U$ lies in the \term{tight closure} of $U'$ in $U$ if some $0\ne d\in E$ satisfies $d(1\otimes\bar\xi)=0$ in $\mathcal F^e(U/U')$ for every sufficiently large $e$, where $\bar\xi$ is the class of $\xi$ in $U/U'$.
For $U=E$ and $U'=\ia$ this is the tight closure $\ia^*$ of Section~\ref{sec:reduction}, because $\mathcal F^e(E/\ia)=E/\ia^{[q]}$.
An element $0\ne d\in E$ is a \term{test element} for finitely generated modules if $d(1\otimes\bar\xi)=0$ in $\mathcal F^e(U/U')$ for every $e\ge0$ whenever $U$ is a finitely generated $E$-module and $\xi$ lies in the tight closure of a submodule $U'$ in $U$.

Since $R$ is weakly $F$-regular, every submodule of a finitely generated $R$-module is tightly closed \cite[Theorem 6.1]{Ho22}.
Thus every $0\ne d\in R$ is a test element for finitely generated modules.
Whether a single large $q$ suffices to test membership depends on the choice of $d$.
Following Hochster and Huneke \cite[Definition 2.2]{HHtest}, we call a power $q_0$ of $p$ a \term{test exponent} for $d$ and an ideal $\ia$ of $R$ if
\[
 dw^q\in\ia^{[q]}\ \Longrightarrow\ w\in\ia^*
\]
for all $q=p^e\ge q_0$ and all $w\in R$.

\begin{corollary}\label{cor:test-exponent}
Let $0\ne d\in R$.
A test exponent for $d$ and $IR$ exists if and only if $d\notin\pp$.
In that case one can choose a test exponent depending only on $d$ that works for every ideal of $R$.
\end{corollary}

\begin{proof}
If $d\in\pp$, Theorem~\ref{thm:generic} gives $dX^{2q}\in I^{[q]}R[1/t]$ for each $q$.
Clearing denominators gives, for each $q$, an integer $h\ge0$ with $d(t^hX^2)^q\in I^{[q]}R$.
Yet $t^hX^2\notin IR=(IR)^*$, by Corollary~\ref{cor:properties}(1) and Theorem~\ref{thm:weak}.
Hence no test exponent for $d$ and $IR$ exists.

If $d\notin\pp$, write its image in $R/\pp=A$ as $\epsilon t^i$ with $\epsilon\in A^\times$ and $i\ge0$.
For any $q>i$ with $e\ge1$, Lemma~\ref{lem:exact-traces} and Proposition~\ref{prop:p-compatible} give
\[
 \psi_i\bigl(\Fe(\epsilon^{-1}d)\bigr)\equiv1\pmod\pp .
\]
The left side is a unit of the local ring $R$.
If $dw^q\in\ia^{[q]}$ for an ideal $\ia$ of $R$ and an element $w\in R$, multiplying by $\epsilon^{-1}$ and applying $\psi_i$ shows that the product of this unit and $w$ lies in $\ia$.
Thus $w\in\ia$.
\end{proof}

For the ideal $IR$ and $d\notin\pp$, already $q_0=1$ is a test exponent: if $q$ is a power of $p$ and $dw^q\in I^{[q]}R$, then $w\in IR$.
Indeed, $d$ is a unit of $R_\pp$, so $w^q\in I^{[q]}R_\pp$.
This gives $w\in IR_\pp$ at once if $q=1$, and after applying the localization of $\psi_0$ if $q>1$.
Since $R/IR$ embeds in $R_\pp/IR_\pp=K[X]/(X^3)$, we get $w\in IR$.
A test exponent for $d$ that works for every ideal of $R$ need not be $1$: for $d=t^p$, $\ia=tR$, and $q=p$ we have $d\cdot 1^q\in\ia^{[q]}$ but $1\notin\ia$.

\subsection{Splinters}\label{subsec:splinter}

A domain $E$ is a \term{splinter} if every module-finite domain extension $E\subseteq E'$ splits as a map of $E$-modules.
This agrees with the definition using arbitrary finite $E$-algebras inducing surjections on spectra.
Indeed, quotienting such an algebra by a prime over zero gives a domain extension, and composing the quotient map with a retraction gives the desired retraction.

\begin{corollary}\label{cor:splinter}
The ring $R$ is a splinter. Moreover, the three-dimensional local domain $R_\pp$ is a splinter but is not weakly $F$-regular.
\end{corollary}

\begin{proof}
Let $R\subseteq E'$ be a module-finite domain extension.
Choose a linear form over the fraction field sending $1$ to $1$ and clear denominators on finitely many generators to obtain an $R$-linear map $\lambda\colon E'\to R$ with $d=\lambda(1)\ne0$.
Lemma~\ref{lem:delta}(1) gives $e',\ell$ and an $R$-linear map $\psi\colon F_*^{e'}R\to R$ with $\psi(F_*^{e'}d)=\delta^\ell$.
Thus
\[
 \lambda'(g)=\psi\bigl(F_*^{e'}\lambda(g^{p^{e'}})\bigr)\qquad(g\in E')
\]
is also $R$-linear and satisfies $\lambda'(1)=\delta^\ell$.
For each $M\ge1$, localize the map of Proposition~\ref{prop:map} to obtain $q$ and $\Phi$ with $\Phi(\Fe\delta^\ell)=1$.
Then $g\mapsto\Phi(\Fe\lambda'(g^q))$ is an $R$-linear map $E'\to R/t^MR$ sending $1$ to $1$.

Include $1$ among the generators in a finite presentation of $E'$.
A retraction exists exactly when the images of the generators satisfy the relations and the image of $1$ is $1$.
This is a fixed finite system of linear equations over $R$, with a matrix $\Xi$ and a right-hand side $\mathbf r$.
By the maps $E'\to R/t^MR$ of the first paragraph, the class of $\mathbf r$ lies in $t^M\operatorname{coker}\Xi$ for every $M$.
Since the cokernel is finitely generated and $t\in\mm R$, this class is zero by Krull's intersection theorem, which gives a splitting over $R$.

For a module-finite domain extension of $R_\pp$, multiply the generators by elements of $R\setminus\pp$ to clear denominators in their monic equations and make them integral over $R$.
Localize the splitting for the finite $R$-algebra they generate.
The dimension of $R_\pp$ and failure of weak $F$-regularity follow from Theorem~\ref{thm:main}.
\end{proof}

In this proof $q$ varies with $M$ while $E'$ and the linear system are fixed.
For the splittings required by strong $F$-regularity the source $\Fe R$ varies with $q$, so no single finite linear system is available.

In \cite[Remark 6.16]{BMP}, Bhatt et al.\ write that it is reasonable to expect the converse of their Lemma~6.14, which states that a globally $F$-regular $F$-finite normal integral scheme is globally $+$-regular.
For the spectrum of a local ring that is not $\mathbb Q$-Gorenstein, with boundary divisor zero, they note that this expectation is the open conjecture that splinters are strongly $F$-regular.
The standing hypotheses of Section~6 of \cite{BMP} hold for $\operatorname{Spec}R$: the ring $R$ is an $F$-finite excellent normal local domain of characteristic $p$, and it has a dualizing complex as a quotient of a regular local ring.
By Proposition~\ref{prop:anticanonical}, $R$ is not $\mathbb Q$-Gorenstein.
Since $R$ is a splinter and is not strongly $F$-regular, it disproves this conjecture.
The preliminary draft \cite[Theorem B]{AL} reports, for each prime $p$, a three-dimensional complete $F$-finite normal Cohen--Macaulay local splinter that is not weakly $F$-regular.
In this paper such a splinter occurs as the localization $R_\pp$ of a weakly $F$-regular local ring.

\section{Completion and two uniformity questions}\label{sec:complete}

This section proves Theorem~\ref{thm:complete-intro} for the completion $T$ of $R$: part~\ref{item:complete-lc} is Theorem~\ref{thm:lc}, part~\ref{item:complete-koszul} is Theorem~\ref{thm:koszul} together with Corollary~\ref{cor:kernel-rate}, and part~\ref{item:complete-artin} is Proposition~\ref{prop:artin}.
Hochster observed that affirmative answers to two questions on complete local rings \cite[Epilogue, Questions 3 and 5]{Ho94} would settle Questions~2 and~4 of the same list affirmatively.
Namely, an affirmative answer to the special case of Question~3 stated in Section~\ref{subsec:lc} would imply that weakly $F$-regular locally excellent rings are $F$-regular, and an affirmative answer to Question~5 for $F$-finite weakly $F$-regular rings would imply that weakly $F$-regular $F$-finite rings are strongly $F$-regular.
Both questions have a negative answer for $T$.
For all large $q$, the least exponent $\lambda_e$ with $\mathfrak n^{\lambda_e}H^0_{\mathfrak n}(T/I^{[q]}T)=0$ is at least a positive multiple of $q^{3/2}$ (Theorem~\ref{thm:lc}), and the least stage $r_e$ from which the kernels of Question~5 are constant is at least a positive multiple of $\sqrt q$ (Corollary~\ref{cor:kernel-rate}).

Lemma~\ref{lem:complete} collects the properties of $T$ used throughout the section.
Its proof uses Corollary~\ref{cor:properties} and Theorems~\ref{thm:weak} and~\ref{thm:generic}.
Corollary~\ref{cor:pt} and Sections~\ref{subsec:lc} and~\ref{subsec:artin} use Lemma~\ref{lem:complete}, and Section~\ref{subsec:lc} uses in addition Proposition~\ref{prop:denominator}.
Section~\ref{subsec:koszul} uses Lemma~\ref{lem:complete}, Proposition~\ref{prop:structure}, the element $\zeta$ of Proposition~\ref{prop:artin}, and, for Corollary~\ref{cor:kernel-rate}, Proposition~\ref{prop:map} and the estimate of $\Gamma_H$ in the proof of Theorem~\ref{thm:weak}.

Let $T=\widehat R$ be the $\mm R$-adic completion of $R$, and put $\mathfrak n=\mm T$.
We write $\pp T$ and $IT$ for the extensions of $\pp$ and $I$ to $T$, and $I^{[q]}T$ for the Frobenius power $(IT)^{[q]}$.

\begin{lemma}\label{lem:complete}
The ring $T$ is a four-dimensional complete Cohen--Macaulay normal local domain that is $F$-finite and weakly $F$-regular.
The ideal $\pp T$ is prime, $IT$ is $\pp T$-primary, and
\[
 T/\pp T=\Fp[[t]],\qquad T/IT\cong\Fp[[t]][X]/(X^3).
\]
Moreover, $\delta\ne0$ in $T$, we have $t^iX^2\notin IT$ for every $i\ge0$, and $\delta X^{2q}\in I^{[q]}T[1/t]$ for every $q$.
\end{lemma}

\begin{proof}
Since $R$ is an excellent weakly $F$-regular local ring of characteristic $p$, its completion $T$ is weakly $F$-regular \cite[Corollary 7.28]{HHbase}, and a weakly $F$-regular ring is normal \cite[Theorem 6.3]{Ho22}.
Being local, it is a domain.
Completion preserves dimension and the Cohen--Macaulay property.
As a quotient of a formal power series ring in seven variables over $\Fp$, the ring $T$ is also $F$-finite.
It is excellent as a complete Noetherian local ring \cite[Tag 07QW]{Stacks}.
The map $R\to T$ is faithfully flat, and completion of a finite module is tensor product with $T$ \cite[Tags 00MA and 00MC]{Stacks}.
Thus $\delta\ne0$ in $T$, and the two quotients are the completions of $R/\pp$ and $R/IR$.
In the latter, $X^3=0$, so the $(t,X)$-adic and $t$-adic topologies agree.
In $T/IT$ an element with zero constant term in $X$ is nilpotent.
An element with nonzero constant term becomes a unit after inverting $t$, hence is a nonzerodivisor by freeness over $\Fp[[t]]$.
Thus $IT$ is $\pp T$-primary.
The basis $1,X,X^2$ gives $t^iX^2\notin IT$.
The last containment follows by mapping the containment $\delta X^{2q}\in I^{[q]}\BK$ of Theorem~\ref{thm:generic} into $T[1/t]$.
We do not assume that tight closure commutes with completion.
\end{proof}

The $F$-signature $s(T)$ and the Hilbert--Kunz multiplicity $e_{\mathrm{HK}}(\ia)$ of an $\mathfrak n$-primary ideal $\ia$ of $T$ are defined as in Section~\ref{subsec:signature}, with $T$ in place of $R$.
Polstra and Tucker ask two questions about a complete local $F$-finite normal domain $E$ \cite[Questions 7.2 and 7.3]{PT}.
Question~7.2 asks whether there are ideals $\ia\subsetneq\mathfrak b$ of $E$, primary to the maximal ideal, with $e_{\mathrm{HK}}(\ia)-e_{\mathrm{HK}}(\mathfrak b)=s(E)$.
Question~7.3 asks whether there is such a pair with
\begin{equation}\label{eq:pt-question}
 \frac{\operatorname{frk}(\Fe E)}{[k_E^{1/q}:k_E]}=\frac{\ell_E(E/\ia^{[q]})-\ell_E(E/\mathfrak b^{[q]})}{\ell_E(\mathfrak b/\ia)}
 \qquad\text{for every }e,
\end{equation}
where $k_E$ is the residue field of $E$ and $\operatorname{frk}(\Fe E)$ is the largest rank of a free direct summand of $\Fe E$.

\begin{corollary}\label{cor:pt}
The $F$-signature of $T$ is $s(T)=0$.
All $\mathfrak n$-primary ideals $\ia\subsetneq\mathfrak b$ of $T$ satisfy $e_{\mathrm{HK}}(\ia)>e_{\mathrm{HK}}(\mathfrak b)$.
\end{corollary}

\begin{proof}
Lemma~\ref{lem:complete} gives $X^2\in(IT[1/t])^*\setminus IT[1/t]$.
Hence $T$ is not strongly $F$-regular.
Since $T$ is an $F$-finite local domain, \cite[Theorem 5.1]{PT} gives $s(T)=0$.
Completeness and weak $F$-regularity give strict positivity of the difference of multiplicities by \cite[Corollary 5.6]{PT}.
\end{proof}

By Lemma~\ref{lem:complete}, $T$ is a complete local $F$-finite normal domain, and its residue field $\Fp$ is perfect.
By Corollary~\ref{cor:pt}, no pair $\ia\subsetneq\mathfrak b$ of $\mathfrak n$-primary ideals of $T$ satisfies the equality of Question~7.2, because $s(T)=0$.
No such pair satisfies \eqref{eq:pt-question}: for $E=T$ the left side is $\operatorname{frk}(\Fe T)$, and after division by $q^4$ and passage to the limit the left side gives $s(T)=0$, whereas the right side gives the positive number $(e_{\mathrm{HK}}(\ia)-e_{\mathrm{HK}}(\mathfrak b))/\ell_T(\mathfrak b/\ia)$.
Thus $T$ answers \cite[Questions 7.2 and 7.3]{PT} in the negative.

\subsection{Annihilation exponents in local cohomology}\label{subsec:lc}

For an ideal $\ia$ of a Noetherian local ring $E$ with maximal ideal $\mathfrak n_E$, the submodule $H^0_{\mathfrak n_E}(E/\ia)$ consists of the elements of $E/\ia$ annihilated by some power of $\mathfrak n_E$.
The ascending chain $0:_{E/\ia}\mathfrak n_E^r$ stabilizes, so some power of $\mathfrak n_E$ annihilates $H^0_{\mathfrak n_E}(E/\ia)$.
For a complete local ring $E$, Hochster's Question~3 asks, in the case of a cyclic module $E/\ia$, whether there is a constant $\beta$ such that $\mathfrak n_E^{\beta q}$ annihilates $H^0_{\mathfrak n_E}(E/\ia^{[q]})$ for all $q$ \cite[Epilogue, Question 3]{Ho94}.
It singles out the special case in which $E$ is weakly $F$-regular and $\ia$ is primary to a prime $P$ with $\dim E/P=1$.

\begin{theorem}\label{thm:lc}
For $q=p^e$ set
\[
 \lambda_e=\min\{r\ge0:\mathfrak n^r H^0_{\mathfrak n}(T/I^{[q]}T)=0\}.
\]
Then
\[
 \liminf_{e\to\infty}\frac{\lambda_e}{q^{3/2}}\ge\sqrt{\frac{2}{27}} .
\]
\end{theorem}

\begin{proof}
By Lemma~\ref{lem:complete}, the class $\xi_e$ of $\delta X^{2q}$ in $T/I^{[q]}T$ is annihilated by a power of $t$.
Since $\sqrt{I^{[q]}T+tT}=\mathfrak n$, we have $\xi_e\in H^0_{\mathfrak n}(T/I^{[q]}T)$.
For $r\ge0$ we have $t^r\xi_e=0$ if and only if $t^r\delta X^{2q}\in I^{[q]}R$, because $R\to T$ is faithfully flat.
By Proposition~\ref{prop:denominator}, the least such $r$ is $s_q$.
As $t^{\lambda_e}\xi_e=0$, we have $\lambda_e\ge s_q$, and Proposition~\ref{prop:denominator} gives the bound.
\end{proof}

By Lemma~\ref{lem:complete}, $T$ is a complete weakly $F$-regular local ring, and $IT$ is primary to the prime $\pp T$ with $\dim T/\pp T=1$.
Thus $T$ and $IT$ satisfy all hypotheses of the special case of Question~3.
By the proof of Theorem~\ref{thm:lc}, for each integer $\beta\ge1$ we have $\mathfrak n^{\beta q}\xi_e\ne0$ for all sufficiently large $q$.
Hence $T$ answers \cite[Epilogue, Question 3]{Ho94} in the negative, already in the special case.
Trung and Truong \cite[Theorem A(1)]{TT} report a four-dimensional graded normal hypersurface in characteristic two and a prime ideal of height two, with two-dimensional quotient, for which no constant $\beta$ as in Question~3 exists.
In Theorem~\ref{thm:lc} the characteristic is arbitrary and the quotient $T/\pp T$ has dimension one.

\subsection{Tight closure undetected by finitely generated submodules}\label{subsec:artin}

This subsection proves Theorem~\ref{thm:complete-intro}\ref{item:complete-artin}.
For a $T$-module $U$, the module $\mathcal F^e(U)=T\otimes_{F^e,T}U$ and the tight closure of a submodule of $U$ are defined in Section~\ref{subsec:test-exponent}.
In particular, an element $\xi\in U$ lies in the tight closure $0_U^*$ of zero in $U$ if some $0\ne d\in T$ satisfies $d(1\otimes\xi)=0$ in $\mathcal F^e(U)$ for every sufficiently large $e$.
Define $0_U^{*{\mathrm{fg}}}$ as the union of $0_{U'}^*$ over all finitely generated submodules $U'\subseteq U$.
Both membership conditions are preserved by module homomorphisms.
Lyubeznik and Smith conjecture that, for an Artinian module $U$ over an excellent local ring, the tight closure in $U$ of a submodule is the union, over the finitely generated submodules $U'\subseteq U$, of the tight closures in $U'$ of the intersections of that submodule with $U'$ \cite[Conjecture 8.1]{LS01}.
For the zero submodule the conjecture states that $0_U^*=0_U^{*{\mathrm{fg}}}$.

\begin{proposition}\label{prop:artin}
Put $\overline T=T/IT$ and $U=\overline T[1/t]/\overline T$. Then the $T$-module $U$ is Artinian and
\[
 0_U^{*{\mathrm{fg}}}=0,\qquad 0\ne \zeta=\frac{X^2}{t}+\overline T\ \in 0_U^* .
\]
\end{proposition}

\begin{proof}
Since $\overline T$ is free of rank three over $\Fp[[t]]$, the $\Fp[[t]]$-module $U$ is isomorphic to $(\Fp((t))/\Fp[[t]])^3$.
Every proper submodule of $\Fp((t))/\Fp[[t]]$ has the form $t^{-h}\Fp[[t]]/\Fp[[t]]$ and has finite length.
Indeed, a submodule containing elements of unbounded pole order is the entire module, and a nonzero submodule with bounded pole orders is generated by an element of maximal pole order.
Thus $U$ is Artinian over $\Fp[[t]]$, hence over $T$.
The basis of $\overline T$ shows that $\zeta\ne0$.

Every finitely generated submodule lies in a single stage
\[
 U_h=t^{-h}\overline T/\overline T\cong T/(IT+t^hT).
\]
For an ideal $\ia$ of $T$ we have $\mathcal F^e(T/\ia)=T/\ia^{[q]}$, so $0_{T/\ia}^*=\ia^*/\ia$.
Since $T$ is weakly $F$-regular, $0_{U_h}^*=0$ for the cyclic module $U_h$.
This proves $0_U^{*{\mathrm{fg}}}=0$.
On the other hand, right exactness of tensor product and localization give
\[
 \mathcal F^e(U)\cong
 \operatorname{coker}\bigl(T/I^{[q]}T\longrightarrow (T/I^{[q]}T)[1/t]\bigr).
\]
We need no injectivity of the displayed arrow.
The element $1\otimes\zeta$ corresponds to the class of $X^{2q}/t^q$, and $\delta$ annihilates this class by Lemma~\ref{lem:complete}.
\end{proof}

The ring $T$ is complete, hence excellent, and $U$ is an Artinian $T$-module with $0_U^{*{\mathrm{fg}}}\ne0_U^*$.
Thus Proposition~\ref{prop:artin} disproves \cite[Conjecture 8.1]{LS01}, and the submodule concerned is the zero submodule of $U$.
The element $\zeta$ lies in $U_h$ for every $h\ge1$, where it corresponds to the class of $t^{h-1}X^2$ in $T/(IT+t^hT)$.
The element $\delta(1\otimes\zeta)$ of $\mathcal F^e(U)$ is zero for every $e$, whereas for each fixed $h$ the element $\delta(1\otimes\zeta)$ of $\mathcal F^e(U_h)$ is nonzero for infinitely many $e$, because $0_{U_h}^*=0$.

\subsection{Koszul cohomology of a canonical ideal}\label{subsec:koszul}

A \term{canonical ideal} of $T$ is an ideal $\omega\subset T$ isomorphic to the canonical module $\omega_T$ of $T$.
We verify that a canonical ideal exists.
By Proposition~\ref{prop:structure}, $T$ is finite free over $\mathcal O=\Fp[[t,X,Y,Z]]$.
Indeed, $a^2=b^2=c^2=0$ in $B/(t,X,Y,Z)$, so $\mm$ is the only maximal ideal above $(t,X,Y,Z)$ and the two completion topologies agree.
The regular local ring $\mathcal O$ has normalized dualizing complex $\mathcal O[4]$.
Duality for a finite local map gives $\omega_T=\Hom_{\mathcal O}(T,\mathcal O)$ \cite[Tags 0AX1 and 0AWS]{Stacks}.
Over the fraction fields this becomes the linear dual of the finite extension $\operatorname{Frac}(T)/\operatorname{Frac}(\mathcal O)$, which has dimension one over the larger field.
Freeness over $\mathcal O$ gives an embedding of $\omega_T$ into this dual.
Clearing denominators realizes it as an ideal of $T$.

Let $\omega$ be a canonical ideal of $T$.
For any system of parameters $\mathbf y=(y_1,\ldots,y_4)$ of $T$, write $\pi_{\mathbf y}=y_1\cdots y_4$ and $Q_i=(y_1^i,\ldots,y_4^i)T$.
We consider the maps
\[
 \theta_{e,r}\colon \omega^{[q]}/Q_q \omega^{[q]}
 \ \xrightarrow{\ \cdot \pi_{\mathbf y}^{q(r-1)}\ }\ \omega^{[q]}/Q_{qr} \omega^{[q]}
 \qquad (r\ge1).
\]
Here $Q_i\omega^{[q]}$ is the product of the two ideals, so the source and the target are quotients of the $T$-module $\omega^{[q]}$.
For each fixed $e$ the source has finite length, so the increasing kernels stabilize.
Question~5 is posed for a complete local Cohen--Macaulay domain, an ideal isomorphic to its canonical module, a system of parameters, and multiplication maps of this kind; we read them as the maps $\theta_{e,r}$ defined above.
It asks whether one can choose a system of parameters and an integer $r_0$ independent of $e$ such that $\ker\theta_{e,r}=\ker\theta_{e,r_0}$ for all $r\ge r_0$ and all $e$.
In the proof of Theorem~\ref{thm:koszul}, the injective hull of the residue field of $T$ is the direct limit of the modules $\omega/Q_i\omega$, and an element of the tight closure of zero in it gives elements of $\ker\theta_{e,r}$ for a stage $r$ that depends on $e$.

\begin{theorem}\label{thm:koszul}
For every canonical ideal $\omega$ of $T$, every system of parameters $\mathbf y$, and every $r_0\ge1$, there exist $e\ge1$ and $r>r_0$ such that
\[
 \ker\theta_{e,r_0}\subsetneq\ker\theta_{e,r}.
\]
\end{theorem}

\begin{proof}
Let $E_T$ denote the injective hull of the residue field.
Since $T$ is a complete Cohen--Macaulay local ring, its normalized dualizing complex is $\omega[4]$.
Thus
\[
 E_T\simeq H^4_{\mathfrak n}(\omega)
   \simeq \varinjlim_{i\ge1} \omega/Q_i\omega
 \qquad\text{(transition maps given by }{\cdot \pi_{\mathbf y}}\text{)}
\]
by \cite[Tags 0AWS and 0A82]{Stacks} and the top degree of the \v{C}ech complex.
Since $\omega$ is maximal Cohen--Macaulay, $\mathbf y$ is a regular sequence on $\omega$.
Hence $(Q_{i+1}\omega:_\omega \pi_{\mathbf y})=Q_i\omega$, so the transition maps are injective.
For the colon equality, take colons successively by the $y_j$.
Modulo powers of the other three parameters, $y_j$ is a nonzerodivisor, so each step lowers just the exponent of $y_j$ by one.
In particular the first stage $\omega/Q_1\omega$ is a nonzero submodule of $E_T$.
By essentiality of the injective hull it contains the socle $0:_{E_T}\mathfrak n$.

The element $\zeta$ of Proposition~\ref{prop:artin} is annihilated by $\mathfrak n$.
Indeed, the maximal ideal of $\overline T=T/IT$ is $(t,X)$, and $t\zeta=X^2+\overline T=0$ and $X\zeta=0$.
Since $E_T$ is injective, an isomorphism from $T\zeta$ onto the socle of $E_T$ extends to a map $U\to E_T$.
Represent the image of $\zeta$ at the first stage by $g\in\omega$.
Then $g\notin Q_1\omega$, and $\delta(1\otimes\bar g)=0$ in $\mathcal F^e(E_T)$ for every $e$, where $\bar g$ denotes the image of $g$ in $E_T$.

We translate this vanishing into a condition on $\theta_{e,r}$.
The functor $\mathcal F^e$ commutes with direct limits, and at each stage there is a natural surjection
\[
 \mathcal F^e(\omega/Q_i\omega)\longrightarrow \omega^{[q]}/Q_{iq}\omega^{[q]},
 \qquad f\otimes\bar g'\longmapsto f\,(g')^q\qquad(f\in T,\ g'\in\omega).
\]
The transition maps on the right are multiplication by $\pi_{\mathbf y}^q$, and the surjections commute with the transitions.
Thus the class of $\delta g^q$ vanishes in the direct limit on the right.
For each $e$ there is therefore a stage $r$ with $\theta_{e,r}(\overline{\delta g^q})=0$.
We have used no injectivity of $\mathcal F^e(\omega)\to \omega^{[q]}$.

If $r_0$ were a common stage of stabilization for all $e\ge1$, then for every $q=p^e$ with $e\ge1$ we would have
\[
 \delta\bigl(\pi_{\mathbf y}^{r_0-1}g\bigr)^q
    \in Q_{qr_0}\omega^{[q]}=(Q_{r_0}\omega)^{[q]}.
\]
The right side is a Frobenius power of a fixed ideal.
Since $\delta\ne0$ and $T$ is weakly $F$-regular, we obtain $\pi_{\mathbf y}^{r_0-1}g\in Q_{r_0}\omega$.
Thus a nonzero element at the first stage would vanish at stage $r_0$, contradicting injectivity of the transition maps.
\end{proof}

By Theorem~\ref{thm:koszul}, for no canonical ideal and no system of parameters of $T$ is there an integer $r_0$ with $\ker\theta_{e,r}=\ker\theta_{e,r_0}$ for all $r\ge r_0$ and all $e$.
By Lemma~\ref{lem:complete}, $T$ is a complete local Cohen--Macaulay domain, and it is $F$-finite and weakly $F$-regular.
Thus $T$ answers \cite[Epilogue, Question 5]{Ho94} in the negative.

The next corollary bounds from below the least stage from which the kernels are constant.
Since $Q_1$ is $\mathfrak n$-primary, some power of $t$ lies in $Q_1$.

\needspace{6\baselineskip}
\begin{corollary}\label{cor:kernel-rate}
Fix $\omega$ and $\mathbf y$, and let $r_e$ be the least $r\ge1$ such that $\ker\theta_{e,r'}=\ker\theta_{e,r}$ for all $r'\ge r$.
For every integer $m\ge1$ with $t^m\in Q_1$ we have
\[
 \liminf_{e\to\infty}\frac{r_e}{\sqrt q}\ \ge\ \frac{1}{4m}\sqrt{\frac{2}{27}} .
\]
If $y_1=t$, the right side can be replaced by $\sqrt{2/27}$.
\end{corollary}

\begin{proof}
For $q$ sufficiently large let $H$ be the largest integer with $3T_H+4\le q-1$, as in the proof of Theorem~\ref{thm:weak} with $\ell=1$, and put $M_e=\lfloor\Gamma_H/q\rfloor$.
By the estimate $\Gamma_H=\sqrt{2/27}\,q^{3/2}+O(q)$ of that proof, $M_e=\sqrt{2/27}\sqrt q+O(1)$.
For all sufficiently large $q$, apply Proposition~\ref{prop:map} with $\ell=1$, $M=M_e$, and $j=0$, localize at $\mm$, and complete to obtain a $T$-linear map
\[
 \Phi_e\colon\Fe T\longrightarrow T/t^{M_e}T,\qquad \Phi_e(\Fe\delta)=1.
\]
Indeed, $\Fe R$ is finite and $(\mm R)^i\Fe R=\Fe((\mm^{[q]}R)^i)$.
For each fixed $e$ the ideal $\mm^{[q]}R$ is $\mm R$-primary, so this completion is $\Fe T$.

The second and third paragraphs of the proof of Theorem~\ref{thm:koszul} give an element $g\in\omega\setminus Q_1\omega$ such that, for every $e\ge1$, the class of $\delta g^q$ lies in $\ker\theta_{e,r}$ for some $r$.
By the definition of $r_e$, this class lies in $\ker\theta_{e,r_e}$.
Set $g_e=\pi_{\mathbf y}^{r_e-1}g$.
Then $\delta g_e^q\in Q_{qr_e}\omega^{[q]}=(Q_{r_e}\omega)^{[q]}$ for each $e$.
Applying $\Phi_e$ and using $g_e\in \omega$ gives
\[
 g_e\in Q_{r_e}\omega+(\omega\cap t^{M_e}T).
\]
On the other hand, injectivity of the transitions gives $g_e\notin Q_{r_e}\omega$.
The ascending chain $(\omega:_T t^i)$ is constant for $i\ge i_0$, for some $i_0\ge0$.
For $M_e\ge i_0$ we have $\omega\cap t^{M_e}T=t^{M_e}(\omega:_T t^{i_0})\subseteq t^{M_e-i_0}\omega$.
Hence $t^{M_e-i_0}\notin Q_{r_e}$.

In a product of $4(r-1)+1$ of the four generators of $Q_1$, at least one occurs $r$ times, so $Q_1^{4(r-1)+1}\subseteq Q_r$.
Thus $M_e-i_0<m(4(r_e-1)+1)$, giving the bound.
If $y_1=t$, then $t^{r_e}\in Q_{r_e}$ gives $M_e-i_0<r_e$ directly.
\end{proof}

\section{Two applications to rings of finite type}\label{sec:affine}

This section proves Theorem~\ref{thm:affine-intro}: part~\ref{item:affine-locus} is Theorem~\ref{thm:locus}, and part~\ref{item:affine-plus} is Theorem~\ref{thm:plus}.
The ring $R$ is essentially of finite type over $\Fp$, whereas the rings $C$ and $C[1/t]$ of this section are of finite type over a field.
Hochster asks whether the set of primes at which a locally excellent ring is weakly $F$-regular is open, and notes that the question is unresolved even for affine algebras over an algebraically closed field \cite[Epilogue, Question 6]{Ho94}.
Brenner asks whether tight closure and plus closure agree in every ring of finite type over a finite field \cite[Problem 8.3]{Br}.
Both theorems concern the algebra $C$ of Section~\ref{subsec:C}, which is defined in the same way as $B$, with the polynomial ring $k[t]$ over a perfect field $k$ in place of $A$.
Lemma~\ref{lem:affine} shows that $C$ is of finite type over $k$ and that $\delta X^{2q}\in I_C^{[q]}C[1/t]$ for every $q$.
Theorem~\ref{thm:generic} gives the containment $\delta X^{2q}\in I^{[q]}\BK$ in the algebra $\BK$ over $K$, in which every nonzero element of $\Fp[t]$ is invertible.
In $C[1/t]$ only $t$ is inverted.
Lemma~\ref{lem:affine} is used in the proofs of both theorems.
The proof of Theorem~\ref{thm:locus} uses in addition Sections~\ref{sec:ring}--\ref{sec:frobenius} with $\Fp$ replaced by $k$, and the proof of Theorem~\ref{thm:plus} uses Theorem~\ref{thm:weak}.

\subsection{The algebra \texorpdfstring{$C$}{C} over \texorpdfstring{$k[t]$}{k[t]}}\label{subsec:C}

Let $k$ be a perfect field of characteristic $p$.
Define $J_\sigma$ by the formulas of Section~\ref{sec:ring} and $a,b,c,X,Y,Z$ by \eqref{eq:generators}, in $k[t,x,y,z]$, and set
\[
 C=\bigoplus_{n\ge0}(J_x^n\cap J_y^n\cap J_z^n)_{4n},\qquad
 C'=C[1/t],\qquad P_C=C_+,\qquad \mathfrak m_C=P_C+tC.
\]
Degrees in the intersection are still taken in $x,y,z$.
Write $I_C=(a,b,c,u,v)C$ and $\delta=abc$, where $u=X-Y$ and $v=Y-Z$.
Since $C/P_C=k[t]$, the closed set $V(P_C)$ is an affine line, and $\mathfrak m_C$ is its point $t=0$.
In each degree, formation of the kernel of the map to the three quotients in \eqref{eq:split} commutes with localization of the coefficient ring.
Thus localizing the coefficient ring $k[t]$ at $(t)$ gives the ring $B(k)$ defined as in Definition~\ref{def:ring} with $\Fp$ replaced by $k$.
In particular $C_{\mathfrak m_C}=B(k)_{(t,B(k)_+)}$, and $C_{\mathfrak m_C}=R$ if $k=\Fp$.

\begin{lemma}\label{lem:affine}
The rings $C$ and $C'$ are finitely generated $k$-algebras and domains. For every $q=p^e$ we have
\[
 \delta X^{2q}\in I_C^{[q]}C'.
\]
\end{lemma}

\begin{proof}
Let $A'=k[t,t^{-1}]$. We first prove, including the case $q=1$, that
\begin{equation}\label{eq:affine-components}
 C'_d=a^q C'_{d-q}+b^q C'_{d-q}+c^q C'_{d-q}
            +u^q C'_{d-q}+v^q C'_{d-q}\qquad (d\ge 2q+1).
\end{equation}
Each component is a finite $A'$-module.
To check this equality over the residue field $F$ of each maximal ideal, we first verify that formation of the components commutes with passage to $F$.

Put $S'=A'[x,y,z]$. For $j\ge1$ and $m\ge0$ consider
\[
 S'_{j+3m}\longrightarrow \bigoplus_\sigma(S'/J_\sigma^m)_{j+3m}.
\]
The target is finite free by Lemma~\ref{lem:monic}.
Since the image $\alpha$ of $t$ in $F$ is nonzero, the proof of Lemma~\ref{lem:restriction} applies over $F$ without change.
Indeed, $y^3-\alpha z^3$ is relatively prime to $yz$, and for $j\ge1$ one can prescribe the two endpoint values independently on each side.
This includes the case $1+\alpha^3=0$.
Thus the map is surjective over every residue field.
Applying Nakayama's lemma to its finite cokernel gives surjectivity over $A'$, and the map splits since the target is free.
The kernel therefore becomes $V_F(j,m)$, defined over $F$, upon base change to $F$.
In particular $C'_n\otimes_{A'}F=V_F(n,n)$ for $n\ge1$.

Over the residue field we now extend Lemmas~\ref{lem:edge}, \ref{lem:descent}, and~\ref{lem:last} of Section~\ref{sec:generic} from degree $2q+1$ to degree $d$.
The map of Lemma~\ref{lem:edge} in this setting,
\[
 W_F(d-q,m-q)^2\longrightarrow W_F(d,m),\qquad
 (h_1,h_2)\longmapsto \bar u^q h_1+\bar v^q h_2,
\]
has kernel consisting of the pairs $(\bar v^q h,-\bar u^q h)$ with $h\in W_F(d-2q,m-2q)$.
Indeed, the two linear forms on each side are independent since $\alpha\ne0$, and at least one is nonzero at each vertex.
Since $d-2q\ge1$, the image has dimension $6(d-q)-3(d-2q)=3d$, proving surjectivity.
As in Lemma~\ref{lem:descent}, lift from the sides successively for $m=d,d-1,\ldots,d-q+1$.
The coefficients in step $i+1$ belong to $\Delta^i V_F(d-q,d-q-i)\subseteq V_F(d-q,d-q)$, leaving $\Delta^q V_F(d,d-q)$ at the end.

Put $m=d-q$ and $n_0=d+3m$.
Since $n_0>3(q-1)$, each element of $V_F(d,m)$ can be written as $x^qh_x+y^qh_y+z^qh_z$.
As $n_0-2q\ge3m+1$, the isomorphism given by multiplication by $z^q$ in Lemma~\ref{lem:last} applies modulo $J_x^m$ in both degrees $n_0-2q$ and $n_0-q$.
Modulo $J_y^m$ and $J_z^m$ use multiplication by $x^q$ and $y^q$, respectively.
Thus we obtain alternating matrices in the three quotients and lift their upper triangular entries simultaneously using the surjection of the second paragraph over $F$, with $j=d-2q$.
Correcting by this alternating matrix allows us to take each $h_\sigma$ in $V_F(d-q,m)$.
Multiplication by $\Delta^q$ turns the remainder into terms in $a^q,b^q,c^q$.
This proves \eqref{eq:affine-components} over the residue fields.
Applying Nakayama's lemma again to the finite cokernel of the multiplication map gives equality over $A'$.

Taking $d=2q+1$ gives $aX^{2q}\in I_C^{[q]}C'$.
Multiplication by $bc$ gives the desired containment.
Taking $q=1$ shows that the components of degrees one and two generate $C'$ over $A'$.
The proof of Proposition~\ref{prop:structure} gives six generators of $B(k)$ over $k[t]_{(t)}$.
Let $\widetilde C$ be the $k[t]$-subalgebra of $C$ generated by the numerators of finitely many generators of the $A'$-modules $C'_1$ and $C'_2$ and of these six generators.
For every $f\in C$ there exist $g\in k[t]\setminus(t)$ and $i\ge0$ such that $gf,t^if\in\widetilde C$.
Since $g$ and $t^i$ are relatively prime, $f\in\widetilde C$.
Hence $C=\widetilde C$ is of finite type.
Both rings are domains because they embed in polynomial rings over $k(t)$.
\end{proof}

\subsection{A line with a single weakly \texorpdfstring{$F$}{F}-regular point}\label{subsec:locus}

The \term{weakly $F$-regular locus} of $\operatorname{Spec}C$ is the set of primes $\mathfrak q$ of $C$ such that $C_{\mathfrak q}$ is weakly $F$-regular.

\begin{theorem}\label{thm:locus}
For a prime $\mathfrak q\supseteq P_C$ of $C$, the ring $C_{\mathfrak q}$ is weakly $F$-regular if and only if $\mathfrak q=\mathfrak m_C$.
Consequently the weakly $F$-regular locus of $\operatorname{Spec}C$ is not open, and its closed points do not form an open subset of the space of closed points of $\operatorname{Spec}C$.
\end{theorem}

\begin{proof}
We have $C_{\mathfrak m_C}=B(k)_{(t,B(k)_+)}$.
The proof of Theorem~\ref{thm:weak} applies to this ring, with $\Fp$ replaced by $k$ in Sections~\ref{sec:ring}--\ref{sec:frobenius} and with the following modifications.
In the proofs of Lemma~\ref{lem:split} and Proposition~\ref{prop:structure}, the arguments modulo $t$ concern monomials, and monomials that are linearly independent over $\Fp$ are linearly independent over $k$.
In the proof of Proposition~\ref{prop:system}, the triangular matrices are unchanged.
The form $P_H$ of Proposition~\ref{prop:PH} has coefficients in $\Fp[t]_{(t)}$ and is used unchanged.
In Section~\ref{sec:frobenius}, since $k$ is perfect, the elements $\Fe\nu$, for the monomials $\nu$ with every exponent less than $q$, form a basis of $\Fe k[t,x,y,z]$ over $k[t,x,y,z]$.
In the proof of Lemma~\ref{lem:delta}(1), the same holds for $k[t,a,b,c]$ in place of $P$, and, for the nonzero coefficient $\kappa_0\in k$ of the monomial $\nu_0$, the map $\pi$ divides the extracted coefficient by the $q'$th root $\kappa_0^{1/q'}$.
With this change Lemma~\ref{lem:delta}(2) holds over $k$: in a tight closure relation any nonzero multiplier can be replaced by a power of $\delta$.
The maps of Proposition~\ref{prop:map} for each $\ell,M$ and the proof of Proposition~\ref{prop:criterion}, which uses Lemma~\ref{lem:delta}(2) and Krull's intersection theorem, now give $\ia^*=\ia$ for every ideal $\ia$ of $C_{\mathfrak m_C}$.

On the other hand,
\[
 (I_C:X^2)\subseteq P_C .
\]
Indeed, let $g\in C$ with $gX^2\in I_C$, and map $gX^2$ to $B(k)/I_CB(k)=k[t]_{(t)}[X]/(X^3)$.
The positive-degree part of $g$ maps into $(X)$, so the component $g_0\in k[t]$ of degree zero satisfies $g_0X^2=0$, whence $g_0=0$.
Thus $X^2\notin I_CC_{\mathfrak q}$ at every prime $\mathfrak q$ containing $P_C$.
If also $\mathfrak q\ne\mathfrak m_C$, then $t\notin\mathfrak q$, so Lemma~\ref{lem:affine} gives $X^2\in(I_CC_{\mathfrak q})^*$.

The set $\{\mathfrak m_C\}$ is not open in the line $V(P_C)$.
The same holds on closed points, since $k[t]$ has infinitely many monic irreducible polynomials and every nonempty open subset of the line contains all but finitely many closed points.
\end{proof}

The ring $C$ is of finite type over a field, so all its local rings are excellent \cite[Tags 07QU and 07QW]{Stacks}.
Thus $C$ is locally excellent, which is the standing hypothesis of the questions in \cite[Epilogue]{Ho94}.
For $k$ algebraically closed, Theorem~\ref{thm:locus} therefore answers \cite[Epilogue, Question 6]{Ho94} in the negative, by an affine algebra over an algebraically closed field of characteristic $p$.
The theorem concerns the local rings of $C$ at the points of $V(P_C)$, which must be distinguished from the local rings of the fibers obtained by fixing the value of $t$.
Since $C_{\mathfrak q}$ is not weakly $F$-regular at the closed points $\mathfrak q\ne\mathfrak m_C$ of $V(P_C)$, the ring $C$ is not weakly $F$-regular: a Noetherian $\Fp$-algebra is weakly $F$-regular if and only if its localizations at all maximal ideals are \cite[Proposition 4.19]{Ep}.
For Noetherian $\Fp$-algebras that are Jacobson rings, weak and semi $F$-regularity are equivalent \cite[Proposition 4.20]{Ep}.
Thus a ring that is weakly $F$-regular and not semi $F$-regular, such as $R$, is not of finite type over a field.

\subsection{Plus closure in a ring of finite type over a finite field}\label{subsec:plus}

For an ideal $\ia$ of a domain $E$, the \term{plus closure} $\ia^+$ consists of the $w\in E$ for which $w\in\ia E'$ in some module-finite domain extension $E\subseteq E'$.
This equals $\ia E^+\cap E$, where $E^+$ is the absolute integral closure of $E$, that is, its integral closure in an algebraic closure of the fraction field.
Indeed, each expression for membership uses only finitely many integral elements.
Conversely, the fraction field of a module-finite domain extension embeds in the algebraic closure.

\begin{theorem}\label{thm:plus}
Let $k=\Fp$. In the domain $C'=C[1/t]$ of finite type over $\Fp$ we have
\[
 X^2\in(I_CC')^*\setminus(I_CC')^+ .
\]
Moreover, for the ring $C$ of finite type over $\Fp$, we have $I_C^*C'\subsetneq(I_CC')^*$.
\end{theorem}

\begin{proof}
Membership in $(I_CC')^*$ follows from Lemma~\ref{lem:affine}.
For every ideal $\ia$ of a Noetherian domain $E$ of characteristic $p$ we have $\ia^+\subseteq\ia^*$.
Indeed, let $w\in\ia E'$ for a module-finite domain extension $E\subseteq E'$, choose a linear form from the fraction field of $E'$ to that of $E$ sending $1$ to $1$, and clear denominators in the images of finitely many module generators.
The resulting $E$-linear map $\lambda\colon E'\to E$ has $\lambda(1)\ne0$.
Applying it to $w^q\in\ia^{[q]}E'$ gives $\lambda(1)w^q\in\ia^{[q]}$.

If $X^2\in(I_CC')^+$, the finitely many coefficients integral over $C'$ in an expression for $X^2$ can be made integral over $C$ by multiplying them by a common $t^i$.
Indeed, for each monic equation of degree $n$, choose $i$ large enough that $t^{ij}$ clears the denominator of the coefficient of degree $n-j$ for each $j$.
Thus $t^iX^2$ belongs to the extension of $I_C$ in a module-finite domain extension of $C$, giving $t^iX^2\in I_C^+$.
But for every $i\ge0$,
\[
 t^iX^2\notin I_C^* .
\]
Otherwise localization at $\mathfrak m_C$ would give $t^iX^2\in (IR)^*=IR$, by fact~(3) of Section~\ref{sec:reduction} and Theorem~\ref{thm:weak}, contradicting $R/IR=A[X]/(X^3)$.
Hence $X^2$ is not in the plus closure of $I_CC'$.
The same nonmembership shows that $X^2\notin I_C^*C'$.
\end{proof}

Brenner's Problems~8.1, 8.2, and~8.3 ask whether $F$-regular and weakly $F$-regular rings are the same, whether tight closure commutes with localization at one element, and whether tight closure is the same as plus closure in a ring of finite type over a finite field \cite{Br}.
Let $k=\Fp$.
The local ring $C_{\mathfrak m_C}=R$ is weakly $F$-regular and not $F$-regular (Theorem~\ref{thm:main}), the ring $C$ and its element $t$ satisfy $I_C^*C[1/t]\subsetneq(I_CC[1/t])^*$, and in the ring $C[1/t]$ of finite type over $\Fp$ the element $X^2$ lies in the tight closure of $I_CC[1/t]$ and not in its plus closure (Theorem~\ref{thm:plus}).
Thus these three rings answer Problems~8.1, 8.2, and~8.3 in the negative, respectively.
The statements on $C$ and $C[1/t]$ rest on Lemma~\ref{lem:affine}.
Theorem~\ref{thm:generic} gives $\delta X^{2q}\in I^{[q]}\BK$, where the denominators are elements of $\Fp[t]$ that may depend on $q$, whereas in $C[1/t]$ all denominators are powers of $t$.

Hochster asks whether tight closure commutes with localization, and whether, for a locally excellent domain of characteristic $p$, the tight closure of an ideal is its contraction from the absolute integral closure \cite[Epilogue, Questions 1 and 8]{Ho94}.
Brenner and Monsky gave a counterexample to both, a three-dimensional normal hypersurface domain in characteristic two.
They note that commutation of tight closure with localization at one element, and the equality $\ia^*=\ia^+$ for algebras of finite type over a finite field, remain possible \cite[p.\,572]{BM}.
By Theorem~\ref{thm:plus}, both fail: tight closure does not commute with inverting the element $t$ of $C$, and $(I_CC')^*\ne(I_CC')^+$ in the algebra $C'$ of finite type over $\Fp$.

\section{Use of AI}\label{sec:ai}

This paper was produced with AI systems, and they are listed as authors.
This section states what each author did and what has been checked.

\emph{Discovery.}
On December 9, 2026, Tomoya Kobayashi asked ChatGPT-6 Pro to settle whether weak and strong $F$-regularity are equivalent.
ChatGPT-6 Pro found the counterexample of Theorem~\ref{thm:main} in that conversation.

\emph{Formalization and writing.}
GPT-6.2 Astra and GPT-6.3 Astra wrote and revised the manuscript and formalized the results in Lean~4.
The Lean arguments sometimes differ from the written proofs; Appendix~\ref{app:lean} lists the printed results that have a Lean counterpart and states what was checked and what was not.

\emph{The present version.}
Claude Fable 5.2 reorganized the exposition for this version.
It rewrote the abstract and the introduction, rearranged and reworded Sections~\ref{sec:ring}--\ref{sec:affine}, and compared the numbered citations with those sources that it could open.
It stated Propositions~\ref{rem:special-fibre} and~\ref{prop:anticanonical} and the first assertion of Proposition~\ref{prop:denominator} as numbered results, extended the statement and the proof of Proposition~\ref{prop:anticanonical}, and rewrote Appendix~\ref{app:lean} after reading the Lean sources.

\emph{The human author.}
Tomoya Kobayashi posed the question and directed the work.

\emph{Status.}
The paper has not undergone expert peer review.
We do not claim priority for any result in this paper.
If a result appears in earlier work, the credit belongs to that work.

\emph{Records.}
The repository \url{https://github.com/math-folio/f-regularity} contains the Lean sources and the verification records.
Its README links to the conversation in which the counterexample was found.

\appendix
\section{Verification in Lean}\label{app:lean}

Statements corresponding to Theorems~\ref{thm:main} and~\ref{thm:one-element} and to the other results listed in Table~\ref{tab:lean} were verified in Lean~4.36.0 with mathlib at commit \texttt{fc4f59e577fe}.
The Lean sources are in the directory \texttt{formalization/} of the repository
\begin{center}
\url{https://github.com/math-folio/f-regularity}
\end{center}
and the report \texttt{verification/2026-12-14-f-regularity-fresh-replay.md} in the same repository identifies the verified source snapshot by checksums and describes the verified statements.
This appendix states which printed results have a row in Table~\ref{tab:lean}, what was checked, and what was not.

\paragraph{Correspondence with the paper.}
Table~\ref{tab:lean} lists the printed results for which this appendix names Lean declarations, with those declarations.
Where the declarations of a row state only a part of the printed result, the remark in its third column says so, and for some rows the text after the table gives details.
A row without a remark means that the declarations of the row together state the printed result.
The printed results without a row are listed after the table.
The declaration names are relative to the namespace \texttt{FRegularity}.
The declarations concern the objects of the printed results in their rows: forms in $S$ and the ideals $J_\sigma$, the algebra $B$ and its reduction modulo $t$, the generic fiber $\BK$, the ring $R$ of Definition~\ref{def:ring} with its localizations $R[1/t]$ and $R_\pp$, the completion $T$ of $R$, and, for Lemma~\ref{lem:affine}, the rings $C$ and $C[1/t]$ of Section~\ref{sec:affine}.
In the rows of Lemma~\ref{lem:split}, Proposition~\ref{prop:structure}, and Propositions~\ref{prop:system} and~\ref{prop:PH}, most declarations are stated for the same construction over a more general coefficient ring in place of $A$, and the first declaration in the row of Lemma~\ref{lem:delta} is stated for every localization of $B$ that is a domain; they specialize to the rings of the paper, as stated after the table.
The two declarations in the rows of Theorems~\ref{thm:locus} and~\ref{thm:plus} assert the existence of rings with the stated properties, as the remarks in those rows say.
In the declaration names, \texttt{interpolationClosedRing} denotes $R$ and \texttt{completedVertex} denotes $T$; \texttt{affineLeast} is the exponent $s_q$ of Proposition~\ref{prop:denominator}, and \texttt{hatIndex} is the integer $\lambda_e$ of Theorem~\ref{thm:lc}.

The main declaration \texttt{PaperMain.closed\_vertex\_main} is a single statement, for each prime $p$, about the ring $R$ with the same $t$, $I$, $X$, $\pp$, and $\delta$ throughout.
Its components are the following.
The ring $R$ is a Noetherian local domain of characteristic $p$, essentially of finite type over $\Fp$, excellent, and $F$-finite.
It has dimension four, a regular sequence of length four, and embedding dimension seven.
It is weakly $F$-regular and not strongly $F$-regular; moreover $\delta\ne0$, and for every $e$ the map $R/IR\to\Fe R\otimes_RR/IR$ sending $1$ to the class of $\Fe\delta$ is not injective and no $R$-linear map $\Fe R\to R$ sends $\Fe\delta$ to $1$.
The ideal $\pp$ is a prime of height three with $t\notin\pp$.
There is an isomorphism $A[X]/(X^3)\cong R/IR$ of $A$-algebras that sends $X$ to the class of $X$, and $(IR)^*=IR$.
For $E=R[1/t]$ and for $E=R_\pp$ there is an isomorphism $K[X]/(X^3)\cong E/IE$ that sends $X$ to the class of $X$; we have $(IE)^*=IE+X^2E$; the ideal $(IE)^*$ strictly contains $IE$ and $(IR)^*E$; and $E$ is not weakly $F$-regular.
The last assertion of Theorem~\ref{thm:one-element}, that the quotient $(IR[1/t])^*/(IR)^*R[1/t]$ is the one-dimensional $K$-vector space spanned by the class of $X^2$, is not a component of the main declaration; it is the declaration \texttt{PaperEpstein.interpolation\_away\_defect\_line}, listed in the row of Corollary~\ref{cor:sheaf}.

{\small
\newcommand{\lean}[1]{\nolinkurl{#1}}%
\renewcommand{\arraystretch}{1.18}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{.25\linewidth}>{\raggedright\arraybackslash}p{.47\linewidth}>{\raggedright\arraybackslash}p{.22\linewidth}@{}}
\caption{Printed results and the corresponding Lean declarations.}\label{tab:lean}\\
\toprule
Result & Declarations & Remarks\\
\midrule
\endfirsthead
\toprule
Result & Declarations & Remarks\\
\midrule
\endhead
\bottomrule
\endfoot
Theorems~\ref{thm:main}, \ref{thm:one-element}; Corollary~\ref{cor:properties}(3); Theorem~\ref{thm:weak} &
\lean{PaperMain.closed_vertex_main} &
one combined statement, with the components listed before the table\\
Excellence of $R$ in Corollary~\ref{cor:properties}(3) &
\lean{interpolationClosedRing_excellent} &
also a component of the combined statement; proved for this ring, without the cited general theorem\\
Lemma~\ref{lem:split} &
\lean{PaperIntegral.integral_split}, \lean{PaperIntegral.integral_rank}, \lean{interpolationGluing}, \lean{interpolationSaturation} &
(2) is stated for $B$, not for each $B_n$\\
Proposition~\ref{prop:structure} &
\lean{PaperFreeBasis.interpolationPaperBasis}, \lean{PaperPresentation.sixVariablePresentation}, \lean{PaperLiteralStructure.large_algebraicIndependent} &
(3), (4), and the relations in (1); see the text after the table\\
Remark~\ref{rem:geometry} &
\lean{PaperNinePointGeometry.generic_piece_iff_nine_point_powers} &
characteristic different from three\\
Proposition~\ref{rem:special-fibre} &
\lean{PaperSpecialFiber.gradedQuotientEquiv}, \lean{PaperSpecialFiber.stronglyFRegular_specialGraded}, \lean{PaperSpecialFiber.closedSpecialFiber_jump} &
see the text after the table\\
Lemma~\ref{lem:delta}, Proposition~\ref{prop:criterion} &
\lean{PaperReduction.delta_power_witness_localization}, \lean{PaperReduction.weaklyFRegular_of_graded_approximations} &
for Lemma~\ref{lem:delta}, only (2)\\
Propositions~\ref{prop:system}, \ref{prop:PH} &
\lean{PaperInterpolation.unique_solution}, \lean{PaperInterpolation.homogeneous_polynomial} & \\
Proposition~\ref{prop:map} &
\lean{PaperPrecision.graded_approximation_of_feasible_cut} & \\
Theorem~\ref{thm:generic} &
\lean{PaperAudit.interpolation_generic_containments} &
both inclusions, for the whole positive-degree ideal of $\BK$, and $\delta X^{2q}\in I^{[q]}\BK$; $X^2\in(IE)^*$ is in the row of Theorem~\ref{thm:closure}\\
Corollary~\ref{cor:not-strong} &
\lean{interpolationClosedRing_failures} &
the failure of purity; that $R$ is not strongly $F$-regular is in the combined statement\\
Theorem~\ref{thm:closure} &
\lean{PaperEdge.interpolation_generic_algebra_exact}, \lean{PaperEdge.interpolation_away_exact}, \lean{PaperEdge.interpolation_stalk_exact} &
the equalities; $(IE)^*\ne IE$ is in the combined statement for $R[1/t]$ and $R_\pp$, and in no named declaration for $\BK$\\
Proposition~\ref{prop:denominator} &
\lean{PaperPrecision.affineLeast_vertex}, \lean{PaperPrecision.affineLeast_liminf} &
both assertions\\
Proposition~\ref{prop:p-compatible} &
\lean{PaperMain.closed_vertex_cartier} & \\
Section~\ref{subsec:epstein}, Corollary~\ref{cor:sheaf} &
\lean{PaperEpstein.interpolation_principal_open_not_weak}, \lean{PaperEpstein.interpolation_epstein_ideal_subsheaf_not_quasiCoherent}, \lean{PaperEpstein.interpolation_away_defect_line} &
see the text after the table\\
Lemma~\ref{lem:exact-traces} &
\lean{PaperTests.interpolationClosedRing_exact_traceSections}, \lean{PaperMain.closed_vertex_frobenius_splits} &
the maps $\psi_j$; the second sentence is not stated; the second declaration is the splitting of Frobenius ($j=0$)\\
Theorem~\ref{thm:tests} &
\lean{PaperTests.closedRing_big_test_exact}, \lean{PaperTests.closedRing_finitisticTestIdeal_eq_top}, \lean{PaperTests.parameterLocalization_big_test_exact}, \lean{PaperTests.parameterLocalization_finitistic_test_exact}, \lean{PaperTests.lineStalk_big_test_exact}, \lean{PaperTests.lineStalk_finitistic_test_exact} &
the equalities; the strict inclusions and $E=\tau_{\mathrm{fg}}(R)E$ are not among these statements\\
Proposition~\ref{prop:anticanonical} &
\lean{PaperAnti.closed_anti_puncture}, \lean{PaperAnti.closed_not_QGorenstein} &
for an explicit ideal; see the text after the table\\
Corollary~\ref{cor:signature} &
\lean{PaperTests.closedRing_frobeniusQuotient_exact}, \lean{PaperFree.closedVertex_signature_corollary} & \\
Corollary~\ref{cor:test-exponent} &
\lean{PaperTests.fiberIdeal_testExponent_iff}, \lean{PaperTests.uniform_testExponent_iff} & \\
Corollary~\ref{cor:splinter} &
\lean{PaperSplinter.closed_splinter}, \lean{PaperSplinter.three_dimensional_splinter} & \\
Lemma~\ref{lem:complete} &
\lean{completedVertex_counterexample}, \lean{completedVertex_complete}, \lean{PaperFree.completedVertex_normal}, \lean{PaperQuotientIso.completedVertex_cubic}, \lean{completedVertex_dimension}, \lean{PaperCM.completed_parameter_certificate}, \lean{completedVertex_regularObstruction} &
Cohen--Macaulayness as a regular sequence of length four\\
Corollary~\ref{cor:pt} &
\lean{PaperFree.completedVertex_real_signature}, \lean{PaperFree.completedVertex_hk_limit}, \lean{PaperFree.completedVertex_hk_gap}, \lean{PaperFree.completedVertex_real_PT73}, \lean{PaperFree.completedVertex_no_PT_pair} &
the last two declarations concern \cite[Questions 7.2 and 7.3]{PT}: a strict inequality for all large $e$, and the negation of both\\
Theorem~\ref{thm:lc} &
\lean{PaperPrecision.vertex_hatIndex_liminf} & \\
Proposition~\ref{prop:artin} &
\lean{PaperArtin.completedVertex_artinian_obstruction} & \\
Theorem~\ref{thm:koszul}, Corollary~\ref{cor:kernel-rate} &
\lean{PaperDual.vertex_series_kernels}, \lean{PaperPrecision.vertex_kernel_liminf} &
every ideal isomorphic to $\Hom_{\mathcal O}(T,\mathcal O)$ and every system of parameters; see the text after the table\\
Lemma~\ref{lem:affine} &
\lean{PaperAffine.affine_all_powers} & \\
Theorem~\ref{thm:locus} &
\lean{WeakLocus.affineQ6} &
existential; see the text after the table\\
Theorem~\ref{thm:plus} &
\lean{PaperAffine.brenner83} &
existential; see the text after the table\\
\end{longtable}}

The following printed results have no row in Table~\ref{tab:lean}: Lemma~\ref{lem:monic}; Corollary~\ref{cor:properties}(1) and~(2); Lemmas~\ref{lem:weights} and~\ref{lem:rows}; Corollary~\ref{cor:disjoint}; Lemmas~\ref{lem:divisibility}, \ref{lem:frobenius-power}, \ref{lem:restriction}, \ref{lem:edge}, \ref{lem:descent}, \ref{lem:last}, and~\ref{lem:regular-away}.
The formalization contains statements on some of the same subjects: the verification report mentions tests by coefficients and by normal monomials, the locality of $B/I$, the identification of a localization of $B$ with the subalgebra generated by three of the generators and their inverses, bounds for rows and weights, dimensions on the sides of the triangle, and the descent on the generic fiber.
This appendix does not assert that these statements are the printed ones.
Theorems~\ref{thm:tests-intro}, \ref{thm:complete-intro}, and~\ref{thm:affine-intro} restate results of Sections~\ref{sec:tests}--\ref{sec:affine} and have no separate declarations.
The definitions, the remarks other than Remark~\ref{rem:geometry}, Example~\ref{ex:rows}, and the assertions made in running text have no row, except where a row names them.

The three declarations in the row of Proposition~\ref{rem:special-fibre} are an isomorphism of $B/tB$ with the algebra defined by the formulas of Definition~\ref{def:ring} with $t$ replaced by $0$ over $\Fp$, the strong $F$-regularity of that algebra, and the statement that $R/tR$ is strongly $F$-regular while $R$ is not.
The description of this algebra by the monomial inequalities of the proposition is a further declaration, \texttt{PaperSpecialFiber.mem\_zero\_iff\_support}.
In the row of Proposition~\ref{prop:denominator}, the exponent \texttt{affineLeast} is defined as the least exponent for $I^{[q]}B$; the first declaration states that it is also the least exponent for $I^{[q]}R$, and the second states the lower limit.

In the row of Lemma~\ref{lem:split}, the third declaration is assertion~(1), and the fourth states that the elements of $B$ that lie in $t^MS$ form the ideal $t^MB$; assertion~(2) for each $B_n$ follows by taking homogeneous components.
In the row of Proposition~\ref{prop:structure}, the first two declarations are definitions, a basis of $B$ over $A[X,Y,Z]$ indexed by seven elements and an isomorphism of $B$ with the quotient of a polynomial ring in six variables by the four relations \eqref{eq:quadratic} and~\eqref{eq:cubic}; lemmas that are not in the table, stated for the maps from which these definitions are built, give the basis vectors as the elements of $\mathcal E$, the images $a,b,c,X,Y,Z$ of the variables, and the kernel, and the membership in $B_1$ in~(1) and the bases of the modules $B_n$ in~(2) are not stated by the declarations of this row.
In the row of Section~\ref{subsec:epstein} and Corollary~\ref{cor:sheaf}, the first two declarations are definitions whose statements are the inferred types of their bodies, namely that $R[1/t]$ is not weakly $F$-regular and that no quasi-coherent ideal sheaf on $\operatorname{Spec}R$, in the sense of the structure \texttt{IdealSheafData} of mathlib, has on every affine open subset the sections of the tight closure subsheaf of $\widetilde{IR}$ formalized there; semi $F$-regularity itself does not occur in these declarations.
The third declaration of that row computes the quotient for ideals of $R[1/t]$, not for sections of sheaves, and the equality $\mathcal J(\operatorname{Spec}R)=IR$ appears as $(IR)^*=IR$ in the combined statement.

In the row of Proposition~\ref{prop:anticanonical}, put $J=(a,b,c)R$.
The first declaration states that the algebra $\bigoplus_{n\ge0}(a^n:J^n)$, localized at a specified prime of height three other than $\mm R$, is not Noetherian, and the second states that $(J^n)^{**}$ is not isomorphic to $R$ for $n\ge1$.
The further declarations \texttt{PaperAnti.closed\_canonical}, \texttt{PaperAnti.closed\_anti\_ideal}, \texttt{PaperAnti.closed\_inverse\_power}, and \texttt{PaperAnti.closed\_inverse\_ring\_mem}, which are not in the table, state that $J$ is isomorphic to $\Hom_{A_0}(R,A_0)$ for a four-dimensional regular local ring $A_0$ over which $R$ is free of rank seven, that $(a):J$ is isomorphic to the dual of $J$, and that $(a^n:J^n)=(a^n:(a^n:\mathfrak h^n))$ for $\mathfrak h=(a):J$ and every $n$; the last of the four restates this equality for the graded algebra with these components.
With the standard identification of $\Hom_{A_0}(R,A_0)$ with the canonical module of $R$ and the standard description of the $n$th symbolic power of $\mathfrak h$ as $(a^n:(a^n:\mathfrak h^n))$, this makes $J$ a canonical ideal, $\mathfrak h$ an anticanonical ideal, and the algebra above its symbolic Rees algebra; this description of a canonical ideal is not printed in this paper, the normality of $R$ is not part of these declarations, and no declaration of the row states that $R_{\mathfrak q}$ is not $\mathbb Q$-Gorenstein or that $R$ is not $\mathbb Q$-Gorenstein on the punctured spectrum.

In the row of Theorem~\ref{thm:koszul} and Corollary~\ref{cor:kernel-rate}, $\mathcal O=\Fp[[t,X,Y,Z]]$ as in Section~\ref{subsec:koszul}; the identification of $\Hom_{\mathcal O}(T,\mathcal O)$ with $\omega_T$ is the cited duality and is not formalized, and the first declaration states Corollary~\ref{cor:kernel-rate} and Theorem~\ref{thm:koszul}, the latter with every sufficiently large $e$ in place of some $e$.
The second declaration is a conditional form of Corollary~\ref{cor:kernel-rate}: it concerns every nonzero ideal $\mathfrak c$ in place of $\omega$ and assumes that an injective module is presented as the direct limit of the corresponding quotients $\mathfrak c/Q_i\mathfrak c$.

The declaration in the row of Theorem~\ref{thm:locus} is existential: for every perfect field $k$ of characteristic $p$, some domain of finite type over $k$ has a non-open weakly $F$-regular locus, also among closed points; the ring $C$ and the description of the locus on $V(P_C)$ are not part of the statement.
The declaration in the row of Theorem~\ref{thm:plus} is existential: some domain of finite type over $\Fp$, an element $t$, an ideal, and an element have the properties of the theorem, with plus closure taken by module-finite extensions; the ring $C$, the ideal $I_C$, and $X^2$ are not named.

Except in the rows of Theorems~\ref{thm:locus} and~\ref{thm:plus}, the declarations of Table~\ref{tab:lean} are statements about the explicit rings, about the same construction over a more general coefficient ring in place of $A$, or about an arbitrary localization of $B$ that is a domain, and the general statements specialize to the explicit rings.
Over a more general coefficient ring are stated the declarations in the rows of Lemma~\ref{lem:split}, Proposition~\ref{prop:structure}, and Propositions~\ref{prop:system} and~\ref{prop:PH}, except the third declaration in the row of Proposition~\ref{prop:structure}, and the declaration \texttt{PaperSpecialFiber.mem\_zero\_iff\_support} named above.
The declaration in the row of Lemma~\ref{lem:affine} is stated for every field $k$ of characteristic $p$, perfect or not.
This coefficient ring is a local ring with $t$ in its maximal ideal; for the first two declarations in the row of Proposition~\ref{prop:structure} it is moreover a Noetherian domain and $t\ne0$; for \texttt{interpolationSaturation} it is any ring in which $t$ is a nonzerodivisor; and for \texttt{PaperSpecialFiber.mem\_zero\_iff\_support} it is any ring.
The declaration about localizations of $B$ is the first one in the row of Lemma~\ref{lem:delta}.
The arguments of the formalization sometimes differ from the written proofs.
For instance, the formalization gives a constructive decomposition of forms on the sides of the triangle in Section~\ref{sec:generic}, and it proves the assertions of Proposition~\ref{prop:anticanonical} named in the table directly instead of invoking the cited theorem.
The table does not classify its rows by the relation between the Lean statement and the printed statement beyond the remarks in its third column and the text after it.

The correspondence in Table~\ref{tab:lean} was established for the statements as printed in the version of this paper dated December~14, 2026, and the verification report covers that version.
The Lean sources have not changed since.
The present version differs from that version in the following respects.
Proposition~\ref{rem:special-fibre} was a remark, and the assertions of Proposition~\ref{prop:anticanonical} were made in running text.
The first assertion of Proposition~\ref{prop:denominator} and the last sentence of Theorem~\ref{thm:one-element} were made in running text.
The statement of Proposition~\ref{prop:anticanonical} has been extended by the assertion that $R_{\mathfrak q}$ is not $\mathbb Q$-Gorenstein at every prime $\mathfrak q$ where the anticanonical algebra is not Noetherian.
The other statements have been regrouped, renumbered, and reworded.
For the present version, every row of Table~\ref{tab:lean} was compared with the statements of the Lean declarations as they stand in the sources, and the remarks in the table and the text after it record the result; the proofs were not run again for this version.

\paragraph{Scope and procedure.}
The verified source snapshot consists of 250 modules: 169 modules written for this paper, an earlier test module, and 80 earlier modules of the project.
With the additional audit module \texttt{FRegPaperAuditFull} there are 251 targets.
Each target was compiled with warnings treated as errors, into an output directory that was empty at the start, so that no previously compiled file of the project was used; this is the sense of ``fresh replay'' in the name of the verification report.
Lean and mathlib themselves were not rebuilt.
For each target the program \texttt{leanchecker}, the checker distributed with Lean, which replays the declarations of a compiled module against the modules it imports, ran in a separate process.
All 251 processes exited successfully.
The ledger \texttt{verification/2026-12-14-f-regularity-kernel-ledger.tsv} in the repository is a table with one row for each target; it records the source commit, the exit status of the checker, and checksums of the files.
Replaying the checks requires rebuilding the project artifacts with the pinned dependencies and checking each target separately as in the verification report.

The check by \texttt{leanchecker} does not determine which axioms a declaration uses.
The axiom audit was separate; it was carried out by the module \texttt{FRegPaperAuditFull}.
It covered all declarations of 246 of the 250 modules, namely the 169 modules written for this paper and 77 of the 80 earlier modules; these are 5,783 declarations, a count that includes declarations generated by the compiler.
The four modules that were not audited as whole modules are the earlier test module and the three earlier modules \texttt{LCWeak1ad3}, \texttt{WeakFLocusHochster1ad3}, and \texttt{FExcellent}, which declare or use two statements from the literature as assumptions.
These four modules were compiled and checked by \texttt{leanchecker} with the others.
The audit covered in addition four declarations of earlier modules by name: \texttt{counterexample}, \texttt{singleElementCounterexample}, \texttt{affineStalkFailure}, and \texttt{WeakLocus.affineQ6}.
Following dependencies from all audited declarations yielded only the axioms
\texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}.
No dependency on \texttt{sorryAx} or on the two assumptions from the literature occurred.
This restriction on axioms is asserted only for the audited declarations and their dependencies.
Every declaration named in Table~\ref{tab:lean} belongs to the audited set: each lies in one of the 246 modules audited as a whole, except \texttt{WeakLocus.affineQ6}, which is one of the four audited by name.

The formal verification does not cover Example~\ref{ex:rows} and the other illustrative computations, the general theorems cited from the literature, the interpretation of the cited questions and conjectures, or questions of priority.

\end{document}